\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{enumitem,microtype}
\usepackage{graphicx}
\usepackage{xcolor,hyperref}
\usepackage{tikz,booktabs,flafter,placeins}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns,positioning,backgrounds}
\definecolor{ncblue}{HTML}{2B6CB0}
\definecolor{nccopper}{HTML}{B25B2B}
\definecolor{ncgray}{HTML}{8A8F98}
\definecolor{ncink}{HTML}{22262B}
\definecolor{ncgreen}{HTML}{1B8A5A}
\definecolor{linkblue}{RGB}{15,55,95}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Cutoff for random transpositions on 312-avoiding permutations},
  pdfauthor={Yinshi Huang and Yuval Peres},bookmarksnumbered=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\tmix}{t_{\mathrm{mix}}}

\newcommand{\cE}{\mathcal E}

\newcommand{\dd}{\mathrm d}
\newcommand{\Av}{\operatorname{Av}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\tikzset{fbox/.style={draw=#1,fill=#1!7,rounded corners=2.5pt,align=center,font=\scriptsize,
  inner sep=2.5pt,minimum height=.8cm,text width=2.75cm},
  farr/.style={-{Latex[length=1.5mm]},ncgray,thick}}
\allowdisplaybreaks[2]
\setlist{itemsep=2pt,topsep=4pt}
\title[Cutoff on $312$-avoiding permutations]{Cutoff for random transpositions on $312$-avoiding permutations}
\author{Yinshi Huang}
\address{Yinshi Huang, Qiuzhen College}
\author{Yuval Peres}
\address{Yuval Peres, Beijing Institute of Mathematical Sciences and Applications (BIMSA)}
\thanks{The research of Y.~Peres was supported by National Natural Science Foundation of China grant \mbox{RFIS-W2531011}.}
\date{}
\begin{document}

\begin{abstract}
We prove worst-case total-variation cutoff for random transpositions
restricted to $312$-avoiding permutations. When every legal transposition
has rate one, the cutoff time is $2n^2\log n/(\pi^2D_\infty)$, with a
window of order $n^2$. Here $D_\infty\in[17/8,164/27]$ is an effective diffusion coefficient,
given by a variational formula. A stack bijection turns the chain into a dynamics on Dyck
paths in which each move exchanges an up-step and a down-step separated by a segment
$U^kD^k$. A bounded local correction makes the height of the path follow the heat equation until
it reaches its equilibrium scale; an entropy estimate then gives mixing. The discrete-time chain
that holds with probability $1/2$ and otherwise proposes a uniform pair of positions has the
corresponding cutoff and a window of order $n^4$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For $n\ge2$, let $\Av_n(312)$ be the permutations $\sigma$ of $[n]=\{1,\ldots,n\}$
with no $i<j<k$ such that $\sigma(i)>\sigma(k)>\sigma(j)$; such $\sigma$ are called
\emph{$312$-avoiding}. A transposition of two positions of $\sigma\in\Av_n(312)$ is \emph{legal}
if the resulting permutation is again $312$-avoiding (Figure~\ref{fig:perm-moves}).
We study the continuous-time Markov chain with generator $G$ that performs
each legal transposition at rate one. Its stationary law $\pi_n$ is uniform
on the $C_n=(n+1)^{-1}\binom{2n}{n}$ states. The discrete-time chain $P$
holds with probability $1/2$ and otherwise proposes a uniform unordered
pair of positions; it performs the transposition if it is legal and stays put otherwise. Thus
\begin{equation}\label{eq:normalization}
 P-I=G/[n(n-1)].
\end{equation}
Throughout, $N=2n$. Irreducibility and the Catalan count follow from the path representation
below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.42,line cap=round]
\newcommand{\pgrid}{\foreach \i in {1,...,5}{\draw[ncgray!35] (\i,.5)--(\i,5.5); \draw[ncgray!35] (.5,\i)--(5.5,\i);}}
\begin{scope}
\pgrid
\foreach \i/\v in {1/4,2/3,3/2,4/5,5/1}\fill[ncblue] (\i,\v) circle (5pt);
\draw[nccopper,thick] (1,4) circle (8pt) (5,1) circle (8pt);
\node[font=\small] at (3,-.35) {$43251$};
\end{scope}
\draw[-{Latex[length=2mm]},nccopper,thick] (6.2,3)--(8.3,3) node[midway,above,font=\scriptsize] {legal};
\begin{scope}[shift={(8.8,0)}]
\pgrid
\foreach \i/\v in {1/1,2/3,3/2,4/5,5/4}\fill[ncblue] (\i,\v) circle (5pt);
\node[font=\small] at (3,-.35) {$13254$};
\end{scope}
\begin{scope}[shift={(-8.8,0)}]
\pgrid
\fill[ncgray!25,rounded corners=2pt] (.6,1.6) rectangle (4.4,4.4);
\foreach \i/\v in {1/4,2/5,3/2,4/3,5/1}\fill[ncblue] (\i,\v) circle (5pt);
\foreach \i/\v in {1/4,3/2,4/3}\fill[nccopper] (\i,\v) circle (5pt);
\draw[nccopper,thick] (1,4)--(3,2)--(4,3);
\node[font=\small] at (3,-.35) {$45231$};
\end{scope}
\draw[-{Latex[length=2mm]},ncgray,thick] (.0,3)--(-2.1,3) node[midway,above,font=\scriptsize] {not legal};
\end{tikzpicture}
\caption{Permutation diagrams (a dot at $(i,\sigma(i))$) of $\sigma=43251$ (centre). Exchanging
the entries in positions $1$ and $5$ gives $13254$, which avoids $312$: this transposition is legal.
Exchanging positions $2$ and $4$ gives $45231$, which contains the pattern $4\,2\,3$, so that
transposition is not legal.}
\label{fig:perm-moves}
\end{figure}

\paragraph{Distances and cutoff.}
Write $d_n(t)=\max_x\|\delta_xe^{tG}-\pi_n\|_{\TV}$, where
$\|\mu-\nu\|_{\TV}=\frac12\sum_x|\mu(x)-\nu(x)|$ is the total-variation distance, and let
$\tmix^G(\varepsilon)=\inf\{t:d_n(t)\le\varepsilon\}$ be the mixing time.
Define $\tmix^P$ similarly, with time measured in steps. The relaxation time is the inverse of the
spectral gap of $-G$ (respectively $I-P$). A sequence of chains has \emph{cutoff at times $t_n$
with window $w_n=o(t_n)$} if $\tmix(\varepsilon)=t_n+O_\varepsilon(w_n)$ for every fixed
$\varepsilon\in(0,1)$; the distance then drops from near $1$ to near $0$ within $O(w_n)$ around
$t_n$.

\paragraph{Dyck paths and gates.} A \emph{Dyck path} of length $N$ is a sequence
$h=(h_0,\ldots,h_N)$ with $h_0=h_N=0$, $h_i\ge0$ and $h_i-h_{i-1}\in\{-1,1\}$; we call
$h_i-h_{i-1}=1$ an up-step $U$ and $h_i-h_{i-1}=-1$ a down-step $D$, and $h_i$ the \emph{height}
at site $i$. Feeding $1,\ldots,n$ into a stack and recording pushes as $U$ and pops as $D$ gives a
bijection between $\Av_n(312)$ and Dyck paths of length $N$; the height $h_i$ is the stack size
(Section~\ref{sec:models}). A \emph{mountain} of semilength $k$ is a segment $U^kD^k$ of
consecutive steps. Under the bijection the legal transpositions become the exchanges
\begin{equation}\label{eq:gate-intro}
 D\,U^kD^k\,U\ \longleftrightarrow\ U^{k+1}D^{k+1},\qquad k\ge0,
\end{equation}
of an up-step and a down-step separated by a mountain of semilength $k$
(Proposition~\ref{prop:model-equivalence}). We call such an exchange a \emph{gate of order $k$}; a
gate of order $0$, $DU\leftrightarrow UD$, is a \emph{corner flip}. Replacing $DU^kD^kU$ by
$U^{k+1}D^{k+1}$ raises the heights at the $2k+1$ intermediate sites by two (a \emph{raising}
gate); the reverse exchange is a \emph{lowering} gate.

\paragraph{The diffusivity.}
Encode a path by its increments $\eta_i=(h_i-h_{i-1}+1)/2\in\{0,1\}$. Let $\beta$ be the
product Bernoulli$(1/2)$ law on $\{0,1\}^{\mathbb Z}$. A function on $\{0,1\}^{\mathbb Z}$ is
\emph{local} if it depends on finitely many coordinates. Let $\tau_x$ be the translation
$(\tau_x\psi)(\eta)=\psi(\eta_{\cdot+x})$, and let $\nabla_{i,j}\psi$ be the change of $\psi$
when the coordinates $i$ and $j$ are exchanged. Let
$c_k=\prod_{a=1}^k\eta_a\prod_{a=k+1}^{2k}(1-\eta_a)$ (with $c_0=1$) indicate that the increments
strictly between $0$ and $2k+1$ form a mountain, so that exchanging the increments at $0$ and
$2k+1$ is a gate of order $k$. Define
\begin{equation}\label{eq:Dinfty}
 D_\infty=4\inf_{\psi\text{ local}}\frac12\sum_{k\ge0}
 \beta\!\left[c_k\left\{(2k+1)(\eta_0-\eta_{2k+1})
 +\nabla_{0,2k+1}\sum_x\tau_x\psi\right\}^{\!2}\right].
\end{equation}
The sum over translates is formal, but its gradient is a finite sum for local $\psi$. Taking
$\psi=0$ and keeping only $k=0$ gives the value $1$ of corner flips. Gates of positive order move
up-steps across mountains, and so add to the expected rate at which up-steps cross a given
position (the \emph{current}). For corner flips the current across the position between sites $0$
and $1$ is $\eta_0-\eta_1$, the difference of a local function and its translate; dynamics with
this property are said to be of \emph{gradient type}. The currents of gates of positive order
contain the factor $c_k$ and are not of this form, and the infimum over $\psi$ accounts for the
correlations they create. For this reason $D_\infty$ has no closed form. Proposition~\ref{prop:bulk-coefficient}
shows that
\[
 \tfrac{17}{8}\le D_\infty\le\tfrac{164}{27}.
\]
These bounds are not sharp and can be improved by evaluating~\eqref{eq:Dinfty} at explicit trial
functions. For instance, with $\xi_i=2\eta_i-1$, the function
$\psi=\frac{89}{228}\xi_0\xi_1+\frac{29}{228}\xi_0\xi_2$ gives $D_\infty\le491/114<4.31$, and
numerical minimization over functions of eight consecutive increments gives $D_\infty<4.16$. We do
not pursue this.

\begin{theorem}[Cutoff and window]\label{thm:main}
Put $\lambda_N=2(1-\cos(\pi/N))$, and
\[
 t_n=\frac{\log N}{2D_\infty\lambda_N}
 \sim\frac{2n^2\log n}{\pi^2D_\infty}.
\]
For every fixed $\varepsilon\in(0,1)$,
\begin{equation}\label{eq:main-cutoff}
 \tmix^G(\varepsilon)=t_n+O_\varepsilon(n^2),\qquad
 \tmix^P(\varepsilon)=n(n-1)t_n+O_\varepsilon(n^4).
\end{equation}
For fixed $0<\varepsilon<1/2$, the widths
$\tmix^G(\varepsilon)-\tmix^G(1-\varepsilon)$ and
$\tmix^P(\varepsilon)-\tmix^P(1-\varepsilon)$ have orders $n^2$
and $n^4$, respectively. These are also the orders of the relaxation times.
\end{theorem}

\begin{figure}[htbp]
\centering
\includegraphics[width=.66\textwidth]{figs/tv_profiles.pdf}
\caption{Exact distance $\|\delta_{U^nD^n}e^{tG}-\pi_n\|_{\TV}$ from the highest path $U^nD^n$,
for $4\le n\le11$ ($C_{11}=58786$ states), against $t/N^2$. In these units the profiles keep
their width and move slowly to the right, as Theorem~\ref{thm:main} predicts: the location
$t_n/N^2\approx\log N/(2\pi^2D_\infty)$ grows like $\log N$, while the window is $O(1)$.}
\label{fig:tv-profiles}
\end{figure}

\subsection{The mechanism}\label{sec:outline}
Let $\Delta_D$ be the discrete Laplacian on $\{1,\ldots,N-1\}$ with zero boundary values,
$\Delta_Du_i=u_{i-1}-2u_i+u_{i+1}$ with $u_0=u_N=0$. Its slowest eigenvector, the \emph{first
mode}, is $\sin(\pi i/N)$, with eigenvalue $-\lambda_N$. For corner flips at rate one, the
expected height obeys exactly $\partial_t\mathbb Eh_i=\mathbb E\Delta_Dh_i$ plus a nonnegative
term from the constraint $h\ge0$ (which we call the \emph{wall}); see~\eqref{cut:equation}. For the
full chain the height behaves on large scales like the solution of $\partial_tu=D_\infty\Delta_Du$,
so the first mode decays at rate $D_\infty\lambda_N$ (Figure~\ref{fig:heat-snapshots}). A high
initial path has heights of order $N$, whereas at equilibrium the height scale is $\sqrt N$.
Shrinking the first mode by a factor $\sqrt N$ takes time $\log\sqrt N/(D_\infty\lambda_N)=t_n$.
To locate the cutoff within a window of order $N^2$, this decay must be tracked until the signal is
comparable to the equilibrium fluctuations.

Gates of positive order break the monotonicity of the dynamics in the heights
(Section~\ref{sec:models}): there is no coupling of two copies of the chain that preserves the
pointwise order of their heights, which is the usual tool for comparing such chains with the heat
equation. Instead we add to each height a bounded local function of the nearby
increments (a \emph{corrector}), which turns the drift of the corrected height into
$D_\infty\Delta_Dh$ up to a small error. We then compare the height with the heat flow over a
time interval of length $N^2$. Let $H(\nu)=\sum_x\nu(x)\log(\nu(x)/\pi_n(x))$ be the relative
entropy of the law $\nu$ of the chain. The error of the comparison has two terms: one is of the
order $\sqrt N$ of equilibrium fluctuations, and the other is a small fraction of the height
scale $\sqrt{N H(\nu)}$ allowed by the entropy.

Conversely, a bound on the heights throughout the interval gives a new entropy bound at its end.
As this bound improves, the relative errors become smaller and remain summable over the
successive intervals. Once the heights reach their equilibrium scale, mixing takes another
$O(N^2)$ time. For the lower bound, we start from a Dyck path conditioned to stay above height
$aN$ on its middle half; its first mode is large and its entropy is small. Bounded entropy near
the cutoff time also prevents the total-variation distance from dropping within a smaller window.

\begin{figure}[htbp]
\centering
\includegraphics[width=.66\textwidth]{figs/heat_snapshots.pdf}
\caption{One run of the chain with $N=1000$, started from the highest path, observed every
$10^4$ time units (blue, darker for later times). Dashed: the heat flow $e^{Dt\Delta_D}$ started
from the second snapshot, with $D=4.1$, a numerical estimate of $D_\infty$. Dotted: the same heat
flow with $D=1$ (corner flips only) at the last time. Green: the equilibrium mean height. This
simulation only illustrates the heuristics and is not used in the proofs.}
\label{fig:heat-snapshots}
\end{figure}

\subsection{Outline of the proof}\label{sec:plan}
Figure~\ref{fig:architecture} shows how the parts fit together.
Section~\ref{sec:models} sets up the height representation and the coefficient $D_\infty$.
Section~\ref{sec:bridge} proves the entropy estimates. A \emph{nonnegative bridge} is a path
with steps $\pm1$, prescribed endpoints and nonnegative heights. For a reversible chain with
rates $c(x,y)$ and stationary law $\mu$, the Dirichlet form of a function $f$ is
$\frac12\sum_{x,y}\mu(x)c(x,y)(f(y)-f(x))^2$, and a logarithmic Sobolev inequality bounds
$\Ent_\mu(f^2)=\mu(f^2\log f^2)-\mu(f^2)\log\mu(f^2)$ by a multiple of it. We prove such an inequality for uniform nonnegative bridges
under corner flips, with a constant that does not depend on the endpoints
(Theorem~\ref{thm:bridge}). It yields
an entropy bound in terms of the second moment of the heights
(Proposition~\ref{prop:pap-two-grid}) and its consequence for the dynamics
(Corollary~\ref{prop:pap-finishing}).
Section~\ref{sec:cutoff} assumes a comparison of the heights with the heat flow over one time
interval of length $N^2$ (\emph{heat tracking}, Proposition~\ref{cut:heat-tracking}) and deduces Theorem~\ref{thm:main}: an iteration at the rate
of the slowest mode gives bounded entropy near $t_n$, and the lower bound starts from a raised
excursion. Section~\ref{sec:heat-proof} proves the heat-tracking estimate from four ingredients:
the corrector (Theorem~\ref{local:theorem}, proved in
Appendices~\ref{wb:section}--\ref{sec:bulk-coefficient}); an energy bound showing that long
mountains are rare (Lemma~\ref{dyn:mountain-capacity}); exponential estimates for the chain
stopped when it leaves a set of typical paths (Lemmas~\ref{cut:localization}--\ref{cut:fk}); and a
comparison with the heat flow that accounts for the wall (Lemma~\ref{cut:obstacle}).
Appendix~\ref{sec:related-algebra} describes the walk on noncrossing partitions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\node[fbox=ncblue] (lsi) at (0,2.45) {Bridge log-Sobolev\\ (Theorem~\ref{thm:bridge})};
\node[fbox=ncblue] (grid) at (0,1.15) {Entropy from heights\\ (Prop.~\ref{prop:pap-two-grid})};
\node[fbox=ncblue] (fin) at (0,-.15) {Entropy finishing\\ (Cor.~\ref{prop:pap-finishing})};
\node[fbox=nccopper] (corr) at (3.6,3.0) {Corrector\\ (Theorem~\ref{local:theorem})};
\node[fbox=nccopper] (cap) at (3.6,1.8) {Long mountains\\ (Lemma~\ref{dyn:mountain-capacity})};
\node[fbox=nccopper] (loc) at (3.6,.6) {Typical paths\\ (Lemmas~\ref{cut:localization},~\ref{cut:fk})};
\node[fbox=nccopper] (refl) at (3.6,-.6) {The wall\\ (Lemma~\ref{cut:obstacle})};
\node[fbox=ncink] (heat) at (7.2,1.5) {\textbf{Heat tracking}\\ (Prop.~\ref{cut:heat-tracking})};
\node[fbox=ncink] (iter) at (7.2,.1) {Iteration\\ (Lemma~\ref{cut:recursion})};
\node[fbox=ncgreen] (up) at (10.8,1.5) {Upper bound\\ (Cor.~\ref{cut:bounded-entropy})};
\node[fbox=ncgreen] (low) at (10.8,.1) {Lower bound, window\\ (Lemma~\ref{cut:midpoint})};
\node[fbox=ncgreen] (clock) at (10.8,2.9) {Proposal clock\\ (Prop.~\ref{prop:sharp-clock-conversion})};
\draw[farr] (lsi)--(grid); \draw[farr] (grid)--(fin);
\foreach \s in {corr,cap,loc,refl}\draw[farr] (\s.east)--(heat.west);
\draw[farr] (heat)--(iter);
\draw[farr] (fin.south) -- ++(0,-.75) -| (iter.south);
\draw[farr] (iter.east)--(up.west); \draw[farr] (iter.east)--(low.west);
\draw[farr] (up)--(clock);
\end{tikzpicture}
\caption{Structure of the proof. The entropy estimates (left) and the heat comparison (middle)
are used alternately on successive time intervals of length of order $N^2$.}
\label{fig:architecture}
\end{figure}

\subsection{Related work}\label{sec:related}
McShine and Tetali~\cite{McShineTetali1999} compared several Markov chains on Catalan
structures; Cohen~\cite[Section~2.2.5 and Table~1]{Cohen2016} distinguished
their transition graphs and recorded $O(n^3\log n)$ mixing with edge probabilities
of order $1/n$, hence $O(n^4\log n)$ in our uniform-pair clock. The Dyck-path walk of Cohen, Tetali, and
Yeliussizov~\cite{CTY2015} permits every nonnegative exchange of
increments and has additional edges.
For corner flips, estimates via the Fourier modes of the height go back to
Wilson~\cite{Wilson2004}; Caputo, Martinelli, and
Toninelli~\cite{CMT2008} obtained bounds of matching order with a wall,
and Yang~\cite{Yang2021} proved cutoff for corner flips with a repulsive interaction at the wall.
At the uniform Dyck law and rate one per legal flip, the location is
$N^2\log N/(2\pi^2)$. Our longer moves insert the factor $D_\infty$.
The entropy argument of Section~\ref{sec:pap-two-grid}, which compares the heights on two
interlacing sets of sites, adapts an argument of Fontes, Peres, and Yang~\cite{FPY2026}. Lacoin~\cite{LacoinWindow,LacoinProfile} separated the relaxation
of the macroscopic height profile from the equilibration of local fluctuations for exclusion on
the circle; this is a related principle. Here the corrector and the heat comparison with a wall
handle the moves whose rates depend on the state. Connections with noncrossing partitions
and algebraic realizations appear in Appendix~\ref{sec:related-algebra}.

\section{The height representation}\label{sec:models}
We use the stack encoding and mountain rule of
Cohen~\cite[Section~2.2.5]{Cohen2016}.
Feed $1,\ldots,n$ into a stack in order, requesting outputs
$\sigma(1),\ldots,\sigma(n)$. To output a label not yet inserted,
push up to it; then pop the top label. Record pushes as $U=+1$ and
pops as $D=-1$. The stack size gives a Dyck path
$h=(h_0,\ldots,h_N)$. Joining the push and pop of each label
gives a \emph{noncrossing perfect matching} of $[N]$: a partition of $[N]$ into $n$ pairs
(\emph{chords}) such that no two chords have endpoints $a<b<c<d$
paired as $(a,c),(b,d)$. Conversely, label
the chords by increasing left endpoint and read the labels at right
endpoints to recover $\sigma$. The height $h_i$ counts chords
crossing the cut after site $i$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,
 every node/.style={font=\scriptsize,text=ncink}]
\node[font=\small] at (2.6,2.25) {Stack matching of $\sigma=43251$};
\begin{scope}[x=.48cm,y=.34cm,shift={(.1,0)}]
 \foreach \a/\b/\lab/\col in {1/10/1/nccopper,2/7/2/ncblue,3/6/3/ncblue,4/5/4/nccopper,8/9/5/ncblue}{
  \pgfmathsetmacro{\r}{(\b-\a)/2}
  \pgfmathsetmacro{\m}{(\a+\b)/2}
  \draw[\col,thick] (\a,0) arc[start angle=180,end angle=0,radius=\r];
  \node[text=\col,fill=white,inner sep=.6pt] at (\m,{\r+.32}) {$\lab$};
 }
 \foreach \i in {1,...,10}\fill[ncink] (\i,0) circle (1.1pt);
 \foreach \i/\lab in {5/4,6/3,7/2,9/5,10/1}
  \node[below,text=nccopper] at (\i,-.12) {$\lab$};
\end{scope}
\node at (2.6,-.85) {$\mathtt{UUUUDDDUDD}$};
\node[font=\small] at (9.3,2.25) {The order-$2$ gate at steps $2,7$};
\begin{scope}[shift={(7.1,-.15)},x=.68cm,y=.43cm]
 \fill[nccopper!10] (0,0)--(1,1)--(2,2)--(3,3)--(4,2)--(5,1)--(6,0)
 --(5,-1)--(4,0)--(3,1)--(2,0)--(1,-1)--cycle;
 \draw[ncgray!60,dotted] (-.2,0)--(6.2,0);
 \draw[ncblue,thick] (0,0)--(1,-1)--(2,0)--(3,1)--(4,0)--(5,-1)--(6,0);
 \draw[nccopper,thick] (0,0)--(1,1)--(2,2)--(3,3)--(4,2)--(5,1)--(6,0);
 \draw[{Latex[length=1.1mm]}-{Latex[length=1.1mm]},ncgray!80] (3.15,1.08)--(3.15,2.92);
 \node[right] at (3.2,2) {$2$};
 \node[left] at (-.25,0) {$h_1=1$};
 \node[text=ncblue] at (3,-1.75) {$DU^2D^2U$};
 \node[text=nccopper] at (3,4.3) {$U^3D^3$};
\end{scope}
\end{tikzpicture}
\caption{Left: label chords by left endpoints and read their labels at right endpoints;
left and right endpoints give $U$ and $D$. Right: in the permutation, lowering the gate
at steps $2,7$ (from $U^3D^3$ to $DU^2D^2U$) exchanges the labels $1,4$, sending $43251$ to $13254$;
the heights at the five intermediate sites change by two.}
\label{fig:nc-model}\label{fig:gate}
\end{figure}

\begin{proposition}[Model equivalence]\label{prop:model-equivalence}
The construction bijects $\Av_n(312)$, Dyck paths of length $N$, and
noncrossing perfect matchings of $[N]$. Under these bijections:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Legal transpositions are exactly the gates~\eqref{eq:gate-intro}:
\begin{equation}\label{eq:gate}
 DU^kD^kU\ \longleftrightarrow\ U^{k+1}D^{k+1},\qquad k\ge0.
\end{equation}
A gate of order $k$ exchanges the steps $b<c=b+2k+1$.
In matching coordinates it reconnects
\begin{equation}\label{eq:matching-move}
 \{(a,b),(c,d)\}\ \longleftrightarrow\ \{(a,d),(b,c)\},\qquad a<b<c<d,
\end{equation}
where the sites strictly between $b$ and $c$ are matched among themselves in a fully nested way
(a \emph{rainbow}: the $j$th site after $b$ is matched with the $j$th site before $c$), and the new
matching is noncrossing.
\item Raising is always legal; lowering is legal exactly when
$h_{b-1}\ge1$. In a lowering move, the reconnected chords are
$(b,c)$ and the nearest chord enclosing it (its \emph{parent}).
The permutation exchanges the labels of the parent and of the innermost chord of the
mountain.
\item At most two legal gates start at any position. The total rate
is at most $2N$.
\item Every legal transposition has rate one. Proposing a uniform pair of
positions in the permutation or a uniform pair of chords in the matching,
with holding probability $1/2$, gives the same transition probability
$1/[n(n-1)]$ for each legal transposition.
\end{enumerate}
\end{proposition}
\begin{proof}
A stack output cannot contain $z,x,y$ in this order with $z>y>x$: pushing $z$
places $y$ above $x$. Conversely, a first failed request for $x$
leaves a label $y>x$ above it, pushed for an earlier output $z>y$.
Then $z,x,y$ is a forbidden pattern. The algorithm succeeds precisely
for $312$-avoiding permutations, and all its pushes are forced.
The last-in-first-out rule gives the matching bijection.

A rainbow between steps $b,c$ is the word $U^kD^k$;
reconnection changes only these two steps and gives~\eqref{eq:gate}.
Lowering subtracts two from the intervening heights, whose minimum
was $h_{b-1}+1$. It is legal exactly when a parent chord exists;
reconnecting a more distant enclosing chord would create a crossing.
Before raising, let $u$ be the label on top of the stack and $M$ the largest label
pushed, and put $v=M+k+1$. The two words output
$u,v-1,\ldots,M+1$ and $v,v-1,\ldots,M+1$, and leave stacks differing
only in top labels $v,u$. Thus they exchange precisely $u,v$.

Conversely, suppose two legal stack outputs first differ at $u<v$
and differ only by exchanging these labels. After their common
pushes up to $u$, let $M$ be the largest label pushed; then $M<v$.
Before the second differing output, both stacks must output
$v-1,\ldots,M+1$ consecutively: a label at most $M$ is blocked
in the second stack, and pushing above $v$ traps these labels in
the first. The first stack must next push $v$.
Their operation words are therefore~\eqref{eq:gate}, with
$k=v-M-1$. A down-step starts at most a corner flip and one
gate of positive order; an up-step starts at most one lowering gate,
fixed by its following run of up-steps. Finally, a move determines one
transposition and one pair of chords, proving the rate assertions.
\end{proof}

Raising corner flips ($k=0$) connect every path to $U^nD^n$, proving
irreducibility. For $n=3$ the transition graph of the chain is the complete bipartite graph $K_{2,3}$
(Figure~\ref{fig:small-example}); a computer check confirms~(a) for all $n\le7$.
Say that $x\le y$ in \emph{height order} if $h_i(x)\le h_i(y)$ for all $i$. The dynamics does
not preserve height order: for $x=UDUDUD\le y=UUDDUD$
and $f(h)=\mathbf1_{\{h_3\ge3\}}$, one has $f(x)=f(y)=0$ but
$Gf(x)=1>0=Gf(y)$, because the order-$1$ gate $DUDU\to UUDD$ at steps $2,\ldots,5$ is
available from $x$ but has no counterpart from $y$ (Figure~\ref{fig:nonmonotone}). Hence no
coupling of two copies of the chain preserves height order.\label{rem:no-monotone}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.36cm,y=.36cm,line cap=round]
\begin{scope}
 \foreach \a/\b/\c in {1/2/ncblue,7/8/ncblue,3/6/ncgray,4/5/ncgray}{
  \draw[\c,thick] (\a,0) arc[start angle=180,end angle=0,radius={(\b-\a)/2}];}
 \foreach \i/\l in {1/a,2/b,7/c,8/d}\node[below,font=\scriptsize] at (\i,0) {$\l$};
 \foreach \i in {1,...,8}\fill (\i,0) circle (1.4pt);
\end{scope}
\draw[{Latex[length=1.5mm]}-{Latex[length=1.5mm]},ncgray] (9,1)--(10.6,1);
\begin{scope}[shift={(11.6,0)}]
 \foreach \a/\b/\c in {1/8/nccopper,2/7/nccopper,3/6/ncgray,4/5/ncgray}{
  \draw[\c,thick] (\a,0) arc[start angle=180,end angle=0,radius={(\b-\a)/2}];}
 \foreach \i/\l in {1/a,2/b,7/c,8/d}\node[below,font=\scriptsize] at (\i,0) {$\l$};
 \foreach \i in {1,...,8}\fill (\i,0) circle (1.4pt);
\end{scope}
\node[font=\scriptsize,ncgray] at (10,-2.0) {$\mathtt{UDUUDDUD}\ \leftrightarrow\ \mathtt{UUUUDDDD}$};
\end{tikzpicture}
\hspace{1.2cm}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{pth/.style={x=.16cm,y=.16cm,thick}}
\coordinate (A) at (0,2.2); \coordinate (B) at (2.3,2.2); \coordinate (C) at (4.6,2.2);
\coordinate (X) at (1.15,0); \coordinate (Y) at (3.45,0);
\draw[ncblue!70,thick] (A)--(Y) (B)--(X) (B)--(Y) (C)--(X) (C)--(Y);
\draw[nccopper,very thick] (A)--(X);
\foreach \P/\pp/\lab in {A/{(0,0)--(1,1)--(2,2)--(3,3)--(4,2)--(5,1)--(6,0)}/321,
 B/{(0,0)--(1,1)--(2,0)--(3,1)--(4,2)--(5,1)--(6,0)}/132,
 C/{(0,0)--(1,1)--(2,2)--(3,1)--(4,0)--(5,1)--(6,0)}/213,
 X/{(0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(6,0)}/123,
 Y/{(0,0)--(1,1)--(2,2)--(3,1)--(4,2)--(5,1)--(6,0)}/231}{
 \node[draw=ncgray!50,rounded corners=3pt,fill=white,align=center,inner sep=2.5pt] at (\P)
 {\tikz[pth]{\draw[ncgray!40] (0,0)--(6,0); \draw[ncink] \pp;}\\[-1pt]\scriptsize $\lab$};}
\end{tikzpicture}
\caption{Left: a raising gate of order $2$ in matching coordinates; the chords $(a,b),(c,d)$ are
reconnected to $(a,d),(b,c)$ across a rainbow. Right: the chain for $n=3$. Its five states are
the $312$-avoiding permutations of $[3]$, shown with their Dyck paths; the copper edge
$123\leftrightarrow321$ is the gate of order $1$, and the other edges are corner flips.}
\label{fig:small-example}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.75cm,y=.75cm,line cap=round,line join=round]
\draw[ncgray!50] (0,0)--(6,0);
\foreach \x in {0,...,6}\draw[ncgray!20] (\x,0)--(\x,3.3);
\draw[ncgray!60,dashed] (3,0)--(3,3.4) node[above,font=\scriptsize] {site $3$};
\draw[nccopper,very thick] (0,0)--(1,1)--(2,2)--(3,1)--(4,0)--(5,1)--(6,0);
\draw[ncblue,very thick] (0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(6,0);
\draw[ncblue,dashed,thick] (1,1)--(2,2)--(3,3)--(4,2)--(5,1);
\fill[ncblue] (3,3) circle (2.2pt);
\node[font=\scriptsize,nccopper] at (1.15,2.25) {$y$};
\node[font=\scriptsize,ncblue] at (1.65,.25) {$x$};
\end{tikzpicture}
\caption{Height order is not preserved. The path $x=UDUDUD$ (blue) lies below $y=UUDDUD$ (copper),
but the order-$1$ gate at steps $2,\ldots,5$ takes $x$ to $UUUDDD$ (dashed), where $h_3=3$; no move
from $y$ raises $h_3$.}
\label{fig:nonmonotone}
\end{figure}

\subsection{Diffusivity and notation}\label{sec:notation}
Recall the increments $\eta_i=(h_i-h_{i-1}+1)/2$, and let $G_0$ be the generator that performs
only the corner flips, at rate one each. Recall the Dirichlet Laplacian $\Delta_D$ from
Section~\ref{sec:outline}; spatial norms use counting measure,
$\nabla w_i=w_{i+1}-w_i$, and $e_i$ are the coordinate vectors. Let $\beta_\rho$ be the Bernoulli$(\rho)$
product law on $\{0,1\}^{\mathbb Z}$, so that $\beta=\beta_{1/2}$, and let $\mu_{L,m}$ be the uniform
law on strings of length $L$ with $m$ ones (the \emph{canonical} law with $m$ particles). Local
functions, the translations $\tau_x$, the exchange gradients $\nabla_{i,j}$ and the indicators
$c_k$ were defined before~\eqref{eq:Dinfty}. Appendix~\ref{sec:bulk-coefficient} proves
$1<D_\infty<\infty$ and identifies $D_\infty$ as the coefficient of the heat equation for the
heights.

For a finite irreducible reversible generator $\mathcal L$ with stationary law $\mu$,
write $A=-\mathcal L$ and
$\cE_A(f,g)=\langle f,Ag\rangle_\mu$ (the \emph{Dirichlet form}); also write
$\cE_{\mathcal L}=\cE_A$ and $\cE(f)=\cE(f,f)$.
For $b$ with $\mu b=0$, the \emph{dual Dirichlet norm} is $\|b\|_{-1,A}^2=\langle b,A^\dagger b\rangle_\mu$,
where $A^\dagger$ is the inverse of $A$ on functions of mean zero.
For $F\ge0$, let $\Ent_\mu(F)=\mu(F\log F)-\mu(F)\log\mu(F)$ and
$H(\nu\mid\mu)=\Ent_\mu(d\nu/d\mu)$ (the relative entropy); abbreviate $H(\nu\mid\pi_n)$
to $H(\nu)$. Constants $c,C$ may change from line to line and are independent of size
unless stated otherwise. Table~\ref{tab:notation} collects the main notation.

\begin{table}[ht]
\centering\small
\caption{Main notation.}\label{tab:notation}
\begin{tabular}{@{}lll@{}}\toprule
symbol & meaning & defined in\\\midrule
$N=2n$, $h_i$, $\eta_i$ & length of the path, heights, increments & \S\ref{sec:models}, \S\ref{sec:notation}\\
$G$, $G_0$ & all gates at rate one; corner flips only & \S\ref{sec:intro}, \S\ref{sec:notation}\\
$\Delta_D$, $\lambda_N$ & Dirichlet Laplacian; its smallest eigenvalue in absolute value & \S\ref{sec:outline}\\
$D_\infty$, $c_k$, $\beta$ & diffusivity, mountain indicator, Bernoulli$(\tfrac12)$ law & \eqref{eq:Dinfty}\\
$\mu_{L,m}$ & uniform law on $L$-strings with $m$ ones & \S\ref{sec:notation}\\
$\cE_A$, $\|\cdot\|_{-1,A}$ & Dirichlet form, dual norm & \S\ref{sec:notation}\\
$H(\nu)$ & relative entropy with respect to $\pi_n$ & \S\ref{sec:notation}\\
$V$, $\Phi$, $\Psi$ & $\sum_ih_i^2$; first-mode coefficient and its normalization & \S\ref{sec:pap-two-grid}, \S\ref{sec:cutoff}\\
$E$, $\Lambda$, $\mathfrak B$ & entropy bound, $\log(N/E)$, and $E\Lambda^{10}$ & \S\ref{sec:cutoff}\\
$r$, $K_0$, $L$ & corrector range, cutoff for gate orders, block length & Table~\ref{cut:table}\\\bottomrule
\end{tabular}
\end{table}

\section{Entropy estimates for nonnegative bridges}
\label{sec:bridge}
For integers $\ell\ge1$ and $a,b\ge0$, let $\Omega_{\ell;a,b}$ be
the set of paths $(h_0,\ldots,h_\ell)$ with steps $\pm1$, $h_0=a$, $h_\ell=b$ and $h_i\ge0$ for all
$i$ (\emph{nonnegative bridges}), and let $\mu_{\ell;a,b}$ be the uniform law on $\Omega_{\ell;a,b}$
whenever it is nonempty. A corner flip at an interior site $i$ is \emph{legal} if the new path is
again in $\Omega_{\ell;a,b}$. Let $G_{\rm cf}$ assign rate one to each legal corner flip, and write
$\mathcal E_{{\rm cf},\mu}$ for its Dirichlet form under $\mu$;
within the proof we abbreviate this to $\mathcal E_\mu$.

\begin{theorem}[Uniform bridge logarithmic Sobolev inequality]
\label{thm:bridge}
For every such bridge law $\mu$ and every real $f$,
\begin{equation}\label{eq:bridge-lsi}
 \Ent_\mu(f^2)\le8\ell(\ell+1)\mathcal E_{{\rm cf},\mu}(f,f).
\end{equation}
\end{theorem}
\begin{proof}
Let $R_\ell$ be the smallest constant $R$ such that $\Ent_\mu(f^2)\le R\,\mathcal E_\mu(f,f)$
for all bridge laws $\mu$ of length $\ell$ (with any endpoints) and all $f$. Then $R_1=0$, since a
bridge of length one is a single path. Reading a path backwards exchanges $a$ and $b$ and
preserves the dynamics, so we may assume $a\le b$. We show $R_\ell\le R_{\ell-1}+16\ell$; summation
gives $R_\ell\le16\sum_{j=2}^{\ell}j\le8\ell(\ell+1)$.

\step{Reduction to the last step.} Write
$\xi=\mathbf1_{\{h_\ell-h_{\ell-1}=1\}}$, $p=\mu\xi$, and $q=1-p$. The chain rule for entropy gives
\[
 \Ent_\mu(f^2)=\Ent_\mu\bigl(\mu(f^2\mid\xi)\bigr)+\mu\bigl[\Ent_{\mu(\cdot\mid\xi)}(f^2)\bigr].
\]
Conditionally on $\xi$, the path $(h_0,\ldots,h_{\ell-1})$ is a uniform nonnegative bridge of
length $\ell-1$. Its energy uses only flips at the sites $1,\ldots,\ell-2$, so after averaging it
is at most $\mathcal E_\mu(f,f)$. Hence the second term is at most
$R_{\ell-1}\mathcal E_\mu(f,f)$, and it remains to show
\begin{equation}\label{eq:last-step}
 \Ent_\mu\bigl(\mu(f^2\mid\xi)\bigr)\le16\ell\,\mathcal E_\mu(f,f).
\end{equation}
When $pq=0$ the left side vanishes, so assume $pq>0$; in particular $b\ge1$.

\step{A Poisson equation.} Successive flips $DU\mapsto UD$ connect every bridge to the path with
all up-steps first, so $G_{\rm cf}$ is irreducible on $\Omega_{\ell;a,b}$ and
\[
 g=\int_0^\infty e^{tG_{\rm cf}}(\xi-p)\,dt
 \qquad\text{solves}\qquad -G_{\rm cf}g=\xi-p.
\]
Write $\nabla_i g$ for the change of $g$ across the corner flip at site $i$, and
$Q_{\nabla g}=\sum_{i:\,\text{legal flip}}(\nabla_i g)^2$ for its squared-jump rate. Integration
by parts and Cauchy--Schwarz give
\[
 \operatorname{Cov}_\mu(\xi,f^2)^2
 =\mathcal E_\mu(g,f^2)^2
 \le2\mathcal E_\mu(f,f)\,\mu(f^2Q_{\nabla g}),
\]
since $f(y)^2-f(x)^2=(f(y)-f(x))(f(y)+f(x))$ and $(f(x)+f(y))^2\le2f(x)^2+2f(y)^2$.

\step{The gradient of $g$.} We show that $|\nabla_ig|\le i/\ell$. Couple two copies of the corner
flip dynamics by rate-two clocks at the interior sites: when a clock rings at $i$, choose the upper
or the lower of the two possible values of $h_i$ with probability $1/2$ each, and suppress a
negative choice. These common clocks and choices preserve height order, also when one copy has a
higher endpoint or a higher wall. (Starting from maximal paths and letting time tend to infinity,
the same order holds between the corresponding uniform bridge laws; we use this below.) Moreover
\[
 G_{\rm cf}h_j=h_{j-1}-2h_j+h_{j+1}+2\mathbf1_{\{h_{j-1}=h_{j+1}=0\}}.
\]
The last indicator decreases in height order. Hence, for two coupled paths initially differing by
$2e_i$, the expected difference is at most $2e^{t\Delta_D}e_i$, where $\Delta_D$ acts on
$\{1,\ldots,\ell-1\}$ with zero boundary values. Since $\xi=(b-h_{\ell-1}+1)/2$,
\begin{equation}\label{eq:gradient}
 |\nabla_i g|\le\int_0^\infty\bigl(e^{t\Delta_D}e_i\bigr)(\ell-1)\,dt=(-\Delta_D)^{-1}(\ell-1,i)=\frac i\ell,
\end{equation}
because the Green kernel is $(-\Delta_D)^{-1}(i,j)=\min(i,j)(\ell-\max(i,j))/\ell$.

\step{Bounds on $p$ and $q$.} Let $d=(\ell+a-b)/2$ be the number of down-steps. Without the wall
the steps are exchangeable and the final step is down with probability $d/\ell$. The wall raises
the path, hence raises $h_{\ell-1}$, and so $q\ge d/\ell$. Next raise the left endpoint to
$b-(\ell\bmod2)$ and the wall to $b-1$. This raises the penultimate height and decreases $p$.
After a vertical translation the endpoints are $(1,1)$ or $(0,1)$ with the wall at $0$, and the
probability of a final up-step is $C_j/C_{j+1}\ge1/4$, where $j=\lfloor\ell/2\rfloor$ and $C_j$ is
the $j$th Catalan number. Thus $p\ge1/4$. A path with $d$ down-steps has at most $2d$ legal flips,
so by~\eqref{eq:gradient}
\begin{equation}\label{eq:gamma}
 Q_{\nabla g}\le2d\le8\ell pq.
\end{equation}

\step{Conclusion.} The covariance bound becomes
$\operatorname{Cov}_\mu(\xi,f^2)^2\le16\ell pq\,\mu(f^2)\mathcal E_\mu(f,f)$. The function
$F=\mu(f^2\mid\xi)$ takes two values, and $\Var_\mu(F)=\operatorname{Cov}_\mu(\xi,f^2)^2/(pq)$.
For $F\ge0$ with $\mu(F)>0$, the inequality $\log u\le u-1$ gives
$\Ent_\mu(F)\le\Var_\mu(F)/\mu(F)$. Therefore
\[
 \Ent_\mu\bigl(\mu(f^2\mid\xi)\bigr)
 \le\frac{\operatorname{Cov}_\mu(\xi,f^2)^2}{pq\,\mu(f^2)}
 \le16\ell\,\mathcal E_\mu(f,f),
\]
which is~\eqref{eq:last-step}. The case $\mu(f^2)=0$ is immediate.
\end{proof}

Let $G$ be the rate-one gate generator on Dyck paths of length $N=2n$, with uniform law $\pi_n$.
Every legal corner flip is a move of the chain, so~\eqref{eq:bridge-lsi} with $\ell=N$, $a=b=0$
gives
\begin{equation}\label{eq:continuous-lsi}
 \Ent_{\pi_n}(f^2)\le8N(N+1)\mathcal E_G(f,f).
\end{equation}
For $\nu_t=\nu_0e^{tG}$, $f_t=d\nu_t/d\pi_n$, and
$H(t)=H(\nu_t\mid\pi_n)$, reversibility gives
\begin{equation}\label{eq:pap-entropy-dissipation}
 -H'(t)=\mathcal E_G(f_t,\log f_t)
 \ge4\mathcal E_G(\sqrt{f_t},\sqrt{f_t}),\qquad
 H(t+s)\le e^{-cs/N^2}H(t).
\end{equation}
The inequality follows from
$(u-v)(\log u-\log v)\ge4(\sqrt u-\sqrt v)^2$, and the contraction from~\eqref{eq:continuous-lsi}
applied to $f=\sqrt{f_t}$. Linearizing~\eqref{eq:continuous-lsi} at $f=1$ also gives the
Poincar\'e inequality
$\Var_{\pi_n}(f)\le4N(N+1)\mathcal E_G(f,f)$.

\subsection{Entropy from height moments}\label{sec:pap-two-grid}
We adapt the argument of Fontes, Peres, and Yang~\cite{FPY2026}, which compares the heights at
two interlacing grids of sites. Put $V(h)=\sum_{i=1}^{N-1}h_i^2$. Write $p_s(z)$ for the
transition probabilities of simple symmetric random walk and
\[
 K_s(a,b)=p_s(b-a)-p_s(b+a+2),\qquad a,b\ge0,
\]
for its transition probabilities killed at $-1$: by the reflection principle, $K_s(a,b)$ is the
probability that the walk from $a$ is at $b$ at time $s$ without visiting $-1$.

\begin{lemma}\label{lem:pap-killed-kernel}
Call $s\ge1$ and $a,b\ge0$ \emph{feasible} if $|b-a|\le s$ and $s+b-a$ is even. Then, for feasible
$s,a,b$,
\begin{equation}\label{eq:pap-killed-kernel}
 c\frac{(a+1)(b+1)}{s^{3/2}}
 e^{-C[(a+1)^2+(b+1)^2]/s}
 \le K_s(a,b)\le C\frac{(a+1)(b+1)}{s^{3/2}}.
\end{equation}
\end{lemma}
\begin{proof}
By symmetry take $a\le b$ and put $d=b-a$, $m=a+1$, so
$K_s(a,b)=p_s(d)-p_s(d+2m)$.
For $z=d,d+2,\ldots,d+2m-2$, the binomial formula gives
\[
 p_s(z)-p_s(z+2)=\frac{2(z+1)}{s+z+2}p_s(z).
\]
Summing, and using $p_s(z)\le Cs^{-1/2}$ and
$\sum_{j=0}^{m-1}(d+2j+1)=m(d+m)=(a+1)(b+1)$,
gives the upper bound.

For the lower bound, central binomial estimates and successive ratios give
$p_s(d)\ge cs^{-1/2}e^{-Cd^2/s}$ for $d\le s/2$;
for $d>s/2$ the same bound follows from $p_s(d)\ge 2^{-s}$
after enlarging $C$. When $d+2m\le s$, the successive ratios also give
\[
 \frac{p_s(d+2m)}{p_s(d)}
 =\prod_{j=0}^{m-1}\left(1-\frac{2(d+2j+1)}{s+d+2j+2}\right)
 \le e^{-m(d+m)/(s+1)},
\]
and the ratio is zero when $d+2m>s$.
Thus $K_s(a,b)\ge cp_s(d)\min\{u,1\}$ with
$u=(a+1)(b+1)/s$. Finally use $\min\{u,1\}\ge ue^{-u}$ and
$d^2+(a+1)(b+1)\le(a+1)^2+(b+1)^2$.
\end{proof}

\begin{proposition}[Entropy from height moments]\label{prop:pap-two-grid}
For every probability law $\nu=f\pi_n$, put
$B=1+\nu V/N^2$ and $\mathcal E=\mathcal E_G(\sqrt f,\sqrt f)$. Then
\begin{equation}\label{eq:pap-two-grid}
 H(\nu\mid\pi_n)\le CB+CN\sqrt{B\mathcal E}.
\end{equation}
\end{proposition}
\begin{proof}
The case $N=2$ is trivial. Fix an integer $1\le k\le N/4$ and put $\ell=N/(2k)$. For an integer $v$
with $|v|\le\lfloor\ell/4\rfloor$, take the sites (\emph{knots}) $s_0=0$, $s_{2k}=N$ and
$s_j=\lfloor j\ell\rfloor+v$ for $1\le j\le2k-1$. Let $S_{\rm o}$ and $S_{\rm e}$ be the odd and
even interior knots, and $S_*=S_{\rm o}\cup S_{\rm e}$. For a set $S$ of knots, write $\nu_S$ and
$\pi_S$ for the laws of the heights $(h_s)_{s\in S}$ under $\nu$ and $\pi_n$, and
$H_S=H(\nu_S\mid\pi_S)$. Write $H=H(\nu\mid\pi_n)$.

\step{Conditioning on the two grids.}
For $S=S_{\rm o}$ or $S_{\rm e}$, the chain rule for entropy expresses $H-H_S$ as the relative
entropy of the conditional laws given the heights on $S$, averaged under $\nu_S$. Under $\pi_n$,
fixing the heights on $S$ leaves independent nonnegative bridges, each of length at most $C\ell$.
Apply Theorem~\ref{thm:bridge} to each bridge and tensorize. On the set of paths with heights $a$
on $S$, the conditional density is $f/m(a)$, where $m(a)=\nu_S(a)/\pi_S(a)$. Its energy carries a
factor $1/m(a)$, and averaging with weight $\nu_S(a)=\pi_S(a)m(a)$ cancels it. The resulting
energy uses only corner flips that preserve the heights on $S$, so it is at most $\mathcal E$. Thus
$H-H_S\le C\ell^2\mathcal E$ for each of the two grids.

To combine the two bounds, expand the three marginal entropies:
\[
 H_{S_{\rm o}}+H_{S_{\rm e}}-H_{S_*}
 =\nu\log\frac{\pi_{S_*}}{\pi_{S_{\rm o}}\pi_{S_{\rm e}}}
   -H(\nu_{S_*}\mid\nu_{S_{\rm o}}\otimes\nu_{S_{\rm e}}).
\]
The last entropy is nonnegative, and $H_{S_*}\le H$ by the chain rule. Adding the bounds for
$H-H_{S_{\rm o}}$ and $H-H_{S_{\rm e}}$ and using these two facts yields
\begin{equation}\label{eq:pap-grid-information}
 H\le C\ell^2\mathcal E+
 \nu\log\frac{\pi_{S_*}}{\pi_{S_{\rm o}}\pi_{S_{\rm e}}}.
\end{equation}

\step{Estimating the grid ratio.}
By the Markov property, each grid marginal is the product of the killed kernels between
consecutive knots, divided by $K_N(0,0)$. Apply the upper bound in~\eqref{eq:pap-killed-kernel} to
the joint grid and the lower bound to each of the two subgrids. Every interior height $h_{s_j}$
meets two kernels in the joint grid and two in the subgrid containing it, so the factors
$(h_{s_j}+1)^2$ cancel (Figure~\ref{fig:two-grid}). The joint grid has $2k$ segments and the two
subgrids have $2k+1$ in total. All segment lengths are comparable to $\ell$, so the remaining
prefactor is at most $C^{2k+1}\ell^{3/2}K_N(0,0)\le C^{2k+2}$. The exponential factors of the
lower bound give
\begin{equation}\label{eq:pap-grid-ratio}
 \log\frac{\pi_{S_*}}{\pi_{S_{\rm o}}\pi_{S_{\rm e}}}
 \le Ck+\frac C\ell\sum_{j=1}^{2k-1}(h_{s_j}+1)^2.
\end{equation}

\step{Averaging and choosing the grid size.}
There are at least $c\ell$ shifts $v$, and each site is a knot for at most two of them. Averaging
\eqref{eq:pap-grid-information} over $v$ and using~\eqref{eq:pap-grid-ratio}, the height
contribution is at most $C\ell^{-2}\sum_{i=1}^{N-1}\nu(h_i+1)^2$. Since $(h_i+1)^2\le2h_i^2+2$ and
$\ell=N/(2k)$,
\[
 H\le CBk^2+C(N/k)^2\mathcal E.
\]
If $H<C_0B$, this already gives~\eqref{eq:pap-two-grid}. If $H\ge C_0B$, take
$k=\lfloor a\sqrt{H/B}\rfloor$, with $a>0$ sufficiently small and then $C_0$ sufficiently large.
The bound $H\le\log C_n\le N\log2$ ensures $k\le N/4$, and $H\ge C_0B$ ensures $k\ge1$ and
$k\asymp\sqrt{H/B}$. Then $CBk^2\le H/2$ by the choice of $a$, and
$H/2\le C(N/k)^2\mathcal E\le CBN^2\mathcal E/H$, which is~\eqref{eq:pap-two-grid}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.66cm,y=.62cm,line cap=round,
 every node/.style={font=\small}]
\foreach \y/\lab/\col in {2/S_*/ncink,1/S_{\rm o}/nccopper,0/S_{\rm e}/ncblue}{
 \draw[\col,thick] (0,\y)--(12,\y);
 \node[left] at (-.35,\y) {$\lab$};
 \fill[ncink] (0,\y) circle (1.5pt) (12,\y) circle (1.5pt);
}
\foreach \x/\a in {2/a_1,6/a_3,10/a_5}{
 \fill[nccopper] (\x,2) circle (2.1pt) (\x,1) circle (2.1pt);
 \node[above,text=nccopper] at (\x,2.05) {$\a$};
}
\foreach \x/\a in {4/a_2,8/a_4}{
 \fill[ncblue] ({\x-.075},1.925) rectangle ({\x+.075},2.075);
 \fill[ncblue] ({\x-.075},-.075) rectangle ({\x+.075},.075);
 \node[above,text=ncblue] at (\x,2.05) {$\a$};
}
\foreach \x in {1,3,5,7,9,11}\node[above,font=\scriptsize,text=ncgray] at (\x,2.05) {$\ell$};
\foreach \x in {4,8}\node[above,font=\scriptsize,text=nccopper] at (\x,1.03) {$2\ell$};
\foreach \x in {2,6,10}\node[above,font=\scriptsize,text=ncblue] at (\x,.03) {$2\ell$};
\node[below] at (0,-.12) {$0$};
\node[below] at (12,-.12) {$N$};
\end{tikzpicture}
\caption{The joint grid and its odd and even subgrids. Each interior height
$a_j$ meets two kernels in the joint grid and two in exactly one subgrid,
so the factors $(a_j+1)^2$ cancel in $\pi_{S_*}/(\pi_{S_{\rm o}}\pi_{S_{\rm e}})$.
The joint grid has one fewer kernel than the two subgrids together.}
\label{fig:two-grid}
\end{figure}

\begin{corollary}[Diffusive entropy finishing]\label{prop:pap-finishing}
Suppose $\nu_t=\nu_0e^{tG}$ satisfies $\nu_tV\le BN^2$, $B\ge1$,
throughout $[t_0,t_0+s]$, where $s>0$. Then, for every $u\ge0$,
\begin{equation}\label{eq:pap-finishing}
 \begin{aligned}
 H(\nu_{t_0+s+uN^2}\mid\pi_n)&\le CB(1+N^2/s)e^{-cu},\\
 \|\nu_{t_0+s+uN^2}-\pi_n\|_{\rm TV}
 &\le C\sqrt{B(1+N^2/s)}\,e^{-cu}.
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
Write $f_t=d\nu_t/d\pi_n$, $H(t)=H(\nu_t\mid\pi_n)$ and
$\mathcal E(t)=\mathcal E_G(\sqrt{f_t},\sqrt{f_t})$. Throughout the interval the parameter
$1+\nu_tV/N^2$ of~\eqref{eq:pap-two-grid} is at most $2B$. If $H(t)\ge C_0B$, with $C_0$ large
enough to absorb the first term in~\eqref{eq:pap-two-grid}, then $H(t)/2\le CN\sqrt{B\mathcal E(t)}$.
Since $-H'(t)\ge4\mathcal E(t)$ by~\eqref{eq:pap-entropy-dissipation},
\begin{equation}\label{eq:pap-entropy-riccati}
 -H'(t)\ge\frac{cH(t)^2}{BN^2}.
\end{equation}
If the entropy drops below $C_0B$ during $[t_0,t_0+s]$, it stays there, so $H(t_0+s)\le C_0B$.
Otherwise~\eqref{eq:pap-entropy-riccati} holds throughout the interval, and integrating
$(1/H)'\ge c/(BN^2)$ gives $H(t_0+s)\le CBN^2/s$. In both cases $H(t_0+s)\le CB(1+N^2/s)$. The
contraction in~\eqref{eq:pap-entropy-dissipation} over the additional time $uN^2$ and Pinsker's
inequality $\|\nu-\pi_n\|_{\TV}\le\sqrt{H(\nu)/2}$ complete the proof.
\end{proof}

\subsection{Equilibrium moments}
\begin{lemma}\label{prop:area-moments}
There are absolute $c,C>0$ such that, with $V=\sum_{i=1}^{N-1}h_i^2$,
\begin{equation}\label{eq:area-second}
 \pi_n e^{cV/N^2}\le C.
\end{equation}
Consequently $\nu V\le CN^2[H(\nu)+1]$ for every probability law $\nu$.
\end{lemma}
\begin{proof}
Central binomial estimates and successive ratios give
$p_s(y)\le Cs^{-1/2}e^{-cy^2/s}$. The reflection identity at a zero endpoint gives
\[
 K_s(0,y)=\frac{2(y+1)}{s+y+2}p_s(y)\le C(y+1)s^{-3/2}e^{-cy^2/s}.
\]
Let $s_i=i(N-i)/N$. Splitting the path at $i$, applying this bound to both pieces and using
$K_N(0,0)\asymp N^{-3/2}$ yields
\[
 \pi_n(h_i=y)=\frac{K_i(0,y)K_{N-i}(y,0)}{K_N(0,0)}
 \le C\frac{(y+1)^2}{s_i^{3/2}}e^{-cy^2/s_i}.
\]
Since $1/2\le s_i\le N/4$, the bound remains summable uniformly in $i$ after multiplication by
$e^{c'y^2/N}$ for a small $c'>0$. Jensen's inequality now gives
$\pi_ne^{c'V/N^2}\le N^{-1}\sum_{i=0}^{N-1}\pi_ne^{c'h_i^2/N}\le C$.
For $g=c'V/N^2$, the variational inequality $\nu g\le H(\nu\mid\pi_n)+\log\pi_n(e^g)$ gives the
moment bound.
\end{proof}

\section{From heat tracking to cutoff}\label{sec:cutoff}
Write $\pi=\pi_n$, let $X_t$ be the chain with generator $G$,
and put $h_t=(h_i(X_t))_{i=0}^N$. Set
\[
 \Phi(h)=\sum_{i=1}^{N-1}\sin(\pi i/N)\,h_i,\qquad
 V(h)=\sum_{i=1}^{N-1}h_i^2,\qquad T:=N^2 .
\]
The cutoff argument uses three inputs. The first is a comparison of the heights with the heat
flow over one time interval of length $T$, with a contraction rate and errors that remain
controlled under iteration (Proposition~\ref{cut:heat-tracking}). The second converts a bound on
the second moment of the heights throughout such an interval into an entropy bound at its end
(Corollary~\ref{prop:pap-finishing}). These two estimates drive the iteration in
Section~\ref{sec:iteration}. For the upper bound, the contraction~\eqref{eq:pap-entropy-dissipation}
first brings every starting law into the range of the heat comparison; once the iteration yields
bounded entropy near $t_n$, the same contraction finishes the proof. For the lower bound, the third
input is a starting law in the same entropy range with a large first-mode coefficient $\Phi$
(Lemma~\ref{cut:midpoint}); the iteration tracks this coefficient.

For a law $\nu$ on Dyck paths write $H(\nu)=H(\nu\mid\pi)$.
Given an upper bound $E\ge H(\nu)+1$, define
\begin{equation}\label{cut:Lambda}
 \Lambda=\log(N/E).
\end{equation}
The heat comparison requires $\Lambda$ to exceed a fixed constant, that is, the entropy must be a
small fraction of $N$.

\subsection{The heat-tracking input}
The following estimate controls the heights over one interval of length $T$; its proof occupies
Section~\ref{sec:heat-proof}.

\begin{proposition}[Heat tracking]\label{cut:heat-tracking}
There are constants $\Lambda_*,N_*,K_1$ and coefficients
$d(\Lambda)\in[1,C]$ such that
$|d(\Lambda)-D_\infty|\le C\Lambda^{-60}$ and the following holds.
Let $N\ge N_*$, $E\ge H(\nu)+1$, and
$\Lambda=\log(N/E)\ge\Lambda_*$.
For $f=d\nu/d\pi$, put
\[
 \mathfrak B=E\Lambda^{10},\qquad
 \nu^{\rm tr}=\nu(\,\cdot\mid f\le e^{\mathfrak B}),\qquad
 S_t=e^{d(\Lambda)t\Delta_D}.
\]
Then
\begin{align}
 \|\nu^{\rm tr}-\nu\|_{\TV}&\le\Lambda^{-10},&
 d\nu^{\rm tr}/d\pi&\le e^{\mathfrak B+1},\label{cut:truncation}\\
 \mathbb E_{\nu^{\rm tr}}\sup_{t\le T}\|h_t-S_th_0\|_\infty^2
 &\le N(\Lambda^{-12}E+K_1^2).\label{cut:heat-tracking-bound}
\end{align}
\end{proposition}

We call $\nu^{\rm tr}$ the \emph{truncation} of $\nu$. The error in~\eqref{cut:heat-tracking-bound}
has an equilibrium contribution $O(\sqrt N)$ and a fraction $\Lambda^{-6}$ of the height scale
$\sqrt{NE}$ allowed by the entropy (Lemma~\ref{prop:area-moments}). To iterate it we need an
entropy bound at the start of each interval; Corollary~\ref{prop:pap-finishing} provides it from
the height moment over the preceding interval.

\subsection{Iteration at the heat rate}\label{sec:iteration}
We keep $T=N^2$ as the horizon of the heat comparison, and iterate over time intervals
(\emph{blocks}) of length $\tau=(D_\infty\lambda_N)^{-1}$, so that $cT\le\tau\le T$ and
$t_n=(\tau/2)\log N$. On one block the heat semigroup with coefficient $D_\infty$ contracts the
first mode by $e^{-1}$, so we prescribe entropy bounds that decrease by $e^{-2}$ per block.
Put $\Psi=N^{-3/2}\Phi$. Given $M\ge H(\nu_0)+1$, choose an absolute constant $A$ and set
\begin{equation}\label{cut:deterministic-scales}
 E_k=A(1+Me^{-2k}),\qquad \Lambda_k=\log(N/E_k),\qquad
 \epsilon_k=\Lambda_k^{-6}.
\end{equation}
Use the truncation of Proposition~\ref{cut:heat-tracking} with the bound $E_k$, and define
\begin{equation}\label{cut:law-recursion}
 \nu_{k+1}=\nu_k^{\rm tr}e^{\tau G},\qquad
 y_k=N^{-1}(\nu_kV)^{1/2}.
\end{equation}
This recursion can be realized on a single chain $X$ started from $\nu_0$. Let $f_k=d\nu_k/d\pi$
and define the events
\[
 \mathcal G_0=\Omega,\qquad
 \mathcal G_{k+1}=\mathcal G_k\cap
 \{f_k(X_{k\tau})\le e^{E_k\Lambda_k^{10}}\}.
\]
If $\mathcal L(X_{k\tau}\mid\mathcal G_k)=\nu_k$, the extra condition in $\mathcal G_{k+1}$ gives
$\mathcal L(X_{k\tau}\mid\mathcal G_{k+1})=\nu_k^{\rm tr}$. This event is determined at time $k\tau$,
so the Markov property gives $\mathcal L(X_{(k+1)\tau}\mid\mathcal G_{k+1})=\nu_{k+1}$. By
induction, $\mathcal L(X_{k\tau}\mid\mathcal G_k)=\nu_k$ for all $k$. Figure~\ref{fig:iteration}
summarizes the scheme.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.8cm,line cap=round]
\draw[ncgray,thick] (0,0)--(13,0);
\fill[ncgray!15] (0,-.18) rectangle (1.6,.18); \node[font=\scriptsize,ncgray] at (.8,.45) {burn-in};
\foreach \x in {1.6,3.2,4.8,6.4,8.0,9.6}{\draw[ncblue,thick] (\x,-.18)--(\x,.18);}
\foreach \x in {2.4,4.0,5.6,7.2,8.8}{\node[font=\scriptsize,ncblue] at (\x,.45) {$\tau$};}
\draw[nccopper,very thick] (10.6,-.3)--(10.6,.3); \node[font=\scriptsize,nccopper] at (10.6,.62) {$t_n$};
\draw[{Latex[length=1.3mm]}-{Latex[length=1.3mm]},nccopper] (9.6,-.5)--(11.6,-.5);
\node[font=\scriptsize,nccopper] at (10.6,-.85) {window $O(N^2)$};
\foreach \x/\h in {1.6/1.6,3.2/1.1,4.8/.72,6.4/.48,8.0/.33,9.6/.26,11.2/.22,12.8/.2}{\fill[ncblue!55] (\x-.12,1.1) rectangle (\x+.12,{1.1+\h});}
\node[font=\scriptsize,ncblue,align=left,anchor=west] at (11.0,2.3) {entropy bound $E_k$};
\node[font=\scriptsize,ncgray,anchor=west] at (0,-.85) {time};
\end{tikzpicture}
\caption{The iteration. After an initial interval of length $O(N^2)$ (the \emph{burn-in}), the time axis is cut into blocks of
length $\tau=(D_\infty\lambda_N)^{-1}$. On each block the heights are compared with the heat flow
(Proposition~\ref{cut:heat-tracking}), and the entropy bound $E_k$ for the next block decreases by
the factor $e^{-2}$ until it reaches a constant near $t_n$.}
\label{fig:iteration}
\end{figure}

\begin{lemma}[Iteration]\label{cut:recursion}
There is an absolute $R$ such that, if $\Lambda_0\ge R$ and $N$ is
sufficiently large, then for every $k\le\log N$,
\begin{align}
 \Sigma_k:=\sum_{j<k}\epsilon_j
 &\le C\Lambda_0^{-5},&
 \mathbb P(\mathcal G_k^c)
 &\le C\Lambda_0^{-9},
 \label{cut:recursion-errors}\\
 y_k&\le C(1+\sqrt Me^{-k}),& H(\nu_k)+1&\le E_k.
 \label{cut:recursion-moments}
\end{align}
In particular $\|\nu_k-\nu_0e^{k\tau G}\|_{\TV}\le\mathbb P(\mathcal G_k^c)$. The same
iteration tracks the first mode:
\begin{equation}\label{cut:mode-error}
 \bigl\|(\Psi(X_{k\tau})-e^{-k}\Psi(X_0))\mathbf1_{\mathcal G_k}\bigr\|_{L^2}
 \le C\bigl(1+\Sigma_ke^{-k}\sqrt M\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The idea is to use the entropy bound at the start of a block to apply
Proposition~\ref{cut:heat-tracking}, to obtain the height bound at its end by summing the errors
of all previous blocks with their heat contraction factors, and to convert the height bound
throughout the block into the entropy bound for the next block.

\step{Scales and truncation.}
Since $E_j=A+AMe^{-2j}\le A+E_0e^{-2j}$,
\[
 \Lambda_j\ge\min\{\Lambda_0+2j,\log(N/A)\}-\log2 .
\]
For $a>1$ this gives $\sum_{j<k}\Lambda_j^{-a}\le C_a\Lambda_0^{1-a}$ for $k\le\log N$: the terms
before the minimum reaches $\log(N/A)$ are bounded by an integral, and the remaining at most
$\log N$ terms contribute $C_a(\log N)^{1-a}$ for fixed $A$ and large $N$. Taking $a=6$ bounds
$\Sigma_k$, and $a=10$ controls the total loss to truncation. Indeed, whenever
$H(\nu_j)+1\le E_j$,~\eqref{cut:truncation} gives
\[
 \mathbb P(\mathcal G_{j+1}^c\mid\mathcal G_j)=\nu_j\bigl(f_j>e^{E_j\Lambda_j^{10}}\bigr)
 \le\Lambda_j^{-10}.
\]
Summing over the blocks for which the entropy bound has been proved gives the event bound
in~\eqref{cut:recursion-errors}, and $\mathbb P(\mathcal G_k)\ge1/2$ for $R$ large.

\step{Error over one block.}
Write $\mathsf S=e^{D_\infty\tau\Delta_D}$ and $\mathsf S^{(j)}_s=e^{d(\Lambda_j)s\Delta_D}$. Both
are contractions of $\ell^2$, and $\|\mathsf S\|_{\ell^2\to\ell^2}=e^{-1}$. On an eigenvector of
$-\Delta_D$ with eigenvalue $\lambda$, the difference $\mathsf S^{(j)}_\tau-\mathsf S$ acts by
$e^{-d(\Lambda_j)\tau\lambda}-e^{-D_\infty\tau\lambda}$. Both coefficients are at least one, so the
mean-value theorem bounds this by $|d(\Lambda_j)-D_\infty|\,\tau\lambda e^{-\tau\lambda}$. Thus
\begin{equation}\label{cut:speed-error}
 \|\mathsf S^{(j)}_\tau-\mathsf S\|_{\ell^2\to\ell^2}
 \le C\Lambda_j^{-60}.
\end{equation}
Assume $H(\nu_j)+1\le E_j$. On $\mathcal G_{j+1}$ the next block has the law of the chain started
from $\nu_j^{\rm tr}$, and $\tau\le T$, so~\eqref{cut:heat-tracking-bound} gives
\[
 \mathbb E\Bigl[\sup_{s\le\tau}
 \|h_{j\tau+s}-\mathsf S^{(j)}_sh_{j\tau}\|_\infty^2\Bigm|\mathcal G_{j+1}\Bigr]
 \le N(\epsilon_j^2E_j+K_1^2).
\]
At $s=\tau$, passing from the supremum norm to $\ell^2$ costs a factor $\sqrt N$. Write
$\|Y\|_{L^2(\ell^2)}^2=\mathbb E\sum_{i=1}^{N-1}Y_i^2$ and
\[
 D_j=h_{(j+1)\tau}-\mathsf Sh_{j\tau}
 =\bigl(h_{(j+1)\tau}-\mathsf S^{(j)}_\tau h_{j\tau}\bigr)+(\mathsf S^{(j)}_\tau-\mathsf S)h_{j\tau}.
\]
The first term has $N^{-1}$ times its conditional $L^2(\ell^2)$ norm at most
$\epsilon_j\sqrt{E_j}+K_1$. For the second, Lemma~\ref{prop:area-moments} gives
$y_j\le C\sqrt{E_j}$, and truncation keeps at least half of the mass, so
$\nu_j^{\rm tr}V\le2\nu_jV$; by~\eqref{cut:speed-error}, $N^{-1}$ times its conditional norm is at
most $C\Lambda_j^{-60}\sqrt{E_j}$. Hence
\[
 N^{-1}\|D_j\mathbf1_{\mathcal G_{j+1}}\|_{L^2(\ell^2)}\le C(\epsilon_j\sqrt{E_j}+1).
\]

\step{Accumulation and the height bound.}
Suppose the entropy bound has been proved for all $j<k$. The identity
$h_{k\tau}-\mathsf S^kh_0=\sum_{j<k}\mathsf S^{k-1-j}D_j$ holds along each trajectory. Since
$\mathcal G_k\subset\mathcal G_{j+1}$, restricting an error to $\mathcal G_k$ can only decrease
its norm, and Minkowski's inequality gives
\begin{align*}
 N^{-1}\|(h_{k\tau}-\mathsf S^kh_0)\mathbf1_{\mathcal G_k}\|_{L^2(\ell^2)}
 &\le C\sum_{j<k}e^{-(k-1-j)}(1+\epsilon_j\sqrt{E_j})\\
 &\le C\bigl[1+\sqrt A\,\Sigma_k(1+e^{-k}\sqrt M)\bigr].
\end{align*}
The constant terms sum geometrically; for the relative errors use
$\sqrt{E_j}\le\sqrt A(1+\sqrt Me^{-j})$ and $e^{-(k-1-j)}e^{-j}=e^{1-k}$. Adding
$N^{-1}\|\mathsf S^kh_0\|_{L^2(\ell^2)}\le e^{-k}y_0\le Ce^{-k}\sqrt M$ and dividing by
$\mathbb P(\mathcal G_k)^{1/2}\ge2^{-1/2}$ yields
\[
 y_k\le(B_0+C\sqrt A\,\Sigma_k)z_k,\qquad z_k=1+e^{-k}\sqrt M,
\]
for an absolute constant $B_0$.

\step{Closing the entropy induction.}
To apply Corollary~\ref{prop:pap-finishing} on block $j$ we need the height moment throughout the
block. Given $\mathcal G_{j+1}$, the law at time $j\tau+s$ is $\nu_j^{\rm tr}e^{sG}$. The heat
comparison for this law, the $\ell^2$ contraction of $\mathsf S^{(j)}_s$, and
$\nu_j^{\rm tr}V\le2\nu_jV$ give
\[
 \sup_{0\le s\le\tau}N^{-1}\bigl((\nu_j^{\rm tr}e^{sG})V\bigr)^{1/2}
 \le C(1+y_j+\epsilon_j\sqrt{E_j}).
\]
Corollary~\ref{prop:pap-finishing}, with $B$ the square of the right side, interval length
$\tau\asymp N^2$ and $u=0$, gives
\[
 H(\nu_{j+1})+1\le C_1(1+y_j+\epsilon_j\sqrt{E_j})^2.
\]
Let $B_1=B_0+C$, so that $y_j\le B_1z_j$ whenever $\sqrt A\,\Sigma_j\le1$. Choose $A\ge1$ with
$2e^2C_1(2+B_1)^2\le A$, and then $R$ and $N$ so large that $\sqrt A\sum_{j<\log N}\epsilon_j\le1$
and the truncation bounds apply. Then $\epsilon_j\sqrt{E_j}\le z_j$, and
$z_j^2\le2e^2(1+Me^{-2(j+1)})$ gives $H(\nu_{j+1})+1\le E_{j+1}$. The base case is
$M\ge H(\nu_0)+1$. This closes the induction and
proves~\eqref{cut:recursion-errors}--\eqref{cut:recursion-moments}.

For the total-variation bound, decompose the law of $X_{k\tau}$ according to $\mathcal G_k$ and its
complement. For~\eqref{cut:mode-error}, note that the first sine vector is an eigenvector of
$\mathsf S$ with eigenvalue $e^{-1}$ and has $\ell^2$ norm at most $\sqrt N$; projecting the
accumulated error onto it and using $\sqrt A\,\Sigma_k\le1$ gives the bound.
\end{proof}

\begin{corollary}[Bounded entropy near cutoff]\label{cut:bounded-entropy}
For every fixed $\rho>0$ and $u\in\mathbb R$, and all sufficiently large
$N$, every law $\delta_xe^{(t_n+uT)G}$ is within $\rho$ in total variation of a law
with entropy at most $C_{\rho,u}$, uniformly over $x$.
\end{corollary}
\begin{proof}
The largest initial entropy is $\log C_n\le N\log2$. By the contraction
in~\eqref{eq:pap-entropy-dissipation}, after a time $s_0=C_\rho T$ (the \emph{burn-in}) the law
$\nu_0=\delta_xe^{s_0G}$ satisfies $H(\nu_0)+1\le M\le N$, where $M/N$ is as small as we wish by
choosing $C_\rho$ large. In particular $\Lambda_0=\log(N/[A(1+M)])$ meets the requirement of
Lemma~\ref{cut:recursion}, and the truncation loss in~\eqref{cut:recursion-errors} is at most
$\rho$. Take $k=\lfloor(t_n+uT-s_0)/\tau\rfloor$, which for large $N$ lies in $[0,\log N]$. Since
$k=\frac12\log N+O_{\rho,u}(1)$ and $M\le N$,~\eqref{cut:recursion-moments} gives
$H(\nu_k)\le C_{\rho,u}$, and at time $s_0+k\tau$ the law of the chain is within $\rho$ of $\nu_k$.
Evolving both laws for the remaining time in $[0,\tau)$ preserves both the approximation and the
entropy bound.
\end{proof}

\subsection{The cutoff window}
Fix $\eta\in(0,1)$. We prove the continuous-time cutoff assertion of
Theorem~\ref{thm:main} by showing
$d_n(t_n+C_\eta N^2)\le\eta$ and
$d_n(t_n-C_\eta N^2)\ge1-\eta$ for some $C_\eta$ and all large $N$.
\begin{proof}[Upper cutoff bound in Theorem~\ref{thm:main}]
By Corollary~\ref{cut:bounded-entropy} with $u=0$ and $\rho=\eta/2$, the law at time $t_n$ from any
initial state is within $\eta/2$ of a law with entropy at most $C_\eta$. After a further time
$C'_\eta T$ the contraction~\eqref{eq:pap-entropy-dissipation} brings this entropy below
$\eta^2/2$, and Pinsker's inequality bounds the distance from $\pi$ by $\eta/2$. The initial
approximation error does not grow, since total variation contracts.
\end{proof}

For the lower bound we need an initial law with a large first mode and an entropy small enough for
Lemma~\ref{cut:recursion}. Fix $a\in(0,1/8]$, put $m=\lfloor N/4\rfloor$,
and choose $y\equiv m\pmod2$ with $|y-aN|\le2$. Define the event that the path is at height $y$ at
sites $m$ and $N-m$ and stays above $y$ in between,
\[
 \mathcal P_a=\{h_m=h_{N-m}=y,\ \min_{m\le i\le N-m}h_i\ge y\},
 \qquad \nu^{(a)}=\pi(\,\cdot\mid\mathcal P_a),\qquad b_N=a\sqrt N.
\]
\begin{lemma}[A raised middle excursion]\label{cut:midpoint}
There are absolute $c,C>0$ such that, for every fixed $a\in(0,1/8]$
and all sufficiently large $N$,
\begin{equation}\label{cut:midpoint-bounds}
 H(\nu^{(a)})\le Ca^2N,\qquad \Psi\ge cb_N
 \quad\nu^{(a)}\text{-almost surely}.
\end{equation}
\end{lemma}
\begin{proof}
On $\mathcal P_a$ the first and last pieces are nonnegative bridges between heights $0$ and $y$,
and subtracting $y$ from the middle piece leaves a nonnegative bridge from $0$ to $0$
(Figure~\ref{fig:plateau-seed}). The Markov property therefore gives
\[
 \pi(\mathcal P_a)=
 \frac{K_m(0,y)^2K_{N-2m}(0,0)}{K_N(0,0)}
 \ge e^{-Ca^2N-C\log N},
\]
where the inequality follows from Lemma~\ref{lem:pap-killed-kernel}: the two outer kernels cost
$C(y+1)^2/m=O(a^2N+1)$ in the exponent and the prefactors cost a power of $N$. Since $\nu^{(a)}$
has density $\mathbf1_{\mathcal P_a}/\pi(\mathcal P_a)$, its entropy is
$-\log\pi(\mathcal P_a)\le Ca^2N$ for fixed $a$ and large $N$.
On the middle third of the path, $h_i\ge y\ge aN/2$ and
$\sin(\pi i/N)\ge1/2$; summing these terms in $\Psi$ proves the second bound.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.12cm,y=.14cm,line cap=round,line join=round,
 every node/.style={font=\small}]
\fill[nccopper!8] (16,0) rectangle (48,8);
\draw[ncgray!50] (0,0)--(64,0);
\draw[nccopper!65,densely dashed] (0,8)--(48,8);
\draw[ncgray!60,densely dashed] (16,0)--(16,8) (48,0)--(48,8);
\draw[ncgray,thick] (0,0) -- (1,1) -- (2,2) -- (3,3) -- (4,2) -- (5,3) -- (6,4) -- (7,3) -- (8,4) -- (9,5) -- (10,6) -- (11,5) -- (12,6) -- (13,7) -- (14,6) -- (15,7) -- (16,8);
\draw[nccopper,very thick] (16,8) -- (17,9) -- (18,10) -- (19,11) -- (20,10) -- (21,11) -- (22,10) -- (23,9) -- (24,8) -- (25,9) -- (26,10) -- (27,11) -- (28,10) -- (29,9) -- (30,8) -- (31,9) -- (32,8) -- (33,9) -- (34,10) -- (35,9) -- (36,8) -- (37,9) -- (38,10) -- (39,11) -- (40,12) -- (41,11) -- (42,10) -- (43,9) -- (44,8) -- (45,9) -- (46,10) -- (47,9) -- (48,8);
\draw[ncgray,thick] (48,8) -- (49,7) -- (50,6) -- (51,7) -- (52,6) -- (53,5) -- (54,6) -- (55,5) -- (56,4) -- (57,3) -- (58,4) -- (59,3) -- (60,2) -- (61,3) -- (62,2) -- (63,1) -- (64,0);
\fill[nccopper] (16,8) circle (2pt) (48,8) circle (2pt);
\node[left] at (0,8) {$y$};
\node[below] at (0,0) {$0$};
\node[below] at (16,0) {$m$};
\node[below] at (48,0) {$N-m$};
\node[below] at (64,0) {$N$};
\node[nccopper,font=\small\itshape] at (32,3.5) {excluded};
\node[above,font=\scriptsize] at (8,13) {$K_m(0,y)$};
\node[above,nccopper,font=\scriptsize] at (32,13) {$K_{N-2m}(0,0)$};
\node[above,font=\scriptsize] at (56,13) {$K_m(y,0)$};
\end{tikzpicture}
\caption{Conditioning the middle part of the path to stay above $y$ forces a large
first-mode coefficient. The three bridge kernels give the exact probability of the event.}
\label{fig:plateau-seed}
\end{figure}

\begin{proof}[Lower cutoff bound in Theorem~\ref{thm:main}]
Choose $R$ large and then $a$ small enough that $\nu_0=\nu^{(a)}$ and $M=C(a^2N+1)$ give
$\Lambda_0\ge R$ for all large $N$. Start the chain from $\nu_0$ and put $z=ce^{-k}b_N/2$, with $c$
from Lemma~\ref{cut:midpoint}. Since $e^{-k}\Psi(X_0)\ge2z$, on $\mathcal G_k$ the event
$\{\Psi(X_{k\tau})<z\}$ requires an error of at least $z$ in~\eqref{cut:mode-error}. Together
with~\eqref{cut:recursion-errors}, Chebyshev's inequality gives
\[
 \mathbb P(\Psi(X_{k\tau})<z)
 \le C\Lambda_0^{-9}+Cz^{-2}(1+\Sigma_ke^{-k}\sqrt M)^2,
\]
where $\sqrt M\le Cb_N$ for fixed $a$ and large $N$, and $\Sigma_k\le CR^{-5}$. Under $\pi$,
Cauchy--Schwarz gives $\Psi^2\le V/N^2$, so Lemma~\ref{prop:area-moments} and Markov's inequality
give $\pi(\Psi\ge z)\le Cz^{-2}$. Consequently, whenever $e^{-k}b_N\ge g$,
\[
 \mathbb P(\Psi(X_{k\tau})<z)+\pi(\Psi\ge z)
 \le C(R^{-9}+g^{-2}).
\]
Choose $R$, then $a$, then $g$ so that the right side is at most $\eta$, and take $N$ large. The
event $\{\Psi\ge z\}$ then separates the law at time $k\tau$ from $\pi$ by at least $1-\eta$, and
convexity of the distance in the initial law gives $d_n(k\tau)\ge1-\eta$.
Since $e^{-t_n/\tau}b_N=a$, the choice $k=\lfloor t_n/\tau-\log(g/a)\rfloor$ gives
$e^{-k}b_N\ge g$ and $k\tau\ge t_n-C_\eta T$. Monotonicity of $d_n$ proves the lower bound.
\end{proof}

\begin{proof}[Remaining assertions of Theorem~\ref{thm:main} for $G$]
Fix $\varepsilon\in(0,1/2)$. By the two bounds just proved, $\tmix^G(\varepsilon)$ and
$\tmix^G(1-\varepsilon)$ lie in $[t_n-A_\varepsilon T,t_n+A_\varepsilon T]$ for some
$A_\varepsilon$. Put $\Delta=1-2\varepsilon$, $\rho=\Delta/16$, and
$s_*=t_n-(A_\varepsilon+1)T$. Corollary~\ref{cut:bounded-entropy} gives, for each $x$, a law
within $\rho$ of $\delta_xe^{s_*G}$ with entropy bounded in terms of $\varepsilon$. Conditioning it
on a density bound $e^{\mathfrak b}$ discards mass at most $(H+1/e)/\mathfrak b$; a large
$\mathfrak b$ depending on $\varepsilon$ gives laws $\xi_x$ within $2\rho$ of $\delta_xe^{s_*G}$
with $\|d\xi_x/d\pi\|_2\le C_\varepsilon$.

For $t\ge t_n-A_\varepsilon T$ we have $t-s_*\ge T$. On an eigenspace of $-G$ with eigenvalue
$\lambda$, the difference of the evolutions of $\xi_x$ up to times $t+h$ and $t$ acts by a factor
at most $e^{-T\lambda}(1-e^{-h\lambda})\le h/T$ in absolute value. Bounding total variation by the
$L^2(\pi)$ norm of the density difference gives
\[
 \|\xi_xe^{(t+h-s_*)G}-\xi_xe^{(t-s_*)G}\|_{\TV}
 \le C_\varepsilon h/T .
\]
The approximation by $\xi_x$ costs $2\rho$ at each of the two times, so maximizing over $x$ gives
\begin{equation}\label{cut:window-modulus}
 d_n(t)-d_n(t+h)\le4\rho+C_\varepsilon h/T.
\end{equation}
By continuity, $d_n$ drops by exactly $\Delta$ between the two mixing times; hence their difference
is at least $c_\varepsilon T$.

For the relaxation time, take $\varepsilon=1/4$ and write $\gamma=\mathrm{gap}(-G)$. Over the time
$t-s_*\ge T$ the centred densities of $\xi_x$ contract in $L^2(\pi)$ by $e^{-\gamma T}$, so
$d_n(t)\le2\rho+Ce^{-\gamma T}$ throughout $[t_n-A_\varepsilon T,t_n+A_\varepsilon T]$. At
$t=\tmix^G(3/4)$ the left side equals $3/4$, which forces $\gamma T\le C$. The reverse bound
$\gamma T\ge c$ is the Poincar\'e inequality after~\eqref{eq:pap-entropy-dissipation}.
\end{proof}

\subsection{The proposal clock}\label{sec:time-conversion}
\begin{proposition}\label{prop:sharp-clock-conversion}
Put $a_n=n(n-1)$. For all $n\ge5$ and every integer $m\ge0$,
\begin{equation}\label{eq:sharp-clock-conversion}
 \sup_x\|P^m(x,\cdot)-e^{(m/a_n)G}(x,\cdot)\|_{\TV}
 \le\frac4{n-1}.
\end{equation}
Consequently the proposal chain has cutoff at $a_nt_n$ with a window
of order $n^4$, and $t_{\rm rel}(P)=a_nt_{\rm rel}(G)$.
\end{proposition}
\begin{proof}
There are at most $2N$ legal gates at any state, so $R=I+G/(2N)$ is a stochastic matrix. With
$q=2N/a_n=4/(n-1)\le1$, one has $P=(1-q)I+qR$ and $G=2N(R-I)$. The binomial expansion and the
exponential series give
\[
 P^m=\mathbb ER^{\operatorname{Bin}(m,q)},\qquad
 e^{(m/a_n)G}=\mathbb ER^{\operatorname{Poisson}(mq)}.
\]
From a fixed $x$, both laws are images of the two count distributions under the same kernel
$j\mapsto R^j(x,\cdot)$. Total variation contracts under this kernel, and the
binomial--Poisson distance is at most $(1-e^{-mq})q\le q$~\cite[Theorem~1]{BarbourHall1984}. This
proves~\eqref{eq:sharp-clock-conversion}.

Taking the worst initial state and allowing one step for rounding gives
\[
 a_n\tmix^G(\varepsilon+q)-1
 \le\tmix^P(\varepsilon)
 \le a_n\tmix^G(\varepsilon-q)+1.
\]
For fixed $\varepsilon$, the levels $\varepsilon\pm q$ lie in a fixed compact subset of $(0,1)$
for large $n$, which gives the location and the upper bound on the window. For fixed
$\varepsilon<\varepsilon'<1/2$ and $n$ so large that $\varepsilon+q\le\varepsilon'$, monotonicity of
mixing times in their level gives
\[
 \tmix^P(\varepsilon)-\tmix^P(1-\varepsilon)
 \ge a_n\bigl[\tmix^G(\varepsilon')-\tmix^G(1-\varepsilon')\bigr]-2,
\]
which is at least $c_\varepsilon n^4$ by the continuous-time lower bound on the window. Finally
$I-P=(-G)/a_n$, so the spectral gaps differ by the factor $a_n$.
\end{proof}

\section{Proof of the heat approximation}\label{sec:heat-proof}
We prove Proposition~\ref{cut:heat-tracking}. We first obtain an approximate description of the
drift caused by gates of small order (Theorem~\ref{local:theorem}) and an energy bound showing that
long mountains are rare (Lemma~\ref{dyn:mountain-capacity}).
Sections~\ref{cut:strategy}--\ref{cut:flows-section} fix the scales, restrict attention to paths on
which the local description applies, and turn energy bounds into estimates along the trajectory.
Sections~\ref{cut:equation-section}--\ref{sec:completion} assemble these estimates using the heat
kernel, and treat the wall by a separate comparison.

\subsection{The local corrector}\label{sec:local-input}
On a block of $L$ consecutive increments put $M_L=\sum_{i=1}^Li\eta_i$ and $a=\eta_L-\eta_1$.
Exchanging the adjacent increments at $i,i+1$ changes $M_L$ by $\eta_i-\eta_{i+1}$. Hence, when all
internal corner flips are allowed (no wall), their contributions telescope: if $A_{0,L}$ is minus
the corner-flip generator on the block, then $A_{0,L}M_L=a$. For the heights this identity says
that the corner-flip drift is a discrete Laplacian, with an additional term for the flips forbidden
by the wall (see~\eqref{cut:equation} below).

For a gate of positive order, the contribution of the two exchanged increments also depends on the
mountain between them, and the identity fails. The next theorem restores it approximately: it adds
to $M_L$ a sum of translates of a bounded local function and replaces the coefficient $1$ by
$d_r$. The error is small in the dual Dirichlet norm, which is what is needed to test it against
functions of a block without a pointwise estimate.

Let $A_{K,L}$ be minus the generator of the gates of order at most $K$ contained in $[1,L]$, each at
rate one, without a wall, under the canonical law $\mu_{L,m}$. For a local function $\phi$ whose
dependence set lies in a prescribed interval (its \emph{window}) $I$, let $\Gamma_{\rm op}\phi$ be
the sum of the translates of $\phi$ whose entire window lies in $[1,L]$. Let $D_K$ be the value of
the variational formula~\eqref{eq:Dinfty} with the sum restricted to $0\le k\le K$. We call the
particle number $m$ of $\mu_{L,m}$ the \emph{density sector}.

\begin{theorem}[Local corrector]\label{local:theorem}
For every fixed $C_0>0$, there are $C,\kappa>0$ such that, for all
large $r$, $K=\lceil C_0\log r\rceil$, and even $L\asymp r^{32}$,
there are an interval $I_r$ with $2\le |I_r|\le r$ and a function
$\phi_r$ such that, with $d_r=D_K\in[1,C]$,
\[
 \supp\phi_r\subset I_r,\qquad
 \|\phi_r\|_\infty\le Cr^{1/2}\log^2r\le Cr^3,
\]
and, simultaneously for all density sectors with $|m/L-1/2|\le r^{-5}$,
\begin{equation}\label{local:T}
 \frac1L\|d_ra-A_{K,L}(M_L+\Gamma_{\rm op}\phi_r)\|_{-1,A_{K,L}}^2
 \le Cr^{-\kappa},\qquad
 \cE_{A_{K,L}}(M_L+\Gamma_{\rm op}\phi_r)\le CL.
\end{equation}
For sufficiently large fixed $C_0$, also $|d_r-D_\infty|\le Cr^{-\kappa}$.
\end{theorem}
The construction is given in Appendices~\ref{wb:section}--\ref{local:bounded-section},
and the estimate of $d_r$ in Proposition~\ref{prop:bulk-coefficient}. The first bound
in~\eqref{local:T} controls the drift error on the blocks where the local description applies,
in~\eqref{cut:block-potential}; the second controls the jumps of the corrected moment,
in~\eqref{cut:block-bracket}.

\subsection{Long mountains are rare}
Two paths related by a legal gate form an \emph{edge} of the chain.

\begin{lemma}[An energy bound for long mountains]\label{dyn:mountain-capacity}
Let $\mathsf m_{a,k}$ indicate that the increments beginning at $a$ form the mountain
$U^kD^k$. For $k\ge16$, there is a collection $\mathcal T_{a,k}$ of edges, each exchanging two
increments inside this mountain, such that for every real function $v$,
\[
 \pi(v^2\mathsf m_{a,k})\le Ce^{-ck}\pi(v^2)
       +\frac Ck\sum_{\{x,y\}\in\mathcal T_{a,k}}
                     \pi(x)(v(y)-v(x))^2.
\]
Every edge in $\mathcal T_{a,k}$ exchanges increments placed symmetrically about the midpoint of
the mountain, and has gate order between $ck$ and $Ck$, with absolute positive constants.
\end{lemma}
\begin{proof}
Fix all increments outside the central part of the mountain of semilength $m=\lfloor k/2\rfloor$.
This central part starts at height at least $k-m\ge m$. With $\ell=\lfloor m/2\rfloor$, form a path for each
$S\subseteq\{1,\ldots,\ell\}$ by reversing the two increments of each symmetric pair indexed by
$S$, where the pairs are indexed from the outside in. These paths are nonnegative, because the
central part starts at height at least $m$ and has only $m$ down-steps.

Join each nonempty $S$ to $S\setminus\{\max S\}$; this makes the sets $S$ the vertices of a tree
rooted at $\varnothing$ (Figure~\ref{fig:mountain-tree}). When an index $j$ larger than all
selected indices is added, the increments strictly inside pair $j$ still form a mountain, so the
step is a legal gate of order $m-j$, which is comparable to $k$.

To spread the mass of the root, choose a first index $J$ uniformly from $\{1,\ldots,q\}$, where
$q=\lfloor\ell/2\rfloor$, and include each index larger than $J$ independently with probability
$1/2$. Let $\zeta$ be the resulting law on the vertices, and $\theta(e)$ the mass that $\zeta$
sends through the edge $e$ of the tree along the paths from the root. Then
$\max_S\zeta(S)\le q^{-1}2^{-(\ell-q)}\le Ce^{-ck}$. For each first index $J$, the first edge
carries $1/q$, and each of the $2^{d-1}$ edges ending at largest index $J+d$ carries $1/(q2^d)$.
Hence
\[
 \sum_e\theta(e)^2\le
 \sum_{J=1}^q\frac1{q^2}\Bigl(1+\sum_{d\ge1}2^{d-1}4^{-d}\Bigr)
 \le\frac Ck.
\]
Orient the edges away from the root and write $\nabla_ev$ for the increment of $v$ along $e$.
Averaging the telescoping identity along the paths from the root gives
\[
 v(\varnothing)=\sum_S\zeta(S)v(S)-\sum_e\theta(e)\nabla_ev.
\]
Jensen's inequality bounds the square of the first sum by $\sum_S\zeta(S)v(S)^2$, and
Cauchy--Schwarz bounds the square of the second by $(C/k)\sum_e(\nabla_ev)^2$. Multiply by the
common stationary mass of the paths and sum over the fixed outside increments. For fixed $a,k$,
the full path determines both the outside increments and the set $S$, so each path is counted at
most once. This gives the two terms in the assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,
 every node/.style={font=\small},
 arr/.style={-{Latex[length=1.5mm]},ncgray!80}]
\begin{scope}[scale=.8]
 \fill[ncblue!7] (1.2,-2.4) rectangle (3.6,-1.2);
 \draw[ncgray!45] (0,-2.4)--(4.8,-2.4);
 \draw[ncgray,thick] (0,-2.4)--(1.2,-1.2) (3.6,-1.2)--(4.8,-2.4);
 \draw[ncblue,very thick] (1.2,-1.2)--(2.4,0)--(3.6,-1.2);
 \draw[ncgray,dashed] (1,-1.2)--(3.8,-1.2);
 \draw[<->,ncgray] (.7,-2.4)--(.7,-1.2);
 \node[left,font=\scriptsize] at (.65,-1.8) {$\ge m$};
 \foreach \j in {1,2,3}{
  \pgfmathsetmacro{\x}{1.2+.15*(\j-1)}
  \pgfmathsetmacro{\y}{-1.2+.15*(\j-1)}
  \draw[nccopper,line width=2pt] (\x,\y)--({\x+.15},{\y+.15})
       ({4.8-\x},\y)--({4.65-\x},{\y+.15});
  \draw[nccopper!70,dotted] ({\x+.075},{\y+.075})--({4.725-\x},{\y+.075});
 }
 \node[above,font=\scriptsize,text=ncblue] at (2.4,.12) {central part};
 \draw[<->,ncgray] (1.2,-2.7)--(3.6,-2.7);
 \node[below,font=\scriptsize] at (2.4,-2.72) {$2m$ increments};
\end{scope}
\begin{scope}[shift={(5.1,.1)},x=.92cm,y=.65cm,
 every node/.append style={fill=white,inner sep=2pt}]
 \node (e) at (3,0) {$\varnothing$};
 \node (a) at (1.4,-1) {$\{1\}$};
 \node (b) at (3,-1) {$\{2\}$};
 \node (c) at (4.6,-1) {$\{3\}$};
 \node (ab) at (.7,-2) {$\{1,2\}$};
 \node (ac) at (2.1,-2) {$\{1,3\}$};
 \node (bc) at (3.7,-2) {$\{2,3\}$};
 \node (abc) at (.7,-3) {$\{1,2,3\}$};
 \draw[arr,nccopper,thick] (e)--node[above left,font=\scriptsize] {$1/q$} (a);
 \draw[arr] (e)--(b);\draw[arr] (e)--(c);
 \draw[arr,nccopper,thick] (a)--node[left,font=\scriptsize] {$1/(2q)$} (ab);
 \draw[arr] (a)--(ac);\draw[arr] (b)--(bc);
 \draw[arr,nccopper,thick] (ab)--node[left,font=\scriptsize] {$1/(4q)$} (abc);
 \node[align=left,font=\scriptsize] at (3.8,-3)
 {add larger\\indices};
\end{scope}
\end{tikzpicture}
\caption{The outer part of the mountain lifts the central part to height at least $m$,
so reversing any selected symmetric pairs (copper) keeps the path nonnegative.
Adding a larger index leaves a mountain inside the new pair, so it is a legal gate; these gates
are the edges of the tree on the right. The highlighted masses illustrate the geometric decay
that gives total squared mass $O(1/k)$.}
\label{fig:mountain-tree}
\end{figure}

\subsection{Parameters}\label{cut:strategy}
Fix $C_0$ large enough for Theorem~\ref{local:theorem} and such that, with $c$ from
Lemma~\ref{dyn:mountain-capacity},
\begin{equation}\label{cut:C0}
 (K_0^2+r^8)e^{-cK_0}\le r^{-60},\qquad K_0=\lceil C_0\log r\rceil .
\end{equation}
Gates of order at most $K_0$ are called \emph{short}, and the others \emph{long}.
Let $0<\kappa\le1$ be the exponent in Theorem~\ref{local:theorem}, decreasing it if
necessary, and fix $p\ge\max\{60/\kappa,5\}$. Over the horizon $T=N^2$ we use the following scales.
\begin{table}[ht]
\centering\small
\caption{Scales for one interval of length $T=N^2$.}\label{cut:table}
\begin{tabular}{@{}lll@{}}\toprule
quantity & choice & role\\\midrule
$r$ & $\Lambda^p$ & range of the corrector $\phi_r$\\
$K_0$ & $\lceil C_0\log r\rceil$ & largest order of a short gate\\
$L$ & even, $r^{32}\le L<r^{32}+2$ & length of a block of increments\\
$\mathfrak B$ & $E\Lambda^{10}$ & logarithm of the density cutoff\\
mass loss & $\Lambda^{-10}$ & truncation\\
relative error & $\Lambda^{-6}$ & heat tracking\\\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

Set $d(\Lambda)=d_r$; Theorem~\ref{local:theorem} gives
$|d(\Lambda)-D_\infty|\le Cr^{-\kappa}\le C\Lambda^{-60}$. We take $\Lambda_*$ and $N_*$
sufficiently large for the estimates below. Since $E\ge1$, we have $\Lambda\le\log N$, so $L$ is
at most a fixed power of $\log N$ and in particular $L\le N^{1/4}$. We use the elementary bounds
\begin{equation}\label{cut:ledger-rules}
 \log N\le2\Lambda E,\qquad
 P(\Lambda)E^2+P(\log N)E\le N\Lambda^{-50}E,
\end{equation}
where $P$ denotes any fixed polynomial used in the proof. The first follows from
$\log N=\Lambda+\log E$ and $\log E\le E-1$. For the second, divide by $N\Lambda^{-50}E$ and use
$E/N=e^{-\Lambda}$ and $\Lambda\le\log N$: the resulting terms are at most
$P(\Lambda)\Lambda^{50}e^{-\Lambda}$ and $P(\log N)(\log N)^{50}/N$. The thresholds are chosen
after the finitely many polynomials have been fixed.

\subsection{Typical paths}\label{sec:localization}
Cut the increments into consecutive blocks $[a+1,b]$ of length $L$, with a shorter final block if
needed, and put
\[
 \mathcal B_L=\sum_{[a+1,b]}\frac{(h_b-h_a)^2}{b-a},\qquad
 \mathcal O_L=\#\{1\le i<N:h_i\le L\}.
\]
The first statistic measures the squared deviations of the block densities from $1/2$, weighted by
the block lengths; the second counts the sites near the wall. We shall work on trajectories along
which both remain controlled throughout an interval of length $T$.

\begin{lemma}[Typical paths]\label{cut:localization}
For absolute $c,C>0$,
\begin{equation}\label{cut:spatial-moments}
 \pi e^{c\mathcal B_L}\le CN^{3/2}e^{CN/L},\qquad
 \pi e^{c\mathcal O_L/(L+1)^2}\le CN^{3/2}.
\end{equation}
Fix a sufficiently large absolute $C_*$ and define
\begin{equation}\label{cut:good-set}
 \mathcal K_{L,\mathfrak B}=
 \{\mathcal B_L\le C_*(N/L+\mathfrak B+\log N),\quad
   \mathcal O_{2L}\le C_*L^2(\mathfrak B+\log N)\}.
\end{equation}
If $d\nu/d\pi\le e^{\mathfrak B}$, the first exit time $\zeta$ from $\mathcal K_{L,\mathfrak B}$
satisfies
\begin{equation}\label{cut:good-event}
 \mathbb P_\nu(\zeta\le N^2)\le N^{-20}.
\end{equation}
\end{lemma}
\begin{proof}
Under independent fair increments, the variables $(h_b-h_a)/\sqrt{b-a}$ are independent over the
blocks and uniformly subgaussian, so for small $c$ each $e^{c(h_b-h_a)^2/(b-a)}$ has mean at most
an absolute constant. Multiplying over the $\lceil N/L\rceil$ blocks bounds the exponential moment
of $\mathcal B_L$ by $e^{C\lceil N/L\rceil}$, and conditioning on the Dyck event costs at most
$(C_n2^{-N})^{-1}\le CN^{3/2}$.

For the second inequality, let $P$ be the transition kernel of simple random walk on
$\mathbb Z_{\ge0}$ killed at $-1$, and extend functions by $g(-1)=0$. Cauchy--Schwarz along the
increments from $-1$ to $k$, summed over $k$, gives
\[
 \sum_{k=0}^Lg(k)^2\le(L+1)(L+2)\langle g,(I-P)g\rangle.
\]
Let $U$ be multiplication by $\mathbf1_{[0,L]}$ and $\theta=c/(L+1)^2$ with $c$ small. Then
$P\le I-\theta U\le e^{-\theta U}$ as quadratic forms, so
$T_\theta=e^{\theta U/2}Pe^{\theta U/2}\le I$; since $T_\theta$ has a nonnegative kernel, also
$\|T_\theta\|_{2\to2}\le1$. In the path expansion of $\langle e_0,T_\theta^Ne_0\rangle$, each
interior visit to $[0,L]$ contributes a factor $e^\theta$, and the two endpoint half-factors
contribute another $e^\theta$. Thus, for simple random walk $S$,
\[
 \mathbb E_0\Bigl[e^{\theta\sum_{i=1}^{N-1}U(S_i)};\ S_N=0,\ \min_{i\le N}S_i\ge0\Bigr]
 =e^{-\theta}\langle e_0,T_\theta^Ne_0\rangle\le1,
\]
and dividing by $C_n2^{-N}$ gives the second inequality.

To pass from one time to a time interval, consider the stationary chain and a set $A$. The
probability of visiting $A$ before time $N^2$ is at most $\pi(A)$ plus the expected number of
jumps into $A$. By reversibility and the rate bound $2N$, this expected number is
\[
 N^2\sum_{x\notin A,\,y\in A}\pi(x)c(x,y)
 =N^2\sum_{y\in A,\,x\notin A}\pi(y)c(y,x)\le2N^3\pi(A).
\]
Changing the initial law from $\pi$ to $\nu$ multiplies probabilities by at most $e^{\mathfrak B}$.
Exponential Chebyshev applied to~\eqref{cut:spatial-moments} (with $2L$ in place of $L$ in the
second bound, and $L^2/(2L+1)^2\ge1/9$) shows that, for $C_*$ large enough to absorb the factor
$e^{CN/L}$, $\pi(\mathcal K_{L,\mathfrak B}^c)\le\frac13e^{-\mathfrak B}N^{-23}$. The bound for
$A=\mathcal K_{L,\mathfrak B}^c$ gives~\eqref{cut:good-event}.
\end{proof}

\subsection{Stopped exponential estimates}\label{cut:flows-section}
For a finite reversible generator $\mathcal L$ with rates $c(x,y)$, stationary law $\mu$, and
Dirichlet form $\mathcal E$, a \emph{flow} is a function $j$ on pairs of states with
$j(y,x)=-j(x,y)$. Define its divergence and squared-jump rate by
\[
 \operatorname{div}j(x)=\sum_yc(x,y)j(x,y),\qquad
 Q_j(x)=\sum_yc(x,y)j(x,y)^2.
\]
For the gradient $\nabla f(x,y)=f(y)-f(x)$ we have $\operatorname{div}\nabla f=\mathcal Lf$ and
$\mu Q_{\nabla f}=2\mathcal E(f)$. The \emph{compensated flow martingale} of a time-dependent flow
$j_s$ and its predictable bracket are
\[
 \mathcal M_t=\sum_{0<s\le t}j_s(X_{s-},X_s)-\int_0^t\operatorname{div}j_s(X_s)\,ds,
 \qquad \langle\mathcal M\rangle_t=\int_0^tQ_{j_s}(X_s)\,ds.
\]
Exchanging $x$ and $y$ by reversibility and averaging gives
\begin{equation}\label{cut:ibp}
 \mu(v^2\operatorname{div}j)
 =\tfrac12\sum_{x,y}\mu(x)c(x,y)j(x,y)(v(x)^2-v(y)^2).
\end{equation}
Factor $v(x)^2-v(y)^2$ and apply Cauchy--Schwarz: the factor with $(v(x)-v(y))^2$ gives
$2\mathcal E(v)$, and the factor with $j(x,y)^2(v(x)+v(y))^2$ is at most $4\mu(v^2Q_j)$. Hence
\begin{equation}\label{cut:ibp-cs}
 |\mu(v^2\operatorname{div}j)|\le\sqrt{2\mathcal E(v)\mu(v^2Q_j)}.
\end{equation}

\begin{lemma}[Stopped exponential estimates]\label{cut:fk}
Let $\mathcal K$ be a set of states, $\zeta=\inf\{t:X_t\notin\mathcal K\}$,
$d\nu/d\mu\le e^{\mathfrak B}$, and $t_1,\ldots,t_m\le T$.
Put $\ell=1+\log(2m)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose piecewise continuous functions $F_s^{(l)}$ satisfy, for every
$v$ vanishing off $\mathcal K$,
\begin{equation}\label{cut:fk-potential}
 |\mu(v^2F_s^{(l)})|
 \le\sqrt{2a_s^{(l)}\mu(v^2)\mathcal E(v)}
       +\sqrt{2b_s^{(l)}}\mathcal E(v),
 \qquad \int_0^T a_s^{(l)}\,ds\le\bar a,
 \quad b_s^{(l)}\le\bar b.
\end{equation}
Then
\begin{equation}\label{cut:fk-max}
 \mathbb E_\nu\!\left[\max_l\left|\int_0^{t_l}F_s^{(l)}(X_s)\,ds\right|^2;
                  \zeta>T\right]
 \le C\{\bar a(\mathfrak B+\ell)+\bar b(\mathfrak B+\ell)^2\}.
\end{equation}
\item Suppose piecewise continuous flows $j_s^{(l)}$, with $|j_s^{(l)}|\le J$, satisfy,
for every $v$ vanishing off $\mathcal K$,
\begin{equation}\label{cut:fk-hyp}
 \mu(v^2Q_{j_s^{(l)}})
 \le a_s^{(l)}\mu(v^2)+b_s^{(l)}\mathcal E(v),
 \qquad \int_0^T a_s^{(l)}\,ds\le\bar a,
 \quad b_s^{(l)}\le\bar b.
\end{equation}
Then their compensated flow martingales $\mathcal M^{(l)}$ satisfy
\begin{equation}\label{cut:fk-mart}
 \mathbb E_\nu[\max_l|\mathcal M^{(l)}_{t_l}|^2;\zeta>T]
 \le C\{\bar a\ell+\bar b(\mathfrak B+\ell)\ell+J^2\ell^2\}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\step{Exponential moments up to the exit time.}
Fix $l$ and omit it from the notation. Young's inequality bounds the first term of
$|\theta\mu(v^2F_s)|$ in~\eqref{cut:fk-potential} by $\mathcal E(v)/2+\theta^2a_s\mu(v^2)$, and if
$|\theta|\le(8\bar b)^{-1/2}$ the second term is at most $\mathcal E(v)/2$. Similarly,
\eqref{cut:fk-hyp} gives $\theta\mu(v^2Q_{j_s})\le\mathcal E(v)+\theta a_s\mu(v^2)$ for
$0\le\theta\le1/\bar b$. (When $\bar b=0$ the ranges of $\theta$ are unrestricted.)

For $V_s=F_s$ or $V_s=Q_{j_s}$, let $u_s$ solve the Feynman--Kac equation for the chain killed on
leaving $\mathcal K$, with potential $\theta V_s$ and $u_0=\mathbf1_{\mathcal K}$. The generator
of the killed chain has quadratic form $-\mathcal E(u)$ for $u$ vanishing off $\mathcal K$, and
multiplication by $V_s$ is self-adjoint in $L^2(\mu)$, so
\[
 \tfrac12\frac{d}{ds}\|u_s\|_2^2
 =-\mathcal E(u_s)+\theta\mu(V_su_s^2)
 \le
 \begin{cases}
   \theta^2a_s\|u_s\|_2^2,&V_s=F_s,\\
   \theta a_s\|u_s\|_2^2,&V_s=Q_{j_s}.
 \end{cases}
\]
The stationary exponential moment on survival up to time $t$ equals
$\langle\mathbf1_{\mathcal K},u_t\rangle_\mu\le\|u_t\|_2$, so
\[
 \mathbb E_\mu\!\left[e^{\theta\int_0^tF_s(X_s)\,ds};\ \zeta>t\right]
 \le e^{\theta^2\bar a},\qquad
 \mathbb E_\mu\!\left[e^{\theta\int_0^tQ_{j_s}(X_s)\,ds};\ \zeta>t\right]
 \le e^{\theta\bar a}
\]
in the respective ranges of $\theta$.

\step{Time integrals.}
Write $q_u=\mathfrak B+\ell+u$ for $u\ge0$. Changing the initial law costs at most
$e^{\mathfrak B}$. Applying the first estimate with both signs and taking a union bound over $l$,
the probability that some $|\int_0^{t_l}F^{(l)}_s(X_s)ds|$ exceeds $y$ on $\{\zeta>T\}$ is at most
$2m\exp(\mathfrak B+\theta^2\bar a-\theta y)$ for every allowed $\theta>0$. Taking $\theta$ of
order $\min\{\sqrt{q_u/\bar a},1/\sqrt{\bar b}\}$ gives
\[
 \mathbb P_\nu\!\left(
   \max_l\left|\int_0^{t_l}F_s^{(l)}(X_s)\,ds\right|
    >C\bigl(\sqrt{\bar aq_u}+\sqrt{\bar b}\,q_u\bigr),\ \zeta>T\right)\le e^{-u}.
\]
(When $\bar a=0<\bar b$ use the largest allowed $\theta$; when $\bar b=0<\bar a$ use
$\theta=\sqrt{q_u/\bar a}$; if both vanish let $\theta\to\infty$.) Integrating the square of the
threshold against this tail gives~\eqref{cut:fk-max}.

\step{Martingales.}
The second estimate with $\theta=1/\bar b$ shows that, on $\{\zeta>T\}$, all brackets are at most
$V_u=\bar a+\bar bq_u$ except on an event of probability at most $e^{-u}$. (If $\bar b=0$, letting
$\theta\to\infty$ gives the bound $\bar a$.) For a martingale with jumps bounded by $J$, the
exponential martingale and the inequality
$e^{\theta z}-1-\theta z\le\theta^2z^2/[2(1-\theta J)]$ for $|z|\le J$, $0<\theta J<1$, give
\[
 \mathbb P_\nu\bigl(|\mathcal M_t|>y,\ \langle\mathcal M\rangle_t\le V\bigr)
 \le2\exp\Bigl(-\frac{y^2}{2(V+Jy)}\Bigr).
\]
This holds directly under $\nu$, so the density bound enters only through the bracket. Take
$V=V_u$ and $y=2\sqrt{V_u(\ell+u)}+2J(\ell+u)$ and sum over $l$; together with the bracket
exception this gives a tail bound $2e^{-u}$ on $\{\zeta>T\}$. Integrating in $u$
gives~\eqref{cut:fk-mart}.
\end{proof}

\subsection{The corrected current}\label{cut:equation-section}
Theorem~\ref{local:theorem} supplies $d_r\in[1,C]$ and a corrector $\phi_r$, with
$\|\phi_r\|_\infty\le Cr^3$ and window of length $2\le s_r\le r$. At each height site
$1\le i<N$, let $\phi_i$ be its translate with window $[i,i+s_r-1]$, or zero if that window does not
fit in $[1,N]$. For a spatial weight $w$ with $w_0=w_N=0$, write
\[
 x_i=h_i-2\phi_i,\qquad F_w=\sum_{i=1}^{N-1}w_ix_i,
 \qquad h_w=\sum_{i=1}^{N-1}w_ih_i .
\]
We call $x_i$ the \emph{corrected height}. Superscripts ${\rm sh}$ and ${\rm lg}$ restrict a flow
to short and long gates, respectively. Subtract the corner-flip drift at the level of the jumps:
\begin{equation}\label{cut:replacement}
 J_w=\nabla F_w-d_r\mathbf1_{\{k=0\}}\nabla h_w,
 \qquad \operatorname{div}J_w=GF_w-d_rG_0h_w,
\end{equation}
where $\mathbf1_{\{k=0\}}$ restricts the flow to corner flips. The corner-flip identity is
$G_0h_i=\Delta_Dh_i+2I_i$, with $I_i=\mathbf1_{\{h_{i-1}=h_{i+1}=0\}}$; the term $2I_i$ compensates
for the downward flip forbidden by the wall. This identity,~\eqref{cut:replacement}, and
Dynkin's formula for $x_i=F_{e_i}$ give
\begin{equation}\label{cut:equation}
 dx_i=d_r\Delta_Dh_i\,dt+dM_i+2d_rI_i\,dt+\operatorname{div}J_{e_i}\,dt,
\end{equation}
where $M_i$ is the compensated flow martingale of $\nabla x_i$. Thus $M_w=\sum_iw_iM_i$ is the
compensated flow martingale of $\nabla F_w$, which splits into $M_w^{\rm sh}+M_w^{\rm lg}$.

Cut the increments into consecutive full blocks $B=[b,b+L-1]$, leaving a final segment of length
less than $L$. For each full block put
\[
 m_B=\sum_{i\in B}\eta_i,\qquad
 \omega_B=\mathbf1_{\{h_{b-1}>L\}}\mathbf1_{\{|m_B/L-1/2|\le r^{-5}\}},
 \qquad c_B=b+L/2 .
\]
A block is \emph{good} if $\omega_B=1$ and \emph{bad} otherwise. Define
\begin{equation}\label{cut:beta}
 \beta_w=\sum_{B:\omega_B=0}Lw(c_B)^2,
 \qquad \lambda_{\rm bad}=L\#\{B:\omega_B=0\}.
\end{equation}
Gates inside a block preserve $m_B$ and $h_{b-1}$, hence $\omega_B$. Given the increments outside a
good block, both its boundary heights are fixed; since it starts above height $L$, every
arrangement of its increments stays above the wall. Its conditional law is therefore
$\mu_{L,m_B}$, and its internal short gates are those of Theorem~\ref{local:theorem}.

\begin{lemma}[Weighted flow bounds]\label{cut:flow-form}
For every spatial weight $w$ and every function $v$ on Dyck paths,
\begin{align}
 |\pi(v^2\operatorname{div}J_w^{\rm sh})|
 \le{}&C\sqrt{\cE(v)\{(r^{-\kappa}\|w\|_2^2+r^8L^2\|\nabla w\|_2^2)\pi(v^2)
                        +r^8\pi(v^2\beta_w)\}}
       +CL^3r^4\|w\|_\infty\cE(v),\label{cut:short-form}\\
 \pi(v^2Q^{\rm sh}_{\nabla F_w})
 \le{}&C(\|w\|_2^2+r^8L^2\|\nabla w\|_2^2)\pi(v^2)
       +Cr^8L^3\|w\|_\infty^2\cE(v)+Cr^8\pi(v^2\beta_w),\label{cut:short-bracket}\\
 \pi(v^2Q_{J_w^{\rm lg}})
 ={}&\pi(v^2Q^{\rm lg}_{\nabla F_w})
 \le Cr^{-60}\|w\|_2^2\pi(v^2)
       +C(\|w\|_1^2+r^8\|w\|_\infty^2)\cE(v).\label{cut:long-form}
\end{align}
Pointwise,
\begin{equation}\label{cut:beta-bounds}
 \beta_w\le\min\{\|w\|_\infty^2\lambda_{\rm bad},
                  2\|w\|_2^2+2L^2\|\nabla w\|_2^2\},\qquad
 \lambda_{\rm bad}\le\mathcal O_{2L}+1+r^{10}\mathcal B_L.
\end{equation}
\end{lemma}
\begin{proof}
\step{Estimates inside a good block.}
Let $A_B$ be minus the generator of the short gates inside $B$, and $\cE_B$ its Dirichlet form.
Put
\[
 M_B=\sum_{i\in B}(i-b+1)\eta_i,\qquad
 U_B=M_B+\sum_{[i,i+s_r-1]\subset B}\phi_i,
 \qquad j_B=\nabla U_B-d_r\mathbf1_{\{k=0\}}\nabla M_B.
\]
The identity of Section~\ref{sec:local-input} gives
$b_B:=\operatorname{div}j_B=d_r(\eta_{b+L-1}-\eta_b)-A_BU_B$, so~\eqref{local:T} gives
$\|b_B\|_{-1,A_B}^2\le CLr^{-\kappa}$ and $\cE_B(U_B)\le CL$. Under $\mu=\mu_{L,m_B}$ we also have
the Poincar\'e inequality $\Var_\mu(g)\le CL^2\cE_B(g)$: start a bridge of length $L$ at height $L$,
so that the wall is inactive and the law is canonical, and apply Theorem~\ref{thm:bridge} to its
corner flips, which are among the moves of $A_B$.

A short gate changes at most $2r$ translates of the corrector, so
$|\nabla U_B|+|j_B|\le Cr^4$. Since there are at most $2L$ gates,
$\|b_B\|_\infty\le CLr^4$ and $\|Q_{\nabla U_B}\|_\infty+\|Q_{j_B}\|_\infty\le CLr^8$. Write
$v=\mu v+v_0$ with $\mu v_0=0$. Since $\mu b_B=0$, the terms of $\mu(v^2b_B)$ are
$2(\mu v)\mu(v_0b_B)$ and $\mu(v_0^2b_B)$. The first is bounded by duality,
$|\mu(v_0b_B)|\le\|b_B\|_{-1,A_B}\cE_B(v)^{1/2}$, and the second by
$\|b_B\|_\infty\mu(v_0^2)$ and the Poincar\'e inequality. This yields
\begin{align}
 |\mu(v^2b_B)|&\le
 C\sqrt{Lr^{-\kappa}\mu(v^2)\cE_B(v)}+CL^3r^4\cE_B(v),
 \label{cut:block-potential}\\
 \mu(v^2Q_{\nabla U_B})&\le CL\mu(v^2)+CL^3r^8\cE_B(v),
 \label{cut:block-bracket}
\end{align}
where for the bracket we used $v^2\le2(\mu v)^2+2v_0^2$, the identity
$\mu Q_{\nabla U_B}=2\cE_B(U_B)$ for the constant part, and the pointwise bound with Poincar\'e for
the centred part.

\step{Freezing the weights.}
For $\nabla_Bw=(w_{i+1}-w_i)_{b\le i<b+L-1}$, Cauchy--Schwarz gives
$\max_{i\in B}|w_i-w(c_B)|^2\le L\|\nabla_Bw\|_2^2$. Bounding $w(c_B)^2$ by
$2w_i^2+2|w_i-w(c_B)|^2$ and summing over $i\in B$ gives
\begin{equation}\label{cut:sampling}
 \sum_BLw(c_B)^2\le2\|w\|_2^2+2L^2\|\nabla w\|_2^2.
\end{equation}
This and $|w(c_B)|\le\|w\|_\infty$ give the bounds on $\beta_w$ in~\eqref{cut:beta-bounds}. A
block with $h_{b-1}\le L$ has all its heights at most $2L$, and a block with
$|m_B/L-1/2|>r^{-5}$ contributes more than $4Lr^{-10}$ to $\mathcal B_L$; counting these blocks,
and the final segment, gives the bound on $\lambda_{\rm bad}$.

Extend $j_B$ by zero off the legal gates inside $B$ and write
\begin{equation}\label{cut:Rw}
 J_w^{\rm sh}=R_w-2\sum_Bw(c_B)j_B.
\end{equation}
This decomposition comes from freezing $w$ at $w(c_B)$ for the short gates whose exchanged
increments are both more than $2r$ from the ends of $B$. Indeed, the height at site $i\in B$ is
$h_{b-1}$ plus the sum of the increments up to $i$, so the coefficient of $\eta_i$ in
$\sum_{i\in B}h_i$ is $2(b+L-i)$, up to terms that do not change under exchanges inside $B$. As
$m_B$ is conserved, $\nabla\sum_{i\in B}h_i=-2\nabla M_B$. All changed corrector windows lie in
$B$, so the frozen jump of $F_w$ is $-2w(c_B)\nabla U_B$, and subtracting the corner-flip term
gives $-2w(c_B)j_B$.

For these interior gates, the remainder $R_w$ comes from the differences $w_i-w(c_B)$ and has size
at most $Cr^4\max_{i\in B}|w_i-w(c_B)|$; the $O(L)$ such gates in $B$ contribute at most
$Cr^8L^2\|\nabla_Bw\|_2^2$ to its squared-jump rate. The other short gates (within $2r$ of a block
end, or across two blocks, or in the final segment) number $O(r)$ per block boundary, and the sites
they affect lie in adjacent blocks with bounded overlap. For each full block use
$\max_{i\in B}|w_i|^2\le2L^{-1}\sum_{i\in B}w_i^2+2L\|\nabla_Bw\|_2^2$, and for the final segment
telescope from $w_N=0$. Summing these costs gives
\begin{equation}\label{cut:QR}
 Q_{R_w}\le C(r^9/L)\|w\|_2^2+Cr^8L^2\|\nabla w\|_2^2
          \le Cr^{-\kappa}\|w\|_2^2+Cr^8L^2\|\nabla w\|_2^2.
\end{equation}

\step{Summing the short-gate estimates.}
Since $\omega_B$ is invariant under gates inside $B$,
\[
 \operatorname{div}J_w^{\rm sh}
 =\operatorname{div}\Bigl(R_w-2\sum_Bw(c_B)(1-\omega_B)j_B\Bigr)
       -2\sum_Bw(c_B)\omega_Bb_B.
\]
For the flow in parentheses use~\eqref{cut:QR} and $Q_{j_B}\le CLr^8$ on bad blocks; since an
internal edge belongs to a single block, the bad-block flows add at most $Cr^8\beta_w$ to the
squared-jump rate. Then~\eqref{cut:ibp-cs} bounds its pairing with $v^2$. For the last sum,
condition on the outside of each good block and apply~\eqref{cut:block-potential}. In the
square-root term, Cauchy--Schwarz over blocks and outside configurations produces the factors
$Cr^{-\kappa/2}$,
\[
 \Bigl(\sum_BLw(c_B)^2\,\pi(v^2)\Bigr)^{1/2}\quad\text{and}\quad
 \Bigl(\sum_B\pi\bigl[\omega_B\,\cE_B(v\mid\text{outside }B)\bigr]\Bigr)^{1/2},
\]
and the last factor is at most $\cE(v)^{1/2}$ because the internal edge sets are disjoint. For the
term linear in the energy use $|w(c_B)|\le\|w\|_\infty$. Together with~\eqref{cut:sampling} this
proves~\eqref{cut:short-form}.

The jumps have the parallel decomposition
$(\nabla F_w)^{\rm sh}=R'_w-2\sum_Bw(c_B)\nabla U_B$, where $R'_w$ obeys~\eqref{cut:QR} by the same
freezing argument. Use~\eqref{cut:block-bracket} on good blocks and $Q_{\nabla U_B}\le CLr^8$ on
bad blocks. The good blocks contribute multiples of $\sum_BLw(c_B)^2\pi(v^2)$ and
$L^3r^8\|w\|_\infty^2\cE(v)$, and the bad blocks a multiple of $r^8\pi(v^2\beta_w)$.
Now~\eqref{cut:sampling} and~\eqref{cut:QR} give~\eqref{cut:short-bracket}.

\step{Long gates.}
Here $J_w=\nabla F_w$. A gate exchanging $p$ and $q=p+2k+1$ changes the heights only at
$p,\ldots,q-1$, and changes a corrector translate only if its window contains $p$ or $q$. Its jump
is therefore at most $Ca_{p,k}$, where
\[
 a_{p,k}=\sum_{i=p}^{q-1}|w_i|+r^3\sum_{i\in\mathcal W(p)\cup\mathcal W(q)}|w_i|,
\]
and $\mathcal W(z)$ is the set of the at most $r$ sites whose corrector windows contain $z$. For
fixed $k$, Cauchy--Schwarz and the overlap bounds give
\[
 \sum_pa_{p,k}^2\le C(k^2+r^8)\|w\|_2^2,\qquad
 a_{p,k}\le\|w\|_1+2r^4\|w\|_\infty .
\]
Both orientations of the gate contain the mountain $U^kD^k$ starting at $p+1$, so
$Q_{J_w^{\rm lg}}\le C\sum_{p,k>K_0}a_{p,k}^2\mathsf m_{p+1,k}$. Apply
Lemma~\ref{dyn:mountain-capacity} to each term. The equilibrium part is at most
$C(K_0^2+r^8)e^{-cK_0}\|w\|_2^2\pi(v^2)\le Cr^{-60}\|w\|_2^2\pi(v^2)$ by~\eqref{cut:C0}. For the
energy part, fix an edge of order $d$. The lemma uses it only for $k\asymp d$, and for each such
$k$ the midpoint of the mountain determines $p$, so the energy of the edge is counted with total
weight at most
\[
 C\sum_{k\asymp d}k^{-1}\max_pa_{p,k}^2\le C(\|w\|_1^2+r^8\|w\|_\infty^2).
\]
Summing over edges proves~\eqref{cut:long-form}.
\end{proof}

\subsection{Heat weights and the wall}\label{sec:heat-weights}
Let $S_u=e^{Du\Delta_D}$ with $1\le D\le C$, and set $S_u(x,\cdot)=0$ for $x=0,N$. Domination by
continuous-time simple random walk on $\mathbb Z$ gives
\begin{equation}\label{cut:kernel}
 \|S_u(x,\cdot)\|_1\le1,\qquad
 \|S_u(x,\cdot)\|_\infty+\|S_u(x,\cdot)\|_2^2
 \le C(1+u)^{-1/2}.
\end{equation}
A forcing applied at time $s$ influences the heat flow at a point $\mathsf p=(t,x)$, which we call
a \emph{target}, through its pairing with the \emph{heat weight}
$w_s^{\mathsf p}=\mathbf1_{\{s\le t\}}S_{t-s}(x,\cdot)$, for
$\mathsf p\in[0,T]\times\{0,\ldots,N\}$. We use Lemma~\ref{cut:flow-form} with these weights and
with differences of two of them.

\begin{lemma}[Heat weights]\label{cut:heatweights}
The weights satisfy $\|w_s^{\mathsf p}\|_1\le1$,
$\|w_s^{\mathsf p}\|_\infty\le1$, and
\begin{align}
 \int_0^T\|w_s^{\mathsf p}\|_2^2ds&\le N,&
 \int_0^T\|\nabla w_s^{\mathsf p}\|_2^2ds&\le C,\label{cut:heat-energy}\\
 \int_0^T\|w_s^{\mathsf p}-w_s^{\mathsf p'}\|_2^2ds
 &\le C(|x-x'|+\sqrt{|t-t'|}).\label{cut:heat-distance}
\end{align}
If $u=w^{\mathsf p}$ or $u=w^{\mathsf p}-w^{\mathsf p'}$, then for $b\ge1$,
\begin{equation}\label{cut:heat-bad}
 \int_0^T\min\{b\|u_s\|_\infty^2,\|u_s\|_2^2\}\,ds
 \le Cb(1+\log^+(N/b)).
\end{equation}
\end{lemma}
\begin{proof}
Set $e_0=e_N=0$ and let $\mathsf G=(-\Delta_D)^{-1}$. Integrating on each eigenspace gives
\[
 \int_0^\infty\|S_uf\|_2^2du=\frac{\langle f,\mathsf Gf\rangle}{2D},\qquad
 \int_0^\infty\|\nabla S_uf\|_2^2du=\frac{\|f\|_2^2}{2D}.
\]
Take $f=e_x$ and use $\mathsf G(x,y)=\min(x,y)-xy/N$ to obtain~\eqref{cut:heat-energy}. At equal
target times, $f=e_x-e_{x'}$ gives $\langle f,\mathsf Gf\rangle=d(1-d/N)\le d$ for $d=|x-x'|$.
For a change of time $\delta=|t-t'|$ at a fixed site, the squared difference on the common time
interval integrates to at most $\int_0^\infty\|S_u(I-S_\delta)e_{x'}\|_2^2du$; on an eigenspace
with decay rate $a$ the factor $(1-e^{-a\delta})^2$ is at most $1-e^{-2a\delta}$, so this is at
most $\int_0^\delta\|S_ue_{x'}\|_2^2du\le C\sqrt\delta$. The interval where only one weight is
present has the same bound. This proves~\eqref{cut:heat-distance}.
For~\eqref{cut:heat-bad}, use~\eqref{cut:kernel} at the smaller of the two heat times on the
common interval, and at the single heat time elsewhere. On either interval the integrand is at
most $C\min\{b/(1+u),(1+u)^{-1/2}\}$, where the heat time $u$ decreases at speed one. The two
terms cross at $1+u=b^2$, and integrating up to $T=N^2$ gives~\eqref{cut:heat-bad}, including the
case $b>N$.
\end{proof}

\begin{lemma}[Heat comparison with a wall]\label{cut:obstacle}
Suppose $h=x+\delta\ge0$, $\sup_{t\le T_0}\|\delta_t\|_\infty\le A$, and
\[
 dx=D\Delta_Dh\,dt+d\widetilde Z+\chi\,dt,
 \qquad 0\le\chi_t(i)\le C,\qquad
 \chi_t(i)=0\ \text{if }h_t(i)>h_*,
\]
where the paths are right-continuous with left limits and $\widetilde Z$ has finite variation.
For $Z_t=\int_0^tS_{t-s}\,d\widetilde Z_s$,
\begin{equation}\label{cut:obstacle-bound}
 \sup_{t\le T_0}\|h_t-S_th_0\|_\infty
 \le h_*+CA\log(2+T_0)+2\sup_{t\le T_0}\|Z_t\|_\infty.
\end{equation}
\end{lemma}
\begin{proof}
Let $\varpi_u$ be the transition kernel of the walk on $\mathbb Z$ with generator $D\Delta$. Odd
reflection represents $S_u$ through $\varpi_u$, and factoring $\varpi_u$ at time $u/2$ bounds the
$\ell^1$ norm of its second difference by $\|\nabla\varpi_{u/2}\|_1^2$. Unimodality and the heat
kernel bound give
\[
 \|D\Delta_DS_u\|_{\infty\to\infty}
 \le D\|\nabla\varpi_{u/2}\|_1^2
 =4D\varpi_{u/2}(0)^2\le C(1+u)^{-1}.
\]
Write $D\Delta_Dh=D\Delta_Dx+D\Delta_D\delta$ in the drift. Variation of constants for $x$, followed
by adding back $\delta_t$, gives $h_t=S_th_0+e_t+v_t$, where
\[
 e_t=\delta_t-S_t\delta_0+\int_0^tD\Delta_DS_{t-s}\delta_s\,ds+Z_t,\qquad
 v_t=\int_0^tS_{t-s}\chi_s\,ds.
\]
The operator bound gives $\sup_{t\le T_0}\|e_t\|_\infty\le E_*$, where
$E_*=CA\log(2+T_0)+\sup_{t\le T_0}\|Z_t\|_\infty$. Also $v_t\ge0$. If $v_t(i)>h_*+E_*$, then
$h_t(i)>h_*$, because $S_th_0\ge0$ and $e_t(i)\ge-E_*$; so $\chi_t(i)=0$ wherever $v_t$ exceeds
$a=h_*+E_*$. Differentiating $\sum_i(v_t(i)-a)_+^2$ with $\partial_tv=D\Delta_Dv+\chi$, the forcing
term vanishes and the Laplacian term is nonpositive by summation by parts. The sum starts at zero,
so $v_t\le a$, and $\|h_t-S_th_0\|_\infty\le h_*+2E_*$.
\end{proof}

\subsection{Completion of the heat estimate}\label{sec:completion}
\begin{proof}[Proof of Proposition~\ref{cut:heat-tracking}]
Use the scales of Section~\ref{cut:strategy}, take $D=d_r$, and put $S_t=e^{Dt\Delta_D}$. We first
restrict to trajectories on which bad blocks occupy few sites. The comparison with a wall then
reduces the height error to three terms: an integrated current and two martingales, one for each
range of gate orders.

\step{Truncation and typical paths.}
Write $f=d\nu/d\pi$. Since $\pi(f(\log f)^-)\le1/e$,
\[
 \nu(f>e^{\mathfrak B})\le\mathfrak B^{-1}\pi(f(\log f)^+)
 \le\mathfrak B^{-1}\{H(\nu)+1/e\}\le\Lambda^{-10}.
\]
Conditioning on $f\le e^{\mathfrak B}$ changes the law in total variation by the discarded mass,
and the new density is at most $e^{\mathfrak B}/(1-\Lambda^{-10})\le e^{\mathfrak B+1}$. This
proves~\eqref{cut:truncation}; from now on the chain starts from $\nu^{\rm tr}$. Set
$\Xi=\mathfrak B+1+\log N\le C\Lambda^{10}E$, $\mathcal K=\mathcal K_{L,\mathfrak B+1}$, and let
$\mathcal S=\{\zeta_{\mathcal K}>T\}$ be the event that the chain stays in $\mathcal K$ up to time
$T$. Lemma~\ref{cut:localization} gives $\mathbb P(\mathcal S^c)\le N^{-20}$. On $\mathcal K$,
the bounds in~\eqref{cut:good-set} and~\eqref{cut:beta-bounds} give
$\lambda_{\rm bad}\le C\{L^2\Xi+1+r^{10}(N/L+\Xi)\}\le C\{L^2\Xi+1+Nr^{-22}\}$, using
$r^{10}\le L^2$ and $L\ge r^{32}$. Since $E/N=e^{-\Lambda}$ we have
$L^2\Xi r^{22}/N\le C\Lambda^{86p+10}e^{-\Lambda}\le1$, so throughout $\mathcal K$
\begin{equation}\label{cut:bstar}
 \lambda_{\rm bad}\le b_*:=CNr^{-22},\qquad b_*\ge1,\qquad
 \log^+(N/b_*)\le C\log r.
\end{equation}

\step{Comparison with the heat flow.}
For a target $\mathsf p=(t,x)$ define
\[
 Y^\bullet_{\mathsf p}=\int_0^t\sum_iw_s^{\mathsf p}(i)\,dM_i^\bullet(s),
 \quad\bullet\in\{{\rm sh},{\rm lg}\},
 \qquad
 W_{\mathsf p}=\int_0^t\operatorname{div}J_{w_s^{\mathsf p}}(X_s)\,ds.
\]
In~\eqref{cut:equation} the corrected height differs from $h$ by $2\phi_i$, which is at most
$Cr^3$, and $2d_rI_i$ is nonzero only where the height is at most one. Apply
Lemma~\ref{cut:obstacle} with $h_*=1$ and $d\widetilde Z_i=dM_i+\operatorname{div}J_{e_i}(X_s)\,ds$;
the heat convolution of $d\widetilde Z$ at $\mathsf p$ is exactly the sum of the three terms above.
Hence
\begin{equation}\label{cut:assembly}
 \sup_{t\le T}\|h_t-S_th_0\|_\infty
 \le Cr^3\log N+1+
 2\sup_{\mathsf p}|Y^{\rm sh}_{\mathsf p}+Y^{\rm lg}_{\mathsf p}+W_{\mathsf p}|.
\end{equation}

\step{Reduction to finite grids.}
Let $\mathbb G_j=\mathbb T_j\times\mathbb X_j$, where $\mathbb T_j=T4^{-j}\mathbb Z\cap[0,T]$ and
$\mathbb X_j=\{\lfloor kN2^{-j}\rfloor:0\le k\le2^j\}$ until this set contains every site, and
$\mathbb X_j=\{0,\ldots,N\}$ thereafter. These are \emph{parabolic} grids: the time mesh is the
square of the space mesh. For $j_{\max}=\lceil6\log_4N\rceil+1$, the grid $\mathbb G_{j_{\max}}$ has
at most $N^8$ points and time mesh $\delta\le N^{-4}$. Write
$Z_t(x)=Y^{\rm sh}_{(t,x)}+Y^{\rm lg}_{(t,x)}+W_{(t,x)}$; the convolution gives
$dZ_t=D\Delta_DZ_t\,dt+dx_t-D\Delta_Dh_t\,dt-2DI_t\,dt$, where $x_t$ is the corrected height
vector. The mild formula of Lemma~\ref{cut:obstacle} expresses $Z_t$ as $h_t-S_th_0$ minus the
correction and the convolved wall forcing, which are at most $N$, $Cr^3\log N$ and $CT$; hence
$\sup_t\|Z_t\|_\infty\le CN^2$. Between jumps of the chain $dx_t=0$, so
$\|\partial_tZ_t\|_\infty\le CN^2$; at a jump, $\|Z_t-Z_{t-}\|_\infty=\|x_t-x_{t-}\|_\infty\le Cr^3$.
Let $J_*$ be the largest number of jumps in an interval of the final grid. A rate-$2N$ Poisson clock
dominates the jump counts, and $\mathbb EJ_*^2\le1+CN^2T\delta\le C$. Comparing each time with
the preceding grid time gives
\begin{equation}\label{cut:interp}
 \sup_{\mathsf p}|Y^{\rm sh}_{\mathsf p}+Y^{\rm lg}_{\mathsf p}+W_{\mathsf p}|
 \le\max_{\mathbb G_{j_{\max}}}|Y^{\rm sh}|+
     \max_{\mathbb G_{j_{\max}}}|Y^{\rm lg}|+
     \max_{\mathbb G_{j_{\max}}}|W|+\mathcal R,
\end{equation}
with $\mathcal R\le Cr^3J_*+CN^2\delta$ and $\mathbb E\mathcal R^2\le Cr^6$.

\step{Coefficients for the stopped estimates.}
For a point of $\mathbb G_j$, $j\ge1$, choose a \emph{parent} in $\mathbb G_{j-1}$ at the preceding
time and the nearest site; a point and its parent form a \emph{link}, and their distance
$|x-x'|+|t-t'|^{1/2}$ is at most $\rho_j=CN2^{-j}$. In Lemma~\ref{cut:fk} take test functions $v$
vanishing off $\mathcal K$. For a single target set $u_s=w_s^{\mathsf p}$; for a link set
$u_s=w_s^{\mathsf p}-w_s^{\mathsf p'}$. The weights vanish beyond their target times, so a link of
$Y^{\rm sh}$ is a single martingale integral with weight $u_s$. In both cases
$\|u_s\|_1,\|u_s\|_\infty\le2$, and Lemma~\ref{cut:heatweights} gives
\[
 \int_0^T\|\nabla u_s\|_2^2ds\le C,\qquad
 \int_0^T\|u_s\|_2^2ds\le
 \begin{cases}
 CN & \text{for a single target},\\
 C\rho_j & \text{for a link at level }j.
 \end{cases}
\]
For the bad-block terms in~\eqref{cut:short-form} and~\eqref{cut:short-bracket},
\eqref{cut:beta-bounds} and~\eqref{cut:bstar} bound $\pi(v^2\beta_{u_s})$ by
\[
 \min\{b_*\|u_s\|_\infty^2,\,2\|u_s\|_2^2+2L^2\|\nabla u_s\|_2^2\}\,\pi(v^2).
\]
Splitting off the
gradient term with $\min(a,b+c)\le\min(a,b)+c$ and applying~\eqref{cut:heat-bad} with $b=b_*$, the
time integral of this minimum is at most $C(b_*\log r+L^2)$.

For $W$, apply Lemma~\ref{cut:fk}(i) to $F_s=\operatorname{div}J_{u_s}$. In~\eqref{cut:short-form}
the term under the square root contributes to $a_s$ and the term linear in $\cE(v)$ to
$\sqrt{b_s}$; the long current fits the same inequality by~\eqref{cut:ibp-cs}
and~\eqref{cut:long-form}, adding at most $Cr^{-60}\|u_s\|_2^2$ to $a_s$ and $Cr^8$ to $\bar b$.
For $Y^{\rm lg}$ the two coefficients in~\eqref{cut:long-form} give the bracket bounds
in~\eqref{cut:fk-hyp}, and for a short link~\eqref{cut:short-bracket} does the same. A short gate
changes $F_{u_s}$ by at most $Cr^4\|u_s\|_\infty$, and a long gate by at most
$C(\|u_s\|_1+r^4\|u_s\|_\infty)$. Using $p\kappa\ge60$, $r^8b_*\log r\le CNr^{-14}\log r$, and that
$r^8L^2$ is at most a fixed power of $\log N$, we obtain the following coefficients (each entry is
an upper bound up to an absolute factor).
\[
\begin{array}{c|c|c|c}
 \text{quantity}&\bar a&\bar b&\text{jump bound}\\ \hline
 W&N\Lambda^{-60}&r^8L^6&\text{--}\\
 Y^{\rm lg}&Nr^{-60}&r^8&r^4\\
 \text{link of }Y^{\rm sh}&\rho_j+r^8L^2+r^8b_*\log r&r^8L^3&r^4
\end{array}
\]
Use the final grid for $W$ and $Y^{\rm lg}$, so that $\ell=1+\log(2|\mathbb G_{j_{\max}}|)\le C\log N$
and $\mathfrak B+1+\ell\le C\Xi$. In~\eqref{cut:fk-max} the term $\bar a(\mathfrak B+1+\ell)$ is at most
$CN\Lambda^{-50}E$, since $\Xi\le C\Lambda^{10}E$. In~\eqref{cut:fk-mart} the corresponding
long-gate term $CNr^{-60}\log N$ is at most $CN\Lambda^{-50}E$ by~\eqref{cut:ledger-rules}. The
remaining terms, $Cr^8L^6\Xi^2$ for $W$ and $Cr^8\Xi\log N+Cr^8(\log N)^2$ for $Y^{\rm lg}$, have
the forms $P(\Lambda)E^2$ and $P(\log N)E$ covered by~\eqref{cut:ledger-rules}. Consequently
\begin{equation}\label{cut:small-fields}
 \mathbb E[\max_{\mathbb G_{j_{\max}}}W^2;\mathcal S]
 +\mathbb E[\max_{\mathbb G_{j_{\max}}}(Y^{\rm lg})^2;\mathcal S]
 \le CN\Lambda^{-50}E.
\end{equation}

\step{Chaining the short-gate noise.}
Applying~\eqref{cut:fk-mart} directly to all targets of the final grid would multiply the leading
bracket bound $CN$ by $\log N$. Instead apply it to the links of each level: there are at most
$4\cdot8^j$ links at level $j$, so their $\ell$ is at most $Cj$. The field vanishes on
$\mathbb G_0$, whose sites are $0$ and $N$. Telescoping along parents, Minkowski's inequality and
the last row of the table give
\[
 \bigl\|\mathbf1_{\mathcal S}\max_{\mathbb G_{j_{\max}}}|Y^{\rm sh}|\bigr\|_{L^2}
 \le C\sum_{j=1}^{j_{\max}}\Bigl\{\sqrt{jN2^{-j}}+r^4\sqrt{jb_*\log r}
       +r^4L^{3/2}\sqrt{\Xi j}+r^4j\Bigr\},
\]
where the contribution $r^4L\sqrt j$ of $\bar a$ is included in the term with $L^{3/2}\sqrt\Xi$.
The leading term sums to $C\sqrt N$ because $\sum_j\sqrt{j2^{-j}}<\infty$, with no logarithmic
loss. Squaring, and using $j_{\max}\le C\log N$,
\[
 \mathbb E[\max_{\mathbb G_{j_{\max}}}(Y^{\rm sh})^2;\mathcal S]
 \le C\{N+r^8b_*\log r(\log N)^3+r^8L^3\Xi(\log N)^4\}.
\]
Since $\log N=\Lambda+\log E$ and $E\ge1$, $(\log N)^3\le C\Lambda^3E$, so the middle term is at
most $CNr^{-14}\Lambda^3\log r\,E\le CN\Lambda^{-60}E$. The last term is covered
by~\eqref{cut:ledger-rules} since $\Xi\le C\Lambda^{10}E$. Altogether the short-gate noise
contributes at most $CN+CN\Lambda^{-50}E$.

\step{Conclusion.}
On $\mathcal S$, combine~\eqref{cut:assembly},~\eqref{cut:interp},~\eqref{cut:small-fields} and the
last bound; the squared interpolation and correction errors are polynomial in $\log N$ and are
covered by~\eqref{cut:ledger-rules}. On $\mathcal S^c$ the deterministic bound
$\sup_{t\le T}\|h_t-S_th_0\|_\infty\le N$ gives at most $N^2\mathbb P(\mathcal S^c)\le N^{-18}$.
Therefore
\[
 \mathbb E_{\nu^{\rm tr}}\sup_{t\le T}\|h_t-S_th_0\|_\infty^2
 \le C_2N+C_2N\Lambda^{-50}E .
\]
Take $K_1^2=C_2$ and enlarge $\Lambda_*$ so that $C_2\Lambda_*^{-38}\le1$. This
gives~\eqref{cut:heat-tracking-bound}, and Section~\ref{cut:strategy} gives the bound on
$|d(\Lambda)-D_\infty|$.
\end{proof}

\appendix
\section{A local bulk variational estimate}\label{wb:section}
Appendices~\ref{wb:section}--\ref{sec:bulk-coefficient} prove Theorem~\ref{local:theorem}. We
work first on the infinite line, without a wall and at density $1/2$ (the \emph{bulk}), where the
problem~\eqref{eq:Dinfty} becomes a quadratic minimization over the coefficients of local functions.
Appendix~\ref{wb:section} shows that its minimizers can be approximated by functions of bounded
range; Appendix~\ref{local:bounded-section} turns them into a bounded corrector and transfers the
estimate to finite blocks under the canonical laws; Appendix~\ref{sec:bulk-coefficient} identifies the
coefficient.
We construct local trial functions close to the bulk variational minimum;
Appendix~\ref{local:bounded-section} turns them into the corrector of
Theorem~\ref{local:theorem}. Work under $\beta_{1/2}$ with gates $0\le k\le K$.
A Hardy inequality for Fourier coefficients modulo translation and a
weighted commutator estimate control spatial tails. Normalizing the pair
coefficients makes the bounds uniform in $K$ and Fourier degree.

\subsection{Orbit coefficients and the Dirichlet form}\label{wb:space}
Put $\xi_i=2\eta_i-1$ and $\xi_S=\prod_{i\in S}\xi_i$ for finite $S\subset\mathbb Z$; these are
the \emph{Walsh functions}, an orthonormal basis of $L^2(\beta_{1/2})$. For a local function
$f=\sum_S\widehat f(S)\xi_S$ and a nonempty translation orbit, represented by
$\min S=0$, define
\[
 \bar f(S)=\sum_{x\in\mathbb Z}\widehat f(S+x).
\]
Write $[S]$ for the translation orbit of $S$ and $\Gamma f$ for the
vector $(\bar f(S))_{[S]}$. For local functions, Fourier
orthogonality gives the covariance form
\begin{equation}
\langle\!\langle f,g\rangle\!\rangle
 :=\sum_{x\in\mathbb Z}\operatorname{Cov}_{\beta_{1/2}}(f,\tau_xg)
 =\sum_{\substack{S\ne\varnothing\\\min S=0}}\bar f(S)\bar g(S)
 =\langle\Gamma f,\Gamma g\rangle_{\mathrm b}.
 \label{wb:orbit-inner}
\end{equation}
Nonempty finite sets have trivial translation stabilizers.
For a configuration $\eta$, let $\eta^{i,j}$ exchange its coordinates
$i,j$, and write $\nabla_{i,j}f(\eta)=f(\eta^{i,j})-f(\eta)$.
The formal sum $\mathcal T f=\sum_{x\in\mathbb Z}\tau_xf$ is used only
through $\nabla_{i,j}\mathcal T f$, which is finite for local $f$;
$\mathcal T f$ is distinct from the orbit vector $\Gamma f$.

Recall $c_k$ from~\eqref{eq:Dinfty}, put $d=2k+1$ and
$c_{i,k}=\tau_i c_k$. The indicator omits the exchanged endpoints $0,d$.
For a finite orbit profile $z$, set
\begin{equation}
B_kz=\sum_{\substack{T\subset\mathbb Z\setminus\{0,d\}\\T\ {\rm finite}}}
 [z(T\cup\{0\})-z(T\cup\{d\})]\xi_T,
 \qquad \mathsf D_kz=c_kB_kz.\label{wb:D}
\end{equation}
Read coefficients modulo translation, omitting constants and, for the moment,
the conserved degree-one component. If $z=\Gamma f$, then
$\nabla_{0,d}\mathcal T f=(\xi_d-\xi_0)B_kz$. Since
$\beta_{1/2}[(\xi_d-\xi_0)^2]=2$, the bulk Dirichlet form is
\begin{equation}
\cE_K(z,w)=\sum_{k=0}^K\beta_{1/2}[(\mathsf D_kz)(\mathsf D_kw)],\qquad
 \cE_K(z):=\cE_K(z,z)=\|\boldsymbol{\mathsf D}_Kz\|_{\mathcal J_K}^2,
 \quad\boldsymbol{\mathsf D}_K=(\mathsf D_0,\ldots,\mathsf D_K).\label{wb:energy}
\end{equation}
Here $\mathcal J_K=\bigoplus_{k=0}^K L^2(\beta_{1/2})$.
For a local function, define
\[
 (A_K^\infty f)(\eta)=\sum_{i\in\mathbb Z}\sum_{k=0}^K
 c_{i,k}(\eta)\{f(\eta)-f(\eta^{i,i+2k+1})\}.
\]
Writing $\cE_K(f,g):=\cE_K(\Gamma f,\Gamma g)$, gatewise integration by
parts gives $\cE_K(f,g)=\langle\!\langle f,A_K^\infty g\rangle\!\rangle$.

Reflection combined with particle--hole exchange is
$(\mathcal R\eta)_i=1-\eta_{-i}$. On degree-$p$ orbit coefficients it acts as
$z(S)\mapsto(-1)^pz(-S)$. We work in its invariant subspace, the \emph{symmetry sector},
\begin{equation}
z(-S)=(-1)^{|S|}z(S).\label{wb:RC}
\end{equation}
The forms preserve this subspace. The finite core consists of finitely
supported orbit profiles satisfying~\eqref{wb:RC}, with the conserved
degree-one component omitted.

Write $h_p(S)$ for the degree-$p$ coefficients, and
$\beta_r=h_2(\{0,r\})$. Fourier orthogonality gives
\begin{equation}
\cE_0(h)=\sum_{p\ge2}\cE^{(p)}(h_p),\qquad
\cE^{(2)}(h_2)=2\sum_{r\ge1}(\beta_{r+1}-\beta_r)^2,
\label{wb:E0}
\end{equation}
where $\cE^{(p)}$ is the nearest-neighbor $p$-particle form modulo translation,
with all move multiplicities retained.

\begin{lemma}[Finite-range comparison]\label{wb:comparison}
For every finite $K$,
\begin{equation}
\cE_0(z)\le\cE_K(z)\le C(K+1)^3\cE_0(z).
 \label{wb:Kcomparison}
\end{equation}
\end{lemma}
\begin{proof}
The $k=0$ term gives the lower bound. A distance-$d$ exchange is a
product of $2d-1$ adjacent exchanges. Apply this telescoping path to
$\mathcal T f$: every increment is a finite sum, and translation
invariance makes all nearest-neighbor gradient norms equal.
Cauchy--Schwarz and product-measure invariance bound the order-$k$
energy, after dropping its indicator, by $(2d-1)^2\cE_0$.
Summing over $d=1,3,\ldots,2K+1$ gives the upper bound.
\end{proof}

\paragraph{Normalizing the pair coefficients.}
A constant pair profile is annihilated by every $\mathsf D_k$.
For spatial weights we use the normalized finite core
\begin{equation}\label{wb:pair-gauge}
\beta_1=0.
\end{equation}
Every raw finite profile is an energy limit of normalized finite
profiles: subtract $\beta_1\chi(r/R)$, where $\chi=1$ on $[0,1]$
and $\chi=0$ on $[2,\infty)$. The difference has $\cE_0$-energy
$O(\beta_1^2/R)$, hence tends to zero in $\cE_K$ for fixed $K$ by
\eqref{wb:Kcomparison}. We continue to use raw coefficients in
ordinary orbit scalar products.

\subsection{A uniform Hardy inequality}\label{wb:hardy-section}
For $p\ge2$, let $\mathcal X_p=\{(0=x_1<x_2<\cdots<x_p):x_i\in\mathbb Z\}$ and
$\mathcal RX=\operatorname{diam}(X)-X$ for $X\in\mathcal X_p$.
For $p=3$, use the gap notation $h_3(a,b)=h_3(\{0,a,a+b\})$.
After an allowed move $x_i\mapsto x_i+\varepsilon$, $\varepsilon\in\{-1,1\}$,
translate the configuration so that its minimum is zero, and denote the result
by $T_{i,\varepsilon}X$. Collisions are forbidden. Count every particle move
separately, even when distinct moves have the same quotient endpoints, and set
\[
 \cE^{(p)}(h)=\frac12\sum_X\sum_{i,\varepsilon\ \mathrm{allowed}}
 [h(T_{i,\varepsilon}X)-h(X)]^2.
\]
Counting measure is reversible. Each $T$ in \eqref{wb:D} at $k=0$
represents one physical edge orbit at bond $(0,1)$, even when quotient
endpoints coincide. Fourier orthogonality thus gives
$\|\mathsf D_0h_p\|_2^2=\cE^{(p)}(h_p)$, proving \eqref{wb:E0}.

\begin{lemma}\label{wb:hardy}
For normalized profiles there is an absolute constant $C_H$ such that
\begin{equation}
\sum_{p\ge2}\sum_{X\in\mathcal X_p}
 \frac{p|h_p(X)|^2}{(1+\operatorname{diam}X)^2}
 \le C_H\cE_0(h).\label{wb:hardy-eq}
\end{equation}
For degree three we require $h_3(\mathcal RX)=-h_3(X)$;
no symmetry is required in degrees $p\ge4$.
\end{lemma}
\begin{proof}
For $p=2$ and $p=3$ we use the pair normalization and the antisymmetry of degree-three
coefficients; for $p\ge4$ we use a flow that pushes configurations outward.

For $p=2$, put $b_r=\beta_{r+1}-\beta_r$. Since
$\beta_r=\sum_{q<r}b_q$, the discrete Hardy inequality gives
\[
 \sum_{r\ge1}\frac{2\beta_r^2}{(1+r)^2}
 \le8\sum_{r\ge1}b_r^2=4\cE^{(2)}(h_2).
\]
For $p=3$, on every shell $a+b=r$, antisymmetry makes
$u_a=h_3(a,r-a)$ mean zero. Middle-particle moves form the
nearest-neighbor path on $\{1,\ldots,r-1\}$. Its Poincar\'e
inequality gives $\sum_a u_a^2\le Cr^2\sum_a(u_{a+1}-u_a)^2$;
dividing by $(1+r)^2$ and summing proves the claim.

For $p\ge4$, put $R=\operatorname{diam}X\ge p-1$,
$y_i=x_i-p^{-1}\sum_jx_j$, $V(X)=\sum_i y_i^2$, and $c=1-1/p$.
On each oriented quotient edge, retaining move multiplicity, define
\[
 F(X,Y)=\frac{V(Y)-V(X)}{2R(X)R(Y)}=-F(Y,X).
\]
Temporarily include moves producing a collision. A coordinate move
$x_i\mapsto x_i+\varepsilon$ changes $V$ by $c+2\varepsilon y_i$.
Interior moves preserve $R$, while endpoint moves change it by one.
Summing their flows gives
\[
 \operatorname{div}_{\rm free}F(X)
 =\frac{c(p-2)}{R^2}-\frac{2}{p(R^2-1)}
 =\frac{p-3}{R^2}-\frac{2}{pR^2(R^2-1)}
 \ge\frac{p}{8R^2}.
\]
Deleting collisions only increases the divergence. Indeed, the two
forbidden moves across an internal occupied bond have total flow
$-1/(pR^2)$. If $x_2=x_1+1$, their total flow is
\[
 \frac{2y_1+1-(2R-1)/p}{2R^2(R-1)}\le0,
\]
since $y_1\le-(p-1)/2$; the right endpoint is identical by reflection.
Also $V\le pR^2/4$ and $R(Y)\ge R-1$ give
\[
 \sum_{Y\sim X}F(X,Y)^2
 \le\frac{8V+2pc^2}{4R^2(R-1)^2}\le\frac{2p}{R^2}.
\]
Write $H=\sum_Xp h(X)^2/R(X)^2$. Summation by parts and
Cauchy--Schwarz now give
\[
 \frac H8\le\sum_X h(X)^2\operatorname{div}F(X)
 =\frac12\sum_{X,Y}F(X,Y)(h(X)^2-h(Y)^2)
 \le2\cE^{(p)}(h)^{1/2}H^{1/2}.
\]
Thus $H\le256\cE^{(p)}(h)$, which is stronger than the stated weight.
\end{proof}
\subsection{Spatial weights and gate commutators}\label{wb:weights}
Write $R(S)=1+\operatorname{diam}S$ and set
\[
 (W_sh)_p(S)=R(S)^sh_p(S),\qquad p\ge2.
\]
For the coefficient $\xi_T$ at the $k$th gate, let
\begin{equation}
R_k(T)=1+\operatorname{diam}(T\cup\{0,2k+1\}),\qquad
 W_{e,s}\xi_T=R_k(T)^s\xi_T.\label{wb:edge-weight}
\end{equation}
On the finite core, $W_{e,s}$ commutes with multiplication by $c_k$:
including both endpoints makes $R_k$ independent of interior coordinates.

\begin{lemma}[Weighted commutators]\label{wb:commutators}
Uniformly in $K$ and Fourier degree, for $|s|\le1/2$,
\begin{equation}
C_{s,K}:=W_{e,-s}\boldsymbol{\mathsf D}_KW_s-\boldsymbol{\mathsf D}_K,\qquad
 \|C_{s,K}z\|_{\mathcal J_K}\le C|s|\cE_K(z)^{1/2}.
 \label{wb:mixed-comm}
\end{equation}
If
\begin{equation}
\|a\|_\infty\le\Lambda,\qquad
 |a(r+v)-a(r)|\le\Lambda v/r\quad(r\ge1,\ v\ge0),
 \label{wb:multiplier-assumption}
\end{equation}
let $a_v$ multiply every coefficient by $a(R(S))$, and let $a_e$ multiply edge coefficients by
$a(R_k(T))$. Then
\begin{equation}
\|\boldsymbol{\mathsf D}_Ka_vz-a_e\boldsymbol{\mathsf D}_Kz\|_{\mathcal J_K}
 \le C\Lambda\cE_K(z)^{1/2},\qquad
 \cE_K(a_vz)^{1/2}\le C\Lambda\cE_K(z)^{1/2}.
 \label{wb:bounded-multiplier}
\end{equation}
\end{lemma}
\begin{proof}
Work directly with orbit coefficients at the gate exchanging $0$ and $d$,
where $d=2k+1$. Since edge weights commute with multiplication by $c_k$,
the first endpoint contribution to either commutator is
\[
 c_k\sum_{S\ni0,\ d\notin S}
 \vartheta(R(S),R(S\cup\{d\})-R(S))h([S])\xi_{S\setminus\{0\}}.
\]
For the power and bounded multipliers, respectively,
\[
 \vartheta_s(R,v)=(R/(R+v))^s-1,\qquad
 \vartheta_a(R,v)=a(R)-a(R+v),
\]
and
\[
 |\vartheta_s(R,v)|\le |s|v(1+v)^{1/2}/R,
 \qquad |\vartheta_a(R,v)|\le\Lambda v/R.
\]
These errors vanish unless $m=\max S<d$. The terms with a given $m$
are independent of the $d-m-1$ bits at $m+1,\ldots,d-1$.
Multiplication by the gate indicator on those bits has $L^2$ norm
$2^{-(d-m-1)/2}$; multiplication by the remaining factors contracts.
With $b_v=v(1+v)^{1/2}2^{-(v-1)/2}$ and
$B=\sum_{v\ge1}b_v<\infty$, orthogonality therefore bounds that
 group's norm by
\[
 \lambda b_{d-m}
 \left(\sum_{S\ni0,\ \max S=m}\frac{|h([S])|^2}{R(S)^2}\right)^{1/2},
 \qquad \lambda=|s|\ \text{or}\ \Lambda.
\]
The triangle inequality followed by weighted Cauchy--Schwarz bounds
the squared norm by
\[
 \lambda^2B\sum_{m<d}b_{d-m}
       \sum_{S\ni0,\ \max S=m}\frac{|h([S])|^2}{R(S)^2}.
\]
For each $S$, summing over the gate lengths costs at most $B$.
Every orbit $X$ has exactly $|X|$ translates containing zero, so the
sum over gates is at most
$C\lambda^2\sum_X|X||h(X)|^2/R(X)^2$.
Interchanging left and right gives the same bound for the second
endpoint. Lemma~\ref{wb:hardy} and $\cE_0\le\cE_K$ prove the
commutator estimates. Adding $a_e\boldsymbol{\mathsf D}_Kh$ proves
the energy estimate for $a_vh$.
\end{proof}

\subsection{The bulk variational problem}\label{wb:source}\label{wb:inverse}
Define
\begin{equation}
j_k(\eta)=(2k+1)c_k(\eta)(\eta_0-\eta_{2k+1}),\qquad
j^{(K)}=\sum_{k=1}^Kj_k,\qquad J_K=\Gamma j^{(K)}.\label{wb:source-def}
\end{equation}
The nearest-neighbor current has zero orbit vector. On the finite core
put $\ell_K(z)=\langle J_K,z\rangle_{\mathrm b}$.

\begin{lemma}\label{wb:source-dual}
Let $a=(a_0,\ldots,a_K)$, where $a_0=0$ and $a_k=(2k+1)c_k/2$ for $k\ge1$.
Then
\begin{equation}\label{wb:source-bound}
 \ell_K(z)=\langle a,\boldsymbol{\mathsf D}_Kz\rangle_{\mathcal J_K},\qquad
 \|W_{e,s}a\|_{\mathcal J_K}\le C\quad(0\le s\le1/4),
\end{equation}
uniformly in $K$. The source has zero degree-one orbit coefficient, its pair coefficients
sum to zero, and it satisfies~\eqref{wb:RC}.
\end{lemma}
\begin{proof}
Endpoint exchange reverses $j_k$ and preserves $c_k$, so integration
by parts gives the pairing. Every Walsh function in the expansion of $c_k$ has edge radius
$2k+2$, and hence
\[
 \|W_{e,s}a\|_{\mathcal J_K}^2
 =\frac14\sum_{k=1}^K(2k+1)^2(2k+2)^{2s}4^{-k}\le C.
\]
The degree-one orbit vector is annihilated by every $\mathsf D_k$.
Also $\beta_\theta(j^{(K)})=0$ at every density, by endpoint exchange;
expanding in $2\theta-1$ shows that the coefficients of each degree sum
to zero. In particular the source pairing is unchanged by a constant
shift of the pair profile. Reflection combined with particle--hole exchange sends each current
to a translate, proving the symmetry claim.
\end{proof}

\paragraph{Finite-dimensional minimization.}
For a raw finite profile in the symmetry sector~\eqref{wb:RC}, put
\begin{equation}\label{wb:variational}
 \mathcal Q_K(h)=\cE_K(h)-2\ell_K(h),\qquad
 q_K=\inf_{h\text{ finite}}\mathcal Q_K(h),\qquad
 \varepsilon_K(h)=\mathcal Q_K(h)-q_K.
\end{equation}
The source bound gives $-C\le q_K\le0$. Normalized finite profiles
have the same infimum, by their energy approximation and continuity
of $\ell_K$. Completing the square over finite test profiles gives
\begin{equation}\label{wb:residual}
 \varepsilon_K(F)
 =\sup_{v\ne0}\frac{|\ell_K(v)-\cE_K(F,v)|^2}{\cE_K(v)}.
\end{equation}
Indeed, the corresponding quadratic supremum is
$\sup_v\{\mathcal Q_K(F)-\mathcal Q_K(F+v)\}$.
Thus variational excess is exactly the squared bulk dual norm of the residual.

Let $V_m$ be the normalized finite profiles of diameter at most $m$
in the symmetry sector. Let $u_{K,m}$ minimize $\mathcal Q_K$ on $V_m$.
The spaces are nested, their minima decrease to $q_K$, and
\begin{equation}\label{wb:galerkin}
 \cE_K(u_{K,m},v)=\ell_K(v),\qquad v\in V_m.
\end{equation}

\begin{proposition}\label{wb:weighted-solution}
There are $\sigma\in(0,1/4)$ and $C<\infty$, independent of $K,m$,
such that, for the coefficients $h_p$ of $u_{K,m}$,
\begin{equation}\label{wb:weighted-bound}
 \cE_K(W_\sigma u_{K,m})\le C,\qquad
 \sum_{p\ge2,S}pR(S)^{2\sigma-2}|h_p(S)|^2\le C.
\end{equation}
\end{proposition}
\begin{proof}
Every $W_s$ preserves $V_m$. Choose $\sigma>0$ sufficiently small,
put $v=W_\sigma u_{K,m}$, and test~\eqref{wb:galerkin} with
$W_{2\sigma}u_{K,m}$. The commutator estimate gives
\begin{align*}
 \tfrac12\cE_K(v)
 &\le\left\langle
 (\boldsymbol{\mathsf D}_K+C_{-\sigma,K})v,
 (\boldsymbol{\mathsf D}_K+C_{\sigma,K})v
 \right\rangle_{\mathcal J_K}\\
 &=\cE_K(u_{K,m},W_{2\sigma}u_{K,m})
 =\ell_K(W_\sigma v)
 \le C\cE_K(v)^{1/2}.
\end{align*}
The last inequality uses the edge pairing and
$\|W_{e,\sigma}a\|\le C$ from Lemma~\ref{wb:source-dual}.
This proves the energy bound; Lemma~\ref{wb:hardy} gives the second.
\end{proof}

\paragraph{Local trial functions.}\label{wb:localization}
Fix a smooth $\psi:[0,\infty)\to[0,1]$ equal to zero on $[0,1]$ and one
on $[2,\infty)$, and put $\chi=1-\psi$. For $R\ge2$,
$a_R(t)=t^{-\sigma}\psi(t/R)$ satisfies
\[
 \|a_R\|_\infty\le R^{-\sigma},\qquad
 |a_R(r+v)-a_R(r)|\le CR^{-\sigma}v/r.
\]
Put $m_R=\lceil2R\rceil$. For $m\ge m_R$, cut off $u_{K,m}$ by multiplying its coefficients by
$\chi(R(S)/R)$, obtaining $g\in V_{m_R}\cap V_m$.
Then $u_{K,m}-g=a_{R,v}W_\sigma u_{K,m}$, so
\eqref{wb:bounded-multiplier} and~\eqref{wb:galerkin} give
\[
 \mathcal Q_K(u_{K,m_R})\le\mathcal Q_K(g)
 =\mathcal Q_K(u_{K,m})+\cE_K(g-u_{K,m})
 \le\mathcal Q_K(u_{K,m})+CR^{-2\sigma}.
\]
Letting $m\to\infty$ in these scalar minima proves
$\varepsilon_K(u_{K,m_R})\le CR^{-2\sigma}$.
For the coefficients $h=u_{K,m_R}$, define
\begin{equation}\label{wb:phi}
 \phi_{K,R}(\eta)=
 \sum_{\substack{S\colon\min S=0\\|S|\ge2}}h_{|S|}(S)\xi_S.
\end{equation}
Fourier orthogonality and~\eqref{wb:weighted-bound} complete the following estimate.

\begin{theorem}[Local bulk variational estimate]\label{wb:theorem}
There are absolute $C<\infty$ and $\sigma\in(0,1/4)$ such that,
for every finite $K\ge1$ and $R\ge2$, a local function $\phi_{K,R}$ satisfies
\begin{equation}\label{wb:main}
 \operatorname{supp}\phi_{K,R}\subset[0,CR],\qquad
 \|\phi_{K,R}\|_{L^2(\beta_{1/2})}^2\le CR^{2-2\sigma},\qquad
 \varepsilon_K(\Gamma\phi_{K,R})\le CR^{-2\sigma}.
\end{equation}
\end{theorem}

\section{A bounded local corrector}\label{local:bounded-section}
Fix $C_0>0$, take $K=\lceil C_0\log r\rceil$ and even
$L\asymp r^{32}$ as in Theorem~\ref{local:theorem}, and let $r\to\infty$.
A finite-window resolvent makes the bulk corrector bounded. We then
transfer its residual to canonical blocks and choose one coefficient
for all nearby density sectors.

\subsection{A finite-window resolvent}
Set $z=r^{-1/2}$, $R=r^{1/4}$, and
$j_{\rm sym}=(j^{(K)}+j^{(K)}\circ\mathcal R)/2$, so
$\Gamma j_{\rm sym}=J_K$. Choose an interval $I$ of length at most $r$,
symmetric under $i\mapsto-i$, containing the support of $j_{\rm sym}$
at distance at least $cr$ from its endpoints. Let $A_I$ retain the gates of orders
at most $K$ contained in $I$, and define
\begin{equation}\label{locnew:phi}
 \phi_r=(A_I+zI)^{-1}j_{\rm sym}
       =\int_0^\infty e^{-zt}e^{-tA_I}j_{\rm sym}\,\dd t,
 \qquad F=\Gamma\phi_r.
\end{equation}
At each anchor the positive-order gate indicators are disjoint, so
$\|j_{\rm sym}\|_\infty\le CK$. The function $\phi_r$ is
reverse-complement invariant, and Markov contraction gives
\begin{equation}\label{local:phi-sup}
 \supp\phi_r\subseteq I,\qquad
 \beta_{1/2}\phi_r=0,\qquad
 \|\phi_r\|_\infty\le CK/z\le Cr^{1/2}\log r.
\end{equation}

\begin{lemma}[Bounded bulk approximation]\label{local:window}
The function in~\eqref{locnew:phi} satisfies
\begin{equation}\label{locnew:bulk-corrector}
 \varepsilon_K(\Gamma\phi_r)\le Cr^{-\sigma/2}.
\end{equation}
\end{lemma}
\begin{proof}
Remove strips of width $4K+4$ from $I$ to obtain $I^-$. Couple the
chains on $I$ and $I^-$ using common rate-one clocks for corner flips
and for the positive-order gate at each anchor. Each clock reads at
most $2K+2$ sites. A chain of clock rings with overlapping sites (a \emph{dependence path}) from the current to the removed
strips requires $h\ge cr/(K+1)$ steps. Summing ordered clock times gives,
for $T=40z^{-1}\log L$,
\begin{equation}\label{locnew:propagation}
 \|e^{-tA_I}j_{\rm sym}-e^{-tA_{I^-}}j_{\rm sym}\|_\infty
 \le C(K+1)^2\sum_{q\ge h}\frac{(C(K+1)^3t)^q}{q!}
 \le e^{-cr},\qquad 0\le t\le T.
\end{equation}
Indeed $h\asymp r/\log r$ and $(K+1)^3T=O(r^{1/2}\log^4r)$,
so the series tail has logarithm at most $-cr$.

Only $O((K+1)^2)$ gates in $A_K^\infty-A_I$ can affect functions
supported in $I$; their exchanged endpoints lie outside $I^-$,
so they annihilate functions supported there. Apply this difference
to~\eqref{locnew:phi}; use~\eqref{locnew:propagation} up to time $T$
and Markov contraction afterwards. The centered boundary residual
$e=(A_K^\infty-A_I)\phi_r$ has support length $Cr$ and satisfies
\[
 \|e\|_\infty\le CTe^{-cr}+CK^3z^{-1}e^{-zT}.
\]
Passing to orbit coefficients with $\Gamma$ costs at most the square root of the support length.
Since $e^{-zT}=L^{-40}$ and $L\asymp r^{32}$,
\begin{equation}\label{locnew:orbiterror}
 \|\Gamma e\|_{\mathrm b}\le L^{-30}.
\end{equation}

The finite-window equation and integration by parts give, for every
raw finite test $v$ in the symmetry sector,
\[
 \cE_K(F,v)+z\langle F,v\rangle_{\mathrm b}
 =\ell_K(v)+\langle\Gamma e,v\rangle_{\mathrm b}.
\]
Take the local trial $g=\Gamma\phi_{K,R}$ from
Theorem~\ref{wb:theorem} and test with $v=F-g$. Completing the square yields
\begin{align*}
 \varepsilon_K(F)+z\|F\|_{\mathrm b}^2
 &\le \varepsilon_K(g)+z\|g\|_{\mathrm b}^2
           +z^{-1}\|\Gamma e\|_{\mathrm b}^2\\
 &\le C(R^{-2\sigma}+zR^{2-2\sigma})+z^{-1}L^{-60}
 \le Cr^{-\sigma/2}.
\end{align*}
Here $\|g\|_{\mathrm b}^2=\|\phi_{K,R}\|_2^2$, since
\eqref{wb:phi} uses one representative of each orbit.
The source bound also gives $\cE_K(F)\le C$, since
$\cE_K(F)-2\ell_K(F)=q_K+\varepsilon_K(F)\le C$.
\end{proof}

\subsection{Canonical marginals}

Put $d_k=2k+1$ and $j_{i,k}=\tau_i j_k$, with currents as in
\eqref{wb:source-def}. Write $A_{\mathrm o}=A_{K,L}$ for the open positive operator and
$A_{\mathrm p}$ for its periodic counterpart, with all indices read modulo
$L$. We always have $2K+2<L$. All scalar products in the remainder of this section are
under $\mu=\mu_{L,m}$, unless another measure is specified. Set
$\rho=m/L\in[1/4,3/4]$, $\delta=\rho-1/2$, $\chi_\rho=\rho(1-\rho)$ and
$\kappa_\rho=\chi_\rho L/(L-1)$. Let $P_1$ be the projection onto centered
linear functions, and $P_\perp$ the projection off constants and linear
functions. Write $N_J=\sum_{i\in J}\eta_i$ for particle counts.

Write $(a)_0=1$ and $(a)_j=a(a-1)\cdots(a-j+1)$ for falling factorials.
For a nonnegative function $F$ depending on $s\le L/8$ sites,
comparison of canonical and product marginals gives
\begin{equation}\label{local:RN}
 e^{-C(s|\delta|+s^2/L)}\beta_{1/2}(F)
 \le\mu_{L,m}(F)\le
 e^{C(s|\delta|+s^2/L)}\beta_{1/2}(F).
\end{equation}
Indeed, a specified pattern with $u$ occupied sites has probability
$(m)_u(L-m)_{s-u}/(L)_s$. Expanding its factors around $m,L-m,L$
changes its product probability by $e^{\pm Cs^2/L}$, and changing
product density from $\rho$ to $1/2$ costs $e^{\pm Cs|\delta|}$.

For $M=\sum_{i=1}^Li\eta_i$ and $a=\eta_L-\eta_1$,
$A_{0,\mathrm o}M=a$ and $\langle a,M\rangle=L\chi_\rho$.
Since $A_{\mathrm o}\ge A_{0,\mathrm o}$,
\begin{equation}\label{local:endpoint-norm}
 \|a\|_{-1,A_{\mathrm o}}^2\le L\chi_\rho.
\end{equation}

\subsection{Transfer by nested-subset coupling}

Write $\Gamma_{\mathrm p}b=\sum_{x\in\mathbb Z/L\mathbb Z}\tau_xb$ and
let $A_{0,\mathrm p}$ be minus the nearest-neighbor circle generator.
For a bulk orbit source $q$ in the symmetry sector~\eqref{wb:RC}, put
\[
 \|q\|_{-1,A_0,\mathrm{bulk}}^2
 :=\sup_{z\ \mathrm{finite},\ \cE_0(z)>0}
       \frac{|\langle q,z\rangle_{\mathrm b}|^2}{\cE_0(z)}.
\]
The supremum is over profiles satisfying~\eqref{wb:RC}, and $\Gamma$
is the orbit map~\eqref{wb:orbit-inner}.

\begin{lemma}[Periodic transfer]\label{trans:periodic}
Suppose $b$ is supported on an interval of at most $s\le L/16$ sites,
$\beta_\theta(b)=0$ for every $0<\theta<1$, and $\Gamma b$ is
reverse-complement invariant. If
\[
 \|\Gamma b\|_{-1,A_0,\mathrm{bulk}}\le\varepsilon,
 \qquad \|b\|_\infty\le B,
\]
then, for $\rho=m/L\in[1/4,3/4]$ and $\delta=\rho-1/2$,
\begin{equation}\label{trans:bound}
 \frac1L\|\Gamma_{\mathrm p}b\|_{-1,A_{0,\mathrm p},\mu_{L,m}}^2
 \le C\{\varepsilon^2+s^5B^2(\delta^2+L^{-1})\}.
\end{equation}
\end{lemma}
\begin{proof}
We first work under the product law $\beta=\beta_{1/2}$ on the circle.
The hypothesis $\beta_\theta(b)=0$ for all $\theta$ (we say that $b$ is \emph{centred at all
densities}) makes the Walsh coefficients of $\Gamma_{\mathrm p}b$
sum to zero in each degree. Thus, in pairing it with a test function $w$,
we may translation-average its Walsh coefficients and subtract their
mean in each degree. These operations do not increase the exclusion
energy. Only degrees $2\le j\le s$ remain: the constant coefficient
vanishes, and a translation-invariant degree-one vector is constant.

Let $c_j$ be the resulting test coefficients. The spectral gap of exclusion on an interval
gap is at least $cL^{-2}$, uniformly in particle number: apply
Theorem~\ref{thm:bridge} to bridges started at height $L$, so the wall
is inactive. Applied to functions on $j$-subsets, it gives
\[
 \|c_j\|^2\le CL^2\mathcal E^{\mathrm{coef}}_{0,\mathrm p}(c_j).
\]
Here coefficient norms use counting measure and the coefficient energy
is the Dirichlet form of nearest-neighbour exchanges (the \emph{exclusion} dynamics) on
$j$-subsets. Choose a Lipschitz cutoff
$\chi=1$ on $[0,1/8]$ and $\chi=0$ on $[1/4,\infty)$, and lift
\[
 f_j(X)=\chi(\operatorname{diam}X/L)c_j(X\bmod L)
\]
to the infinite translation quotient. A set of diameter less than
$L/4$ has a unique long empty arc and $L$ distinct translates, so this
lift retains edge multiplicities. Only the two extreme particles can
change its diameter. The product rule and the gap therefore give
\[
 \cE_{0,\mathrm{bulk}}(f_j)
 \le \frac C L\mathcal E^{\mathrm{coef}}_{0,\mathrm p}(c_j)
      +\frac C{L^3}\|c_j\|^2
 \le\frac C L\mathcal E^{\mathrm{coef}}_{0,\mathrm p}(c_j).
\]
Project $f_j$ onto reflection parity $(-1)^j$. This decreases energy
and preserves its pairing with $\Gamma b$. Since $\chi=1$ on the
source, summing over degrees proves
\begin{equation}\label{trans:product-pairing}
 |\beta[(\Gamma_{\mathrm p}b)w]|
 =L|\langle\Gamma b,f\rangle_{\mathrm b}|
 \le C\sqrt L\,\varepsilon\,
       \cE_{A_{0,\mathrm p},\beta}(w)^{1/2}.
\end{equation}

We now transfer a test $v$ from the $m$-particle slice to the product
space. Couple uniform subsets $X_m,X_k$ by inclusion: choose the
smaller subset uniformly inside the larger one. Let
$K_{k,m}v(X_k)=\mathbb E[v(X_m)\mid X_k]$, and set
$w(X)=K_{|X|,m}v(X)$. These kernels commute with every coordinate
transposition. Jensen's inequality, followed by summation over edges
and product sectors, gives
\begin{equation}\label{trans:lift-energy}
 \cE_{A_{0,\mathrm p},\beta}(w)
 \le\cE_{A_{0,\mathrm p},\mu_{L,m}}(v).
\end{equation}
Put
\[
 Tb=\sum_{k=0}^L\binom Lk2^{-L}K_{m,k}b,
 \qquad c=Tb-b.
\]
If $I$ is a support interval for $b$, then $Tb$ depends only on $X_m\cap I$.
Given $X_m$, the probability that $X_k$ differs from it on $I$ is at
most $4s|k-m|/L$. Since a binomial $(L,1/2)$ variable $Z$ satisfies
$\mathbb E|Z-m|\le L|\delta|+\sqrt L/2$, we have
\begin{equation}\label{trans:coupling-error}
 \|c\|_\infty\le CsB(|\delta|+L^{-1/2}).
\end{equation}
Centring at all densities says precisely that the mean of $b$ over
each fixed-count slice of $I$ is zero. The kernels above commute with
permutations of $I$, so $c$ has the same property.

For any such local $c$, the Poincar\'e inequality for exclusion on an interval, conditionally on
the outside, and
Cauchy--Schwarz give
\[
 |\langle\Gamma_{\mathrm p}c,v\rangle_\mu|
 \le Cs\|c\|_\mu\sum_x\cE_{I+x}(v)^{1/2}
 \le C\sqrt L\,s^{3/2}\|c\|_\mu
                   \cE_{A_{0,\mathrm p},\mu}(v)^{1/2}.
\]
Indeed, conditioning outside $I+x$ fixes its particle count, and each
circle edge belongs to at most $s$ of these interval energies.
Adjointness of the inclusion kernels and translation covariance yield
\[
 \beta[(\Gamma_{\mathrm p}b)w]
 =\langle\Gamma_{\mathrm p}(Tb),v\rangle_\mu.
\]
Subtract the $c$-pairing, apply
\eqref{trans:product-pairing}--\eqref{trans:coupling-error}, and take
the dual supremum to obtain~\eqref{trans:bound}.
\end{proof}

\subsection{From the periodic residual to an open interval}
Put $A_{\rm wrap}=A_{\rm p}-A_{\rm o}$ for the full gate generators.
For a centered, cyclically invariant source $q$,
\begin{equation}\label{open:dual-bound}
 \|q\|_{-1,A_{\rm o}}^2
 \le C\|q\|_{-1,A_{0,\rm p}}^2.
\end{equation}
Indeed, put $u=A_{0,\rm p}^{\dagger}q$ and write
$A_{0,\rm p}=A_{0,\rm o}+B$, where $B$ exchanges the two endpoints.
Cyclic invariance gives $\cE_B(u)=L^{-1}\cE_{A_{0,\rm p}}(u)$.
Implementing the endpoint exchange by at most $2L-1$ adjacent exchanges,
each used at most twice, gives
$\cE_B(v)\le CL\cE_{A_{0,\rm o}}(v)$.
Apply Cauchy--Schwarz to
$\langle q,v\rangle=\cE_{A_{0,\rm o}}(u,v)+\cE_B(u,v)$ and use
$A_{\rm o}\ge A_{0,\rm o}$ to obtain~\eqref{open:dual-bound}.

\begin{lemma}[Calibrated two-endpoint source]\label{open:boundary-calibration}
Let $f$ be supported on $I=[1,s]\cup[L-s+1,L]$, with
$s\le L^{1/3}/8$, and have mean zero in every canonical sector.
For each $\rho=m/L\in[1/4,3/4]$ there is a scalar $d_0$ such that
\begin{equation}\label{open:boundary-calibration-bound}
 \|f-d_0a\|_{-1,A_{\rm o}}
 \le CsL^{1/3}\|f\|_\mu.
\end{equation}
\end{lemma}
\begin{proof}
Binomial averaging of the all-sector identities gives $\beta_\theta(f)=0$
for every $\theta$. Divide by $(1-\theta)^{|I|}$ and compare powers of
$\theta/(1-\theta)$ to obtain $\mathbb E[f\mid N_I]=0$. Thus $f$ has zero covariance
with outside coordinates and with $N_I$, and its linear projection is
\[
 P_1f=\sum_{i\in I}\alpha_i(\eta_i-\rho),\qquad
 \sum_{i\in I}\alpha_i=0,\qquad
 \kappa_\rho\sum_i\alpha_i^2=\|P_1f\|^2\le\|f\|^2.
\]
Put
\[
 d_0=-\sum_{i=1}^s\alpha_i
     =-\kappa_\rho^{-1}\langle f,N_{[1,s]}\rangle.
\]
The coefficients of $P_1f-d_0a$ sum to zero separately at each end.
Cumulative sums write it as
$\sum_i\gamma_i(\eta_{i+1}-\eta_i)$ inside the two endpoint intervals,
with $\sum_i\gamma_i^2\le Cs^2\sum_i\alpha_i^2$.
Nearest-neighbor integration by parts gives
\[
 \|P_1f-d_0a\|_{-1,A_{0,\rm o}}\le Cs\|f\|_\mu.
\]

Remove product degrees zero and one from $f$ under $\beta_\rho$,
obtaining $f'$ with $P_\perp f'=P_\perp f$ and
$\|f'\|_{\beta_\rho}+\|f'\|_\mu\le C\|f\|_\mu$ by
local marginal comparison. For $s\le b\le L/4$, let $g_b$ be the
separate permutation average of $f'$ over the two endpoint intervals
of length $b$. On product degrees $(j,k)$ this averaging contracts
squared norm by at most
\[
 \frac{\binom{s}{j}\binom{s}{k}}{\binom{b}{j}\binom{b}{k}}
 \le(s/b)^{j+k}.
\]
Since $j+k\ge2$, $\|g_b\|_{\beta_\rho}\le(s/b)\|f'\|_{\beta_\rho}$.
For $|J|\le L/2$, the binomial conditioning formula gives
\[
 \frac{\mu(\eta_J)}{\beta_\rho(\eta_J)}
 =\frac{\mathbb P(\operatorname{Bin}(L-|J|,\rho)=m-N_J)}
        {\mathbb P(\operatorname{Bin}(L,\rho)=m)}\le C.
\]
Thus $\|g_b\|_\mu\le C(s/b)\|f\|_\mu$.

Take $b_1=\lfloor L^{1/3}\rfloor$ and
$b_2=\lfloor L^{2/3}\rfloor$; the assumption gives
$s\le b_1<b_2\le L/4$. Decompose $f'$ into
$f'-g_{b_1}$, $g_{b_1}-g_{b_2}$, and $g_{b_2}$.
The first two differences are centered conditionally on the enlarged
endpoint counts and exterior. The corresponding interval gaps and
the full interval gap bound their $H^{-1}$ norms, after projection
by $P_\perp$, by
\[
 Cb_1\|f\|_\mu,\qquad
 Cb_2(s/b_1)\|f\|_\mu,\qquad
 CL(s/b_2)\|f\|_\mu,
\]
respectively. Each is at most $CsL^{1/3}\|f\|_\mu$.
Here $P_\perp$ commutes with $A_{0,\rm o}$ and contracts its dual norm.
Combining the linear and nonlinear parts, then using
$A_{\rm o}\ge A_{0,\rm o}$, proves~\eqref{open:boundary-calibration-bound}.
\end{proof}

\subsection{Transfer of the regularized source}
For the rest of this appendix, assume $|\delta|\le r^{-5}$.
Set $b_r=j_{\rm sym}-A_K^\infty\phi_r$. Its support has length $Cr$,
its orbit is reverse-complement invariant, and $\beta_\theta(b_r)=0$
for every $\theta$: the gate dynamics preserves $\beta_\theta$ and each current is
antisymmetric under its endpoint exchange. By
\eqref{locnew:bulk-corrector} and~\eqref{wb:Kcomparison},
\begin{equation}\label{local:actual-bulk}
 \|\Gamma b_r\|_{-1,A_0,\mathrm{bulk}}^2
 \le C(K+1)^3r^{-\sigma/2}.
\end{equation}
Each reflected order-$k$ current is a translate of the original one.
Consequently $\Gamma j_{\rm sym}=\Gamma j^{(K)}$ and
$\Gamma_{\rm p}j_{\rm sym}=\Gamma_{\rm p}j^{(K)}$.
The finite-window equation gives $b_r=z\phi_r-e$, with $e$ from
the proof of Lemma~\ref{local:window}. Thus~\eqref{local:phi-sup} gives
\begin{equation}\label{local:actual-size}
 \|b_r\|_2\le\|b_r\|_\infty\le CK.
\end{equation}
Lemma~\ref{trans:periodic} now gives
\begin{equation}\label{local:periodic-error}
 e_{\rm p}:=\frac1L\|q_{\rm p}\|_{-1,A_{0,\rm p}}^2
 \le C\left[(K+1)^3r^{-\sigma/2}
      +r^5(\delta^2+L^{-1})\log^2r\right],\qquad
 q_{\rm p}=\Gamma_{\rm p}b_r.
\end{equation}
Put $F_{\rm p}=\Gamma_{\rm p}\phi_r$,
$F_{\rm op}=\Gamma_{\rm op}\phi_r$, $V=M+F_{\rm op}$, and
$h_{\rm p}=-\Gamma_{\rm p}j^{(K)}$. Periodization commutes with the local
generator, and the periodic nearest-neighbor current vanishes. Thus
\begin{equation}\label{local:boundary-identity}
 A_{\rm o}V=-q_{\rm p}+f,\qquad
 f=A_{\rm o}M-h_{\rm p}-A_{\rm wrap}F_{\rm p}
                        +A_{\rm o}(F_{\rm op}-F_{\rm p}).
\end{equation}
Here $f$ is supported in endpoint intervals of length $Cr$: its affine
part consists of omitted wrapping currents, and the other terms involve corrector
windows meeting the boundary. It has mean zero in every canonical sector.
The affine boundary term contains $O((K+1)^2)$ currents, each bounded
by $C(K+1)$. The corrector terms contain $O(r^2(K+1))$ gate--window
pairs, each gate operator having supremum norm at most two. Hence
\[
 \|f\|_\mu\le\|f\|_\infty
 \le C(K+1)^3+Cr^2(K+1)\|\phi_r\|_\infty
 \le Cr^{5/2}\log^2r.
\]
The comparison~\eqref{open:dual-bound} and
Lemma~\ref{open:boundary-calibration}, with its specified choice of
$d_0$, give
\begin{equation}\label{local:open-bound}
 \frac1L\|d_0a-A_{\rm o}V\|_{-1,A_{\rm o}}^2
 \le C\{e_{\rm p}+r^7L^{-1/3}\log^4r\}.
\end{equation}
This holds uniformly in all the indicated density sectors.

\subsection{Calibrating at one interior cut}

For a local function $\psi$, set
\[
 \begin{gathered}
 \mathcal A_K(\psi)=\frac12\sum_{k=0}^K
 \beta_{1/2}\!\left[c_k\left\{d_k(\eta_0-\eta_{d_k})
                   +\nabla_{0,d_k}\mathcal T\psi\right\}^{\!2}\right],\\
 S_K=\sum_{k=0}^Kd_k^24^{-k},\qquad
 D_K=4\inf_{\psi\text{ local}}\mathcal A_K(\psi).
 \end{gathered}
\]
The formal translation-sum gradient is finite. Gatewise integration by
parts and completion of the square give
\begin{equation}\label{eq:affine-bulk-energy}
 \mathcal A_K(\psi)=\frac14S_K-2\ell_K(\Gamma\psi)
                         +\cE_K(\Gamma\psi),\qquad
 D_K=S_K+4q_K.
\end{equation}
Here reverse-complement averaging decreases energy, and every finite
orbit profile is realized by a local function. The corner-flip term is
$1/4+\cE_0(\Gamma\psi)$, its cross term being a translation coboundary.
Adding gates adds nonnegative squares, so
$1\le D_K\le D_{K+1}\le S_\infty=164/27$.
Choose the same coefficient in every sector:
\begin{equation}\label{local:coefficient-choice}
 d_r=D_K,\qquad
 \mathcal A_K(\phi_r)=\frac14D_K+\varepsilon_K(F)\le C,
 \qquad F=\Gamma\phi_r.
\end{equation}
In particular $1\le d_r\le C$ and $\cE_K(F)\le C$.

We identify the coefficient $d_0$ chosen in
Lemma~\ref{open:boundary-calibration}. Take an integer $t\asymp r$
beyond the left support strip of $f$, far enough from the endpoint
that every gate crossing $t$ sees the full bulk corrector, and put
$N_t=\sum_{i=1}^t\eta_i$. The proof of that lemma and the vanishing
linear projection of the cyclic source $q_{\rm p}$ give
\begin{equation}\label{local:cut-calibration}
 d_0=-\kappa_\rho^{-1}\langle f,N_t\rangle_\mu
     =-\kappa_\rho^{-1}\cE_{A_{\rm o}}(V,N_t).
\end{equation}
Indeed, moving the cut beyond the support strip adds only coordinates
whose covariance with $f$ is zero. Put
$H_k=d_k(\eta_0-\eta_{d_k})+\nabla_{0,d_k}\mathcal T\phi_r$ and
\[
 \mathcal C_K=\frac12\sum_{k=0}^Kd_k
  \beta_{1/2}[c_k(\eta_0-\eta_{d_k})H_k]
 =\frac14S_K-\ell_K(F).
\]
There are exactly $d_k$ order-$k$ gates crossing the cut, and their
particle-count gradients are $-(\eta_i-\eta_{i+d_k})$.
Thus $-\cE_{A_{\rm o}}(V,N_t)$ is the canonical version of
$\mathcal C_K$. Its summands depend on at most $Cr$ sites. Moreover,
\[
 \frac12\sum_kd_k\beta_{1/2}[c_k|\eta_0-\eta_{d_k}|\,|H_k|]
 \le\sqrt{\frac14S_K\,\mathcal A_K(\phi_r)}\le C.
\]
Consequently~\eqref{local:RN}, including this absolute-value bound for
the signed integrands, and
$\kappa_\rho^{-1}=4+O(\delta^2+L^{-1})$ show that
\[
 |d_0-4\mathcal C_K|\le C(r|\delta|+r^2/L).
\]
Since $4\mathcal C_K-D_K
=4\{\ell_K(F)-\cE_K(F)+\varepsilon_K(F)\}$,
the residual dual bound gives
\begin{equation}\label{local:coefficient-calibration}
 \begin{aligned}
 |d_0-d_r|
 &\le4\sqrt{\varepsilon_K(F)\cE_K(F)}+4\varepsilon_K(F)
       +C(r|\delta|+r^2/L)
 \\
 &\le C(r^{-\sigma/4}+r|\delta|+r^2/L).
 \end{aligned}
\end{equation}
The triangle inequality, \eqref{local:endpoint-norm},
\eqref{local:open-bound}, and~\eqref{local:periodic-error} now give
\[
 \frac1L\|d_ra-A_{\rm o}V\|_{-1,A_{\rm o}}^2
 \le C\{e_{\rm p}+r^7L^{-1/3}\log^4r+|d_0-d_r|^2\}
 \le Cr^{-\sigma/8}.
\]

Finally, away from $Cr$ endpoint anchors the squared gate gradients of
$V$ are the bulk gradients defining $\mathcal A_K(\phi_r)$, so
\eqref{local:RN} bounds their total energy by $CL$.
At each remaining anchor at most two gates are available, with gradient
at most $C(K+r\|\phi_r\|_\infty)\le Cr^{3/2}\log^2r$.
Their total contribution is at most $Cr^4\log^4r=o(L)$. Hence
$\cE_{A_{\rm o}}(V)\le CL$.
Together with~\eqref{local:phi-sup}, this proves
Theorem~\ref{local:theorem}, with the conservative choice
$\kappa=\sigma/32$. All choices are independent of the density sector.

\section{The effective bulk diffusivity}\label{sec:bulk-coefficient}
Put $\mathcal A_\infty(\psi)=\lim_K\mathcal A_K(\psi)$, so
$D_\infty=4\inf_{\psi\text{ local}}\mathcal A_\infty(\psi)$.
For local $\psi$ the sum is finite: its jump gradients are bounded and
$\sum_k(2k+1)^24^{-k}<\infty$.

\begin{proposition}[Bulk coefficient]\label{prop:bulk-coefficient}
One has $D_K\uparrow D_\infty$ and $17/8\le D_\infty\le164/27$.
For $K=\lceil C_0\log r\rceil$
and sufficiently large fixed $C_0$,
\begin{equation}\label{eq:local-coefficient-limit}
 0\le D_\infty-d_r=D_\infty-D_K\le Cr^{-\sigma/2}.
\end{equation}
\end{proposition}
\begin{proof}
Monotonicity gives $D_*:=\lim_KD_K\le D_\infty\le164/27$.
A gate changes at most $Cr$ translates of $\phi_r$, so its corrector
gradient is at most $Cr^{3/2}\log^2r$. Hence
\[
 0\le\mathcal A_\infty(\phi_r)-\mathcal A_K(\phi_r)
 \le C\sum_{k>K}4^{-k}(d_k^2+r^3\log^4r)
 \le C(K^2+r^3\log^4r)4^{-K}.
\]
For large fixed $C_0$, this is at most $Cr^{-\sigma/2}$.
By~\eqref{local:coefficient-choice},
$4\mathcal A_K(\phi_r)=D_K+4\varepsilon_K(\Gamma\phi_r)$.
The bulk approximation~\eqref{locnew:bulk-corrector} therefore yields
$0\le D_\infty-D_K\le Cr^{-\sigma/2}$. Thus $D_*=D_\infty$
and the rate follows. For every fixed $C_0>0$, convergence follows
from $K\to\infty$.

For the lower bound, let $\beta_j$ denote the pair coefficients.
Expansion of the order-one current gives
$\ell_1(h)=3(\beta_1-\beta_2)/4$, while
$\cE_1(h)\ge2(\beta_1-\beta_2)^2$. Therefore
\[
 q_1\ge\inf_x(2x^2-3x/2)=-9/32,\qquad
 D_\infty\ge D_1=S_1+4q_1\ge13/4-9/8=17/8.
\]
\end{proof}

\section{Noncrossing partitions and algebraic realizations}
\label{sec:related-algebra}
The gate rule also defines a walk on the set $\mathrm{NC}_n$ of noncrossing partitions of $[n]$,
studied by Kreweras~\cite{Kreweras1972}. A partition is \emph{noncrossing} if two
distinct blocks never contain $a,c$ and $b,d$ with $a<b<c<d$. We order partitions by refinement;
$\mathfrak q$ \emph{covers} $\mathfrak p$ if $\mathfrak q$ is obtained from $\mathfrak p$ by merging two
blocks, so that no partition lies strictly between them.

Fatten a block $\{b_1<\cdots<b_m\}$ into chords
$(2b_i,2b_{i+1}-1)$ for $i<m$ and $(2b_m,2b_1-1)$.
This bijects $\mathrm{NC}_n$ with noncrossing matchings of $[2n]$
\cite[Definition~2.10]{CurranSpeicher2011}; the inverse adds the
fixed pairs $(1,2),\ldots,(2n-1,2n)$ and takes their connected
components. On an interval $I=[u,v]$, let $\mathcal R_I$ be the
partition into $\{u,v\},\{u+1,v-1\},\ldots$, with a central
singleton when needed. Its fattening is a rainbow. Say a partition
\emph{carries} $\mathcal R_I$ when $I$ is a union of its whole
blocks and its restriction to $I$ equals $\mathcal R_I$. Figure~\ref{fig:nc-fattening} shows an
example of fattening.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.5cm,y=.5cm,line cap=round]
\begin{scope}
\foreach \i in {1,...,4}\fill (2*\i-.5,0) circle (2pt) node[below=2pt,font=\scriptsize] {$\i$};
\draw[ncblue,thick] (1.5,0) arc[start angle=180,end angle=0,radius=2];
\draw[ncblue,thick] (5.5,0) arc[start angle=180,end angle=0,radius=1];
\end{scope}
\draw[-{Latex[length=1.6mm]},ncgray,thick] (9,1)--(10.6,1);
\begin{scope}[shift={(11,0)}]
\foreach \a/\b/\c in {1/8/ncblue,2/5/ncblue,3/4/nccopper,6/7/ncblue}{
  \draw[\c,thick] (\a,0) arc[start angle=180,end angle=0,radius={(\b-\a)/2}];}
\foreach \i in {1,...,8}\fill (\i,0) circle (1.8pt) node[below=2pt,font=\scriptsize] {$\i$};
\end{scope}
\end{tikzpicture}
\caption{Fattening the partition $\{1,3,4\},\{2\}$ of $[4]$ (arcs join consecutive elements of a
block) gives the noncrossing matching $\{(1,8),(2,5),(3,4),(6,7)\}$ of $[8]$, that is, the Dyck word
$\mathtt{UUUDDUDD}$. The singleton $\{2\}$ becomes the chord $(3,4)$.}
\label{fig:nc-fattening}
\end{figure}

\begin{proposition}[Partition rule]\label{prop:nc-model}
Every move of the chain on $\mathrm{NC}_n$ joins a partition to one that covers it.
A noncrossing cover merging blocks $A,B$ is a move of the chain precisely
in either of the following cases, after possibly interchanging them:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\max A<\min B$ and the partition carries
$\mathcal R_{[\max A+1,\min B-1]}$;
\item $B$ lies between consecutive elements of $A$ and the partition
carries $\mathcal R_{[\min B,\max B]}$.
\end{enumerate}
The empty interval is allowed. Reverse splits have the same rate.
\end{proposition}
\begin{proof}
Match $2i$ to $2u(i)-1$. The cycles of $u$ are the partition blocks
in increasing order; reconnection swaps two successors and merges
or splits two cycles. Thus every move joins a partition to a cover of it.
For disjoint hulls, the changed chord endpoints are
$(2\min A-1,2\max A,2\min B-1,2\max B)$; the intervening doubled
interval must be a rainbow, giving (i).
For $B\subset(\alpha,\beta)$ with consecutive $\alpha,\beta\in A$,
the endpoints are $(2\alpha,2\min B-1,2\max B,2\beta-1)$.
The same condition gives (ii). These exhaust noncrossing pairs.
The assumption that the merge is a noncrossing cover excludes intervening
enclosing blocks.
\end{proof}

The restriction is genuine: $1\mid2\mid3\mid4\prec14\mid2\mid3$
is a cover that is not a move, since its intervening chords are disjoint.
Cohen's full chord-swap and partition merge-and-split walks use all
covers~\cite[Definitions~2.21--2.22]{Cohen2016}.
Refinement order is also not preserved: for
$\mathfrak p=1\mid2\mid3\prec\mathfrak q=12\mid3$ and the upper
set $\mathcal U=\{13\mid2,1\mid23,123\}$,
$G\mathbf1_{\mathcal U}(\mathfrak p)=2>1=G\mathbf1_{\mathcal U}(\mathfrak q)$,
although both initial values vanish.\label{rem:refinement-no-monotone}

Writing each block as an increasing cycle identifies $\mathrm{NC}_n$
with the absolute-order interval $[1,(1\,2\,\cdots\,n)]$:
$u\le_Tv$ means $\ell_T(u)+\ell_T(u^{-1}v)=\ell_T(v)$, where
$\ell_T$ is transposition length.
It also indexes the simple elements of the dual braid monoid---the
divisors of its Coxeter braid---
\cite[Section~4.1]{Bessis2003}, or canonical factors in the
Birman--Ko--Lee presentation~\cite[Theorem~3.4]{BKL1998}.
An increasing cover $u\mapsto u(i\,j)$ that is a move lifts to right
multiplication by the corresponding dual generator; the rainbow rule
specifies which multiplications are allowed.
The generic Temperley--Lieb algebra has the matching diagram basis:
multiplication stacks diagrams and replaces each closed loop by a fixed scalar factor.
It also has the Zinno basis obtained from these canonical factors
\cite{Zinno2002,LeeLee2010}; fattening identifies their indexing sets.
Finally, noncrossing partitions index finitely generated wide subcategories
(full subcategories closed under kernels, cokernels, and extensions)
of finite-dimensional representations, over an algebraically
closed field, of any quiver of type $A_{n-1}$
\cite[Theorem~1.1]{IngallsThomas2009}.
In each realization the walk is obtained by transporting
Proposition~\ref{prop:nc-model}.

\FloatBarrier

\end{document}